\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{19,62,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={Jianwei Li},
pdftitle={Deterministic Subexponential Algorithms for Hamiltonian Cycle and Hamiltonian Path Parameterized by the Independence Number},
pdfsubject={Hamiltonian Cycle and Hamiltonian Path on arbitrary undirected graphs},
pdfkeywords={Hamiltonian Cycle, Hamiltonian Path, independence number, parameterized algorithms, subexponential algorithms, derandomization},
bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maincorollary}{Corollary}[section]
\newcommand{\poly}{n^{O(1)}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newtheorem*{forestfact}{Forest observation}
\newcommand{\cost}{2^{O((q/f)\log f)}n^{O(1)}}
\newcommand{\LL}{\ell}
\newcommand{\generalcost}{2^{O(R(q)\LL(q)^2)}\poly}
\newcommand{\maintime}{2^{O\!\left(\tfrac{a(\log\log(4+a))^2}{\sqrt{\log(2+a)}}\right)}n^{O(1)}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{\Gamma}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Deterministic Subexponential Algorithms for\\[3pt]
Hamiltonian Cycle and Hamiltonian Path\\[3pt]
Parameterized by the Independence Number\par}
\smallskip
{\large Jianwei Li\\[1pt]
\small\href{mailto:lijianweithu@gmail.com}{\texttt{lijianweithu@gmail.com}}\par}
\end{center}

\begin{abstract}
Let $a=\alpha(G)$ be the independence number of an $n$-vertex
undirected graph $G$. We solve Hamiltonian Cycle and Hamiltonian
Path deterministically, without knowing $a$, in worst-case time
\[
                         \maintime .
\]
This improves the doubly exponential dependence on $a$ in the
algorithm of Fomin et al.\ (STOC 2026). It also resolves Marin's
open question for Hamiltonicity, which asks whether both problems
admit $2^{O(a)}\poly$-time algorithms.

If a solution exists, the same algorithm finds it and saves a
factor of $\log\log(4+a)$ in the exponent. Given a constant-factor
upper bound on $a$, we obtain this faster bound on all inputs.
We also give a randomized algorithm with one-sided error.

The key is to bound the total number of exceptional attachments
over all refinements of a vertex partition. During compression,
each failed matching reveals which vertices to consider keeping.
We search the compressed graph for a Hamilton cycle using few
edges outside a greedily constructed path forest.

Under the Satisfiability Hypothesis, no deterministic algorithm
can replace the exponent by $O(a^{1-\varepsilon})$ for any fixed
$0<\varepsilon<1$. A stronger hypothesis on CNF satisfiability
rules out $2^{o(a/\sqrt{\log(2+a)})}\poly$ time even with bounded
error. The remaining logarithmic gap is open.

\smallskip
\noindent\textbf{Keywords}\quad Hamiltonian Cycle, Hamiltonian Path,
independence number, parameterized algorithms, subexponential
algorithms, derandomization.
\end{abstract}

\section{Introduction}\label{sec:intro}

How does the independence number $a=\alpha(G)$ of an $n$-vertex
graph $G$ affect the time needed to find a Hamilton cycle or path?
Fomin et al.~\cite[Theorem~2]{FG} proved that both problems are
fixed-parameter tractable in $a$. Marin~\cite[Section~8, p.~48]{Marin}
asked whether Maximum List Topological Minor Embedding admits a
$2^{O_F(a)}\poly$-time algorithm for every fixed pattern $F$,
singling out Hamiltonian Cycle and Hamiltonian Path.

We resolve both Hamiltonicity cases. In a preliminary version we
obtained a deterministic $2^{O(a)}\poly$ algorithm. We now give,
to our knowledge, the first deterministic $2^{o(a)}\poly$ algorithm
for both problems on arbitrary undirected graphs.

\paragraph{Main results.}
A \emph{witness} is a Hamilton cycle or a Hamilton path, as appropriate.
All logarithms have base two unless marked $\ln$.

\begin{theorem}[Deterministic search]\label{th:main}
For either problem, a deterministic algorithm finds a witness or
reports that none exists. Its running time is
\[
 \begin{cases}
  2^{O\!\left(\tfrac{a\log\log(4+a)}{\sqrt{\log(2+a)}}\right)}\poly
    & \text{given only $G$, if a witness exists},\\[6pt]
  \maintime
    & \text{given only $G$, if no witness exists},\\[6pt]
  2^{O\!\left(\tfrac{b\log\log(4+b)}{\sqrt{\log(2+b)}}\right)}\poly
    & \text{given $G$ and an upper bound $b\ge a$}.
 \end{cases}
\]
\end{theorem}

\begin{theorem}[Independent sampling]\label{th:random}
For either problem, a randomized algorithm finds a witness with
probability at least $2/3$ if one exists and always answers no
otherwise. Its worst-case running time is
\[
 \begin{cases}
  \maintime
    & \text{given only $G$},\\[6pt]
  2^{O\!\left(\tfrac{b\log\log(4+b)}{\sqrt{\log(2+b)}}\right)}\poly
    & \text{given $G$ and an upper bound $b\ge a$}.
 \end{cases}
\]
\end{theorem}

Both algorithms reserve vertices for completing a cycle. The
deterministic algorithm enumerates candidate reserves and the
randomized algorithm samples vertices independently. To obtain
the faster deterministic bound on positive inputs, we try all
values of $a$ in parallel. We can verify any witness directly,
but a failed search under a wrong guess cannot rule out a witness.

\paragraph{Novelty and significance.}
Theorem~\ref{th:main} reduces the dependence on $a$ from doubly
exponential to subexponential. For a fixed pattern and threshold
$k$, the STOC 2026 algorithm of Fomin et al.~\cite[Theorem~2]{FG}
runs in
$2^{k^{O(k^2)}}\poly$ time. Take $C_3$ for a cycle or $P_2$ for a
path, give each pattern vertex the list $V(G)$ and test whether a
largest embedding spans $G$. Increasing $k$ whenever the algorithm
returns an independent $k$-set gives $k\le a+1$ and hence a bound
of $2^{2^{O(a^2\log a)}}\poly$.

Recent subexponential algorithms measure the exponent in terms of
the graph order $n$. Koana, Kumabe and Nederlof~\cite[Theorem~1.2]{KKN} give a deterministic
exponent of $O(n(\log\log n)^2/\sqrt{\log n})$ for Hamiltonian Cycle.
Gaspers~\cite[p.~55]{Gas} explains how to obtain
$O(n\log\log n/\sqrt{\log n})$ deterministically. We recover the
latter bound by taking $b=n$ in Theorem~\ref{th:main}. When $n=a^2$,
neither bound in terms of $n$ gives an exponent sublinear in $a$.
Our exponent is $o(a)$ uniformly in $n$, even when $a$ is unknown.

Two structural results account for this dependence on $a$.
Corollary~\ref{co:total} bounds the total number of exceptional
attachments across all partition refinements by $O(a)$.
By Theorem~\ref{th:prox}, for every spanning linear forest $F$ in a
Hamiltonian graph there is a Hamilton cycle that retains all but
$O(a)$ edges of $F$. If we build $F$ by greedily joining paths,
at most $a$ paths remain. We can thus describe such a cycle by
$O(a)$ edge deletions and additions. The example following
Theorem~\ref{th:prox} shows that this linear dependence is tight.

\begin{maincorollary}[Minimum Path Cover]\label{cor:pathcover}
A minimum cover of $V(G)$ by vertex-disjoint paths, allowing
singletons, can be found deterministically in worst-case time
\[
 \begin{cases}
  \maintime
    & \text{given only $G$},\\[6pt]
  2^{O\!\left(\tfrac{b\log\log(4+b)}{\sqrt{\log(2+b)}}\right)}\poly
    & \text{given $G$ and an upper bound $b\ge a$}.
 \end{cases}
\]
\end{maincorollary}
\begin{proof}
The empty graph has the empty cover. For $1\le p\le n$, form $G_p$
by adding $p-1$ universal vertices that form a clique. Then
$\alpha(G_p)=a$ and $|V(G_p)|\le 2n-1$.
Deleting the new vertices from a Hamilton path in $G_p$ leaves
at most $p$ paths covering $G$. Conversely, given a cover by
$r\le p$ paths, join them using $r-1$ new vertices and append
the remaining $p-r$ vertices at one end.

Hence $G_p$ has a Hamilton path exactly when $G$ has a cover
of size at most $p$. Binary search with Theorem~\ref{th:main}
finds the least feasible $p$. Deleting the new vertices from a
witness at this value gives a minimum cover. The $O(\log(2+n))$
calls may include negative instances, so we use the worst-case
bounds on all inputs.
\end{proof}

\paragraph{Conditional optimality.}
The Satisfiability Hypothesis (SH) excludes deterministic time
$2^{O(a^{1-\varepsilon})}\poly$ for every fixed $0<\varepsilon<1$.
Xiaoyu Li's stronger CNF length hypothesis at $C=1/2$~\cite[Hypothesis~2.14]{XLi}
excludes $2^{o(a/\sqrt{\log(2+a)})}\poly$ time even with bounded
error. Both exclusions hold at $n=a^2$ even when a maximum
independent set and a partition into $a$ cliques are supplied
(Theorem~\ref{th:lower}). Under the length hypothesis the gap in
the exponent is a factor of $O((\log\log(4+a))^2)$ in general
and $O(\log\log(4+a))$ on positive inputs or given $a\le b=O(a)$
(Section~\ref{sec:open}).

\subsection{How the algorithms work}

We focus on Hamiltonian Cycle. Adding a universal vertex to a
graph of order at least two preserves its independence number and
reduces Hamiltonian Path to Hamiltonian Cycle.

The algorithm works at a threshold $q$. It may either decide
Hamiltonicity or exhibit an independent $q$-set, which we call a
\emph{certificate}. Only a certificate makes us raise $q$.
We first explain the structure that makes a small search possible.

\paragraph{Defer the attachment choices.}
Fix a Hamilton cycle $C$ for the analysis. Let $W$ be the vertices
exposed so far. Contract each component of $G-W$ to a \emph{label}
and discard loops. The projection of $C$ is connected and all its
degrees are even. Each edge of $C$ leaving $W$ creates a \emph{slot}
at its endpoint in $W$. We want to assign distinct neighbors outside
$W$ to the slots while preserving these two properties. We call the
assigned neighbors \emph{contacts}.

Exposing more vertices can split a label and invalidate earlier
choices. Instead of reassigning contacts after every split, we group
the labels into blocks and defer the choices until refinement ends.
A slot that can reach two labels gives an edge between them. We
split a block if removing a few slots or contacts separates this
multigraph into many parts.

The potential $\Phi=\sum_B(|B|-1)$ counts how many edges a
spanning tree in each block would use in total. Splitting a block
into $s$ classes costs $s-1$ units. Only splits of components of
$G-W$ can replenish the potential. The leaves of the resulting
component trees have independent representatives, so the initial
potential plus all increases is at most $a$. At termination each
slot has a private list, disjoint from the others. Four compatible
trees per block suffice to restore connectivity and parity with at
most $4\Phi_{\rm end}$ assignments outside these lists. Including
the earlier splits, the total charge is $O(a)$
(Corollary~\ref{co:total}).

\paragraph{Find a reserve without knowing the contacts.}
Section~\ref{sec:trial} constructs an initial exterior $S$. Unless
we find a certificate, every Hamiltonian input admits a refined
exterior $W=S\cup X$ and protected contacts $U$ in $H=G-W$ with
$|X|+|U|=O(q)$. We need a reserve $M$ in $J=H-U$ to reconnect
paths after compression. The algorithm knows neither $X$ nor $U$.

Let $f=\Theta(\sqrt{\log q}\,\log\log(4+q))$. The deterministic algorithm
enumerates pairs of samples from a small-bias family
(Section~\ref{sec:det}). For a suitable first sample, forests of
disjoint short paths reduce the number of pieces to at most
$c(J)+O(q/f^4)$, where $c(J)$ counts the components of $J$.
Each excess piece costs $O(f^3)$ vertices to reconnect. We can
therefore prescribe just $O(q/f)$ vertices for the second sample
and still avoid $X\cup U$. Section~\ref{sec:sample} gives an
alternative based on independent sampling.

\paragraph{Learn from failed matchings.}
We keep a set $P$ of vertices explicit and group the remaining
vertices outside $M$ into buckets (Section~\ref{sec:recover}).
A matching test checks whether a compressed cycle lifts to $G$.
With a good reserve and correct guesses so far, a failure reveals
a set almost entirely in $W$. We add its vertices in $W$ to $P$
and try again. Although $W$ is unknown, we can guess all the
exceptions across all failures at once.

\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{0.96\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hline
\textbf{Set} & \textbf{Role} & \textbf{Known to the algorithm}\\
\hline
$S$ & Initial exterior & Yes\\
$W=S\cup X$ & Exterior after refinement & Only $S$\\
$U$ & Protected contacts in $H=G-W$ & No\\
$J=H-U$ & Graph containing a good reserve & No\\
$M$ & Candidate reserve in $G-S$ & Yes\\
$P$ & Vertices kept explicitly in the reduction & Yes\\
\hline
\end{tabular*}
\end{center}

\paragraph{Where the two logarithmic factors enter.}
At threshold $q$ all work apart from two tests takes
$2^{O(q/\sqrt{\log(2+q)})}\poly$ time. Both tests act on graphs of order
$q(\log q)^{O(1)}$. The compressed graph has independence number
$O(q)$. If Hamiltonian, it has a Hamilton cycle using just $O(q)$
edges outside a greedy path forest. Specifying these edges costs
one factor of $\log\log(4+q)$ in the exponent
(Appendix~\ref{app:proximity}). Searching for independent $q$-sets
when $a$ is unknown costs the second factor
(Appendix~\ref{app:selection}).

Section~\ref{sec:time} combines the tests and recovers witnesses.
Appendices~\ref{app:signed} and~\ref{app:limits} examine when signed
factorizations can remove the first factor.

\subsection{Notation and structural lemmas}\label{sec:leaf}

All graphs are finite, simple and undirected unless specified
otherwise. We identify vertex sets with their induced graphs when
unambiguous. Write $c(J)$ for the number of components of $J$,
with $c(\varnothing)=0$. A graph $J$ is $t$-tough if
$|Z|\ge t\,c(J-Z)$ whenever $c(J-Z)\ge2$. We write
$N_J(I)=\bigcup_{v\in I}N_J(v)$ for the union of open neighborhoods.
This union can meet $I$ when $I$ contains an edge.

We use two structural ingredients from our single-exponential
algorithm. Ordered rerouting bounds the cost of exposing vertices.
Path absorption restores vertices omitted by compression.
Appendices~\ref{sec:orderproof} and~\ref{app:matching} give the
underlying arguments.

\begin{lemma}[Ordered rerouting]\label{le:order}
A row $(a_i,b_i,c_i,d_i)$ consists of four consecutive vertices on
an oriented cycle. Take pairwise vertex-disjoint rows in any prescribed
total order $\prec$.
Let $G_1,G_{23},G_4$ be graphs on the first column, the middle two
columns together, and the last column, respectively. Require every
$b_ic_i$ to lie in $G_{23}$. Write
\[
 \beta=\alpha(G_1)+\alpha(G_{23})+\alpha(G_4),\qquad K=10^{112}.
\]
If the number of rows exceeds $3K\beta$, there is a new cycle on the same vertices and a nonempty set of
selected rows. The new cycle retains all old edges except possibly
the three internal edges of each selected row. All new edges belong
to the three graphs. In the least selected row $i$, it replaces
$a_ib_i$ by $a_ia_j$ for another selected row $j$.
\end{lemma}

The prescribed order in Lemma~\ref{le:order} can differ from the
cyclic order. We will order the rows by the first time we query
their attachments. Appendix~\ref{sec:orderproof} proves the lemma.

\begin{lemma}[Prescribed matching, Liu, Yang and Zeng~{\cite[Lemma~3.1]{LYZ}}]
\label{lem:prescribe}
Put $t_*=10^{52}$ and $d_*=10^9$. Let $A$ be a $t_*$-tough graph
of order at least three, let $e=z_1z_2$ be an edge of $A$, and
let $P_1,\ldots,P_m$ be disjoint sets of $d_*$ vertices of $A$.
There are representatives $w_i\in P_i\setminus\{z_1,z_2\}$ such
that for every matching $J$ on a subset of $\{w_1,\ldots,w_m\}$
the graph $A+J$ has a Hamilton cycle containing $e$ and all edges
of $J$. Missing pairs in $J$ are added as edges.
\end{lemma}

The representatives are chosen before the matching is specified.
Appendix~\ref{app:matching} details this order of choices in the
construction of Chen, Folz and Shan~\cite{CFS}. All references to
their numbered results use version~1.

\begin{corollary}[Path absorption]\label{lem:absorb}
Let $A$ be as in Lemma~\ref{lem:prescribe}. Take vertex-disjoint
paths outside $A$ and give each end incidence a list of $d_*$
neighbors in $A$, with all lists disjoint. A singleton has two
end incidences. There is a cycle spanning $A$ and the paths that
retains every path edge and uses only the graph on $A$, the paths
and the listed attachments. This includes the empty family of paths.
\end{corollary}
\begin{proof}
Fix any edge of the connected graph $A$ and apply
Lemma~\ref{lem:prescribe} to the lists. For each path with ends
$u,v$ let $x,y$ be their representatives. Prescribe the matching
of all such pairs $xy$. In the resulting cycle replace $xy$ by
$xu$, the path from $u$ to $v$, and $vy$. The replacements have
disjoint interiors and remove every edge that might have been
added. For a singleton the inserted segment is $xuy$.
\end{proof}

\begin{lemma}[Bounding the use of an edge set]\label{lem:cross}
Let $F\subseteq E(G)$ and $A=\alpha(G-F)$, where $G-F$ retains every
vertex. If $G$ is Hamiltonian, some Hamilton cycle uses at most
$63 K A$ edges of $F$, where $K=10^{112}$ is the constant in
Lemma~\ref{le:order}.
\end{lemma}
\begin{proof}
Orient a Hamilton cycle minimizing the number $m$ of its edges in $F$.
If $m>63KA$, select disjoint rows of four consecutive vertices starting
with edges of $F$. Greedy selection gives at least $m/7$ rows, since
one start excludes at most seven starts including itself, cyclically.
For rows $(a_i,b_i,c_i,d_i)$, take the three graphs in the ordered
rerouting lemma to be the subgraphs of $G-F$ induced respectively on
the first, the two middle, and the last columns. Include also all
$b_ic_i$ in the middle graph. The sum of their independence numbers
is at most $3A$, so more than $9KA$ rows suffice. Rerouting deletes at
least one first edge. Every allowed edge of $F$ is already on the old
cycle. This contradicts minimality.
\end{proof}

\subsection{Parameters and algorithmic inputs}\label{sec:scale}

For an integer trial threshold $q$ let
$h_q=\lceil\log(q+4)\rceil$ and $j_q=\lceil\log h_q\rceil$.
Choose the smallest power of two $f\ge 8$ with $f^2\ge h_qj_q^2$.
As $q\to\infty$,
\[
 f=\Theta(\sqrt{\log q}\,\log\log q),\qquad
 \log f=\Theta(\log\log q),\qquad
 \sigma_q=(q/f)\log f=\Theta\!\left(\frac{q}{\sqrt{\log q}}\right).
\]
Every fixed power of $f$ is polylogarithmic in $q$. In particular,
$f^3/\log q\to\infty$, $q/f^{41}\gg\log(q f^{12})$, and
$\log^2 q+f^{64}=o(\sigma_q)$. Both constructions use
\begin{equation}\label{eq:scales}
\begin{aligned}
 p&=1/f, &s_0&=4d_*, &t&=\max\{2s_0 f,2t_*^2 f+1\},\\
 T&=\Theta(f^{16}), &t_0&=\Theta(f^{64}), &T_0&=\Theta(f^{64}).
\end{aligned}
\end{equation}
Fix the multipliers in $T,t_0,T_0$ in this order, following
Sections~\ref{sec:secure} and~\ref{sec:localcheck}. Choose the
absolute threshold $q_0$ last, so that all asymptotic estimates
below hold for $q\ge q_0$.

We count the enumerations separately from the tests they invoke.
The enumerations take $\cost$ time if each test costs one step.
On graphs of order $O(qf^{400})$, Corollary~\ref{cor:select}
finds an independent $q$-set or certifies its absence in time
$2^{O\left(q(\log\log(4+q))^2/\sqrt{\log(2+q)}\right)}\poly$.
On graphs of the same order with independence number $O(q)$,
Lemma~\ref{lem:cycle} decides Hamiltonian Cycle in time
$2^{O\left(q\log\log(4+q)/\sqrt{\log(2+q)}\right)}\poly$.
Both tests are deterministic.

\section{Cumulative cost of refining the partition}\label{sec:refine}

The refinement process makes two kinds of splits. Removing vertices
from $G-W$ can split a component into new labels. Splitting a block
of labels restricts the attachment choices without changing the graph.
We use the first kind of split to pay for the second.

\paragraph{Why the stage costs overcount.}
Consider a hub and $R$ leaves. For each leaf take two exterior
vertices with two slots each and no fixed edges. Give every slot
a private list in the hub and one alternative in its leaf, with
all these choices disjoint. An assignment outside a private list
is exceptional.

At stage $j$ keep the first $j$ leaves separate and merge the others
with the hub. A connected even projection needs at least two
incidences at each separate leaf. Exactly $2j$ exceptions suffice.
For each separate leaf send one slot of each of its two exterior
vertices to the leaf and the other to the hub. Send all remaining
slots to the hub. The sum of the stage minima is
$2\sum_{j=1}^Rj=R(R+1)$, yet only $2R$ slots ever need to switch.
To avoid counting the same assignments repeatedly, we charge each
resource when it is removed and count the final choices once.

\paragraph{Setup.}
Fix positive integers $D,c,t_0,T_0$ with
$T_0\ge64(4t_0+2c)$.  Let $G$ be Hamiltonian and let $S\subseteq V(G)$.
Suppose $G-S$ has $r_0$ components, each $T_0$-tough and of order
at least $T_0+1$.  Put $K=10^{112}$, the constant of the ordered
rerouting lemma (Lemma~\ref{le:order}), and $L=192KD$.
We analyze a refinement guided by a Hamilton cycle. The algorithm
will use the resulting bounds without knowing this cycle.

\subsection{The refinement process}

Fix a Hamilton cycle $C$. Start with exterior $W=S$ and residual
graph $H=G-W$. Write $C[W]$ for the cycle edges internal to $W$.
Each $u\in W$ owns $2-\deg_{C[W]}(u)$ slots, numbered from one.
A slot can use any neighbor of $u$ in $H$. The \emph{actual contacts}
of $u$ are its neighbors in $H$ along $C$. Slot identities depend
only on $C[W]$. Querying any slot reveals all actual contacts of its
owner, so we need no ordering of those contacts.

The labels are the components of $H$. Initially the partition
$\mathcal B$ consists of a single block if $H$ is nonempty. Our
invariant is that \emph{all choices for any one slot belong to a
single block}. A vertex entering $W$ stays there. When a label loses
vertices, all remaining components inherit its block. Drop empty
blocks. While $H$ is nonempty, perform the first applicable action
below. Stop if none applies. For all tests and tie breaking we use
only the graph, the partition, $W$ and $C[W]$. Once an action has
been chosen it may query the actual contacts of specified owners.

\paragraph{Physical splits and small components.}
Move a component of order at most $t_0$ into $W$.
If instead a component fails $t_0$-toughness, choose a cut in
that component of size less than $t_0s$ leaving $s\ge2$ components.
Move the cut into $W$.  Each vertex moved by either operation
has all remaining neighbors in descendants of its former label.

\paragraph{Hall queries.}
For slots $I$, let $N_H(I)$ be the union of their owners'
neighborhoods in $H$.  If there is a set $I$ of slots with
\[
                         |N_H(I)|< D|I|,
\]
query it. Move into $W$ the set of all actual contacts of its
owners. In particular, each queried owner loses all its slots,
even if only one of them was in $I$. The vertices moved were
inside labels, so their surviving neighbors still belong to a
single block apiece.

\paragraph{Opportunity splits.}
Within each block form the multigraph on its labels having an
\emph{opportunity edge} $(i,y,z)$ whenever slot $i$ can use either
$y$ or $z$ and their labels are distinct. The three resources of
this edge are the slot and the two vertices of $H$. Deleting a
resource for this test removes every edge using it and leaves the
label set intact.
If deleting $b$ resources in some block leaves $s>1+b/c$
components in that multigraph, partition the block into those
$s$ classes. This includes the case $b=0$. Move into $W$ the
deleted physical vertices and all actual contacts of the owners
of the deleted slots. At most $2b$ vertices move.

Every old owner with a surviving slot had no slot deleted.
Any two of its surviving choices in different classes would have
given an undeleted edge between those classes.  New owners arose
within individual labels. Thus the block invariant still holds.
This is the only action that can strictly refine a block without
increasing $|W|$, so the process terminates.

\paragraph{Terminal state.}
Unless $W=V(G)$, the residual labels are $t_0$-tough of order at
least $t_0+1$.  Hall's theorem on $D$ copies of each slot gives
a \emph{private list} $P_i$ of $D$ choices for each slot $i$, with
all lists pairwise disjoint. If there are $b_0$ blocks,
deleting any $b$ slots and vertices from the opportunity multigraph
leaves at most $b_0+b/c$ components, by summing over blocks.
Each block itself is connected by the test with $b=0$.
Contracting each residual component in $C$ and discarding interior
loops gives a connected even multigraph on the exterior vertices
and the labels. Both incidences at a doubly used contact count in
this projection.

\subsection{A single cycle controls every prefix}

We need a single cycle whose exterior stays small at every stage.
Section~\ref{sec:localcheck} uses the estimate at the first prefix
where the exterior would otherwise become too large.

\begin{lemma}[Cumulative refinement bound]\label{lem:refine}
Among Hamilton cycles minimizing $m=|E(C)\cap E_G(S,V(G)\setminus S)|$,
one can choose a cycle for which \emph{every} prefix of the process,
with current exterior $W$, satisfies
\begin{equation}\label{eq:refbound}
 |W\setminus S|\ \le\
 2\bigl(8m+14c r_0+24K(2+L)\alpha(G[W])\bigr).
\end{equation}
In particular the right side is $O(m+q)$ whenever
$r_0,\alpha(G[W])=O(q)$ and $D,c$ are absolute constants.
\end{lemma}

\begin{proof}
Record the number of slots before each action and pad the sequence
with zeros after termination. Among cycles minimizing $m$, choose
one that minimizes this sequence lexicographically. Fix any prefix
and put $x=|W\setminus S|$ and $w=\alpha(G[W])$.

We first count the vertices moved by actions other than Hall
queries. To control the queries, we show that too many of them
would let us reroute the cycle and decrease the slot sequence.
Whenever a physical component leaves $s\ge2$ nonempty components
after any action, count $s-1$ towards $Q$. This includes
disconnections caused by queries and by opportunity splits.
Keep an abstract tree per initial component, branching each time
it splits and retaining even a leaf which is later entirely
consumed. Thus tree $j$ has $1+Q_j$ leaves with $\sum_jQ_j=Q$.
For a consumed leaf keep a representative from its last nonempty
state. For a surviving leaf keep its whole remaining component.
Distinct leaves are anticomplete. They belong to different initial
components or lie in separate components at their first divergence.

Let $h$ count initial components that disappear without ever
branching. In a tree with $Q_j>0$, restore the chosen representative
of each consumed leaf to the remaining graph. The result has at
least $1+Q_j$ components. By $T_0$-toughness, the vertices outside
the restored graph number at least $T_0(1+Q_j)$. Each of the $h$
nonbranching trees that disappeared also accounts for at least
$T_0$ vertices. These charges are disjoint, whence
\begin{equation}\label{eq:physcharge}
                         Q+h\le x/T_0.
\end{equation}
Every small component moved wholesale is a leaf. A branching tree
has $1+Q_j\le2Q_j$ leaves, so at most $2Q+h\le2x/T_0$ small
components were moved. Explicit toughness cuts move at most $2t_0Q$
vertices in total, since $s\le 2(s-1)$ for $s\ge2$. Together the
two operations move at most $4t_0x/T_0$ vertices.

The potential $\Phi=\sum_{B\in\mathcal B}(|B|-1)$ is nonnegative
and starts at $\Phi_0=\max\{r_0-1,0\}$. A physical split adds its contribution to
$Q$, a disappearing label cannot increase the potential, and
a block split into $s$ classes spends $s-1$ units before any
physical deletions. Consequently, over the entire prefix,
\begin{equation}\label{eq:oppcharge}
                \sum_{\rm opportunity\ splits} b
                   \le c(\Phi_0+Q-\Phi)\le c(r_0+Q).
\end{equation}
In particular the estimate charges only new classes, irrespective
of which choices might have worked at earlier stages.

\paragraph{From Hall queries to rows.}
Declare all vertices moved by non-Hall actions to be roots. Among
vertices moved by a Hall query, declare those reached by a queried
owner in $S$ to be roots as well. For each other vertex choose one
queried owner as parent along an actual edge of $C$. The number
$R$ of roots satisfies
\[
            R\le m+2c r_0+(4t_0+2c)x/T_0.
\]
The chosen edges form a forest on $W\setminus S$. Every nonroot
has one parent, parents enter $W$ earlier than their children, and
all chosen edges lie on $C$. In particular the maximum degree is
two, and each nonroot has at most one child.
Deleting roots leaves at most $2R$ directed paths, singletons
included. Divide each into consecutive groups of four, dropping
at most three vertices per path. Keep the groups traversed in
the forward direction for the better of the two orientations
of $C$. With $p$ retained rows we have
\begin{equation}\label{eq:refrows}
                             x\le7R+8p .
\end{equation}

For row $(a_i,b_i,c_i,d_i)$ write $\tau_i$ for the query moving
$b_i$. The row vertices enter $W$ in strictly increasing order.
Order the rows by $\tau_i$ with arbitrary fixed tie breaking.
In the first-column graph $G_1$ retain edges of $G$ whose two
endpoints are both in the exterior immediately before the earlier
of their two queries. In the middle and last graphs use all
induced edges on the two middle columns together and on the last
column, respectively. In particular each middle row edge is allowed.

\paragraph{Bounding the first-column independence number.}
Every queried owner loses all slots permanently. Thus the sum of
$|I|$ over the Hall queries of the prefix is at most $m+2x$.
Let $Z$ be independent in $G_1$. For an edge of $G[Z]$ its endpoints
have different query times. The later endpoint $v$ was still in
the residual graph at the earlier query $j$, or the edge would
belong to $G_1$. Record $(j,v)$ once even if several earlier
endpoints give the same pair. The Hall tests bound the total
number of pairs by $D(m+2x)$.

Color queries independently and uniformly with $L$ colors, giving
each first vertex the color of its query. For every recorded pair
whose two query colors agree, remove the later vertex. In expectation
at most $D(m+2x)/L$ vertices are removed. The remainder in each
color is independent in $G[W]$, so
\[
                   \alpha(G_1)\le Lw+D(m+2x)/L .
\]

\paragraph{Why earlier refinements are preserved.}
Suppose $p>3K(2w+\alpha(G_1))$. Lemma~\ref{le:order} gives a
Hamilton cycle $C'$ that changes only edges internal to selected
rows, with all new edges in the three allowed graphs. Each selected
first vertex keeps its preceding edge. At the earliest selected
row, a first-column join replaces the first edge. No selected
vertex lies in $S$, so $m$ is unchanged.

Let $j$ be the earliest selected $\tau_i$. Compare the processes
up to the start of query $j$. While the states agree, the only
selected vertices already in the exterior are first vertices.
Their old successors are still outside. Thus $C'[W]$ contains
$C[W]$ at that state, where here $W$ denotes the current exterior.
Strict containment decreases the recorded slot count, contradicting
minimality. Otherwise the induced edge sets coincide, so the
deterministic tests, slot names, resource choices and action agree.
No owner whose contacts were requested earlier by a Hall query
or an opportunity split can be a selected first vertex. Such a
request would already have moved its successor. Thus all requested
contacts agree. All physical vertices selected for deletion agree
as well, and the same vertices move. This proves the comparison
by induction, including actions exposing no vertices.

At the start of query $j$ the forced first-column join has
both endpoints in the exterior, by the definition of $G_1$.
This edge was absent from $C$ because distinct first vertices
of disjoint rows are nonconsecutive. No exterior edge has been
deleted. Hence the slot count strictly decreases at this step.
If the modified process has just terminated, its padded zero
still beats the positive count for query $j$. In either case
we have a contradiction.

\paragraph{Conclusion.}
We have proved $p\le3K(2w+\alpha(G_1))$. Substituting this and
the bounds on $R$ and $\alpha(G_1)$ into~\eqref{eq:refrows} gives
\[
 x\le 7m+14c r_0+24K(2+L)w+
       \frac{24KD}{L}m+
       \left(\frac{7(4t_0+2c)}{T_0}+\frac{48KD}{L}\right)x .
\]
The last coefficient is less than $1/2$ and $24KD/L\le1$.
This proves~\eqref{eq:refbound}.
\end{proof}

\section{Choosing the attachments only once}\label{sec:choose}

At termination the private lists give distinct contacts. An
arbitrary choice from these lists may disconnect the projection
or leave a label of odd degree. We use four spanning trees per
block to correct both defects. To keep enough vertices available
for sampling, we choose the trees and a tough reserve together.

\subsection{Packing spanning trees with disjoint resources}

We use the following criterion of Chen, Folz and
Shan~\cite[Lemma~3.6]{CFS}. In a multigraph with specified pairs of
conflicting edges, choose any $h$ such pairs. Remove the edges of
the chosen pairs and all edges conflicting with them. If this
increases the component count by at most $h$ for every choice, the
graph has a spanning forest with one tree per component and no
conflicting pair.

\begin{lemma}[Packing against resource deletions]\label{lem:extract}
Let a multigraph on the labels have $b_0$ connected components.
Each edge is a candidate $(i,y,z)$ using an active slot $i$ and
two physical vertices $y,z$ in its distinct endpoint labels.
There can be arbitrarily many candidates per slot or vertex.
Fix pairwise disjoint private lists of physical vertices, each of
size at most $D\ge1$. Suppose deleting any $b$ slots and physical
vertices in total, with all candidates using them, leaves at most
$b_0+b/C$ components, counting isolated labels.
If $C\ge m(2+4D)$, one can select $m$ spanning trees per component
so that no two selected candidates use the same slot, share a
physical vertex or meet a common private list.
\end{lemma}
\begin{proof}
Take the disjoint union of $m$ copies of the multigraph. Declare
two edges in any copies to conflict whenever their candidates
violate one of the three restrictions, including different copies
of the same candidate. For any $j$ conflicting pairs, collect the
slots and physical vertices of their at most $2j$ candidates.
Replace each collected physical vertex in a private list by that
entire list. There are at most $(2+4D)j$ resources altogether.
Deleting these resources in every copy removes all edges of
the pairs and all edges conflicting with them. The number of
remaining components is at most
\[
                  mb_0 + m(2+4D)j/C \ \le\ mb_0+j .
\]
The conflict-free forest criterion~\cite[Lemma~3.6]{CFS} gives
a spanning forest with one tree per original component of each
copy and no conflicting pair, as required.
\end{proof}

In particular, each private list loses at most two vertices if we
set aside both endpoints of every selected candidate. This explains
the two extra choices per slot in Section~\ref{sec:secure}.

\subsection{Four trees suffice for connectivity and parity}

We first show how to reserve endpoints for connectivity and still
leave enough choices to correct the degree parities. The following
selection argument uses two copies of the binary incidence space.

\begin{lemma}[Two trees with fixed representatives]\label{lem:anchors}
Let $E$ be the disjoint union of four spanning trees on the same
$b\ge 2$ vertices, distinguishing parallel edges. Associate each
edge with a different slot. Suppose all slots, including any extra
slots, are partitioned into groups of size at least two. There are
two edge-disjoint spanning trees in $E$ whose combined set of slots
omits at least one slot in every group.
\end{lemma}
\begin{proof}
Call a group full if all its slots occur in $E$, and let $f$ be the
number of full groups. Put $s=b-1$. Work over $\mathbb F_2$ in the
direct sum of two copies of the even-weight subspace of
$\mathbb F_2^b$ and a space of dimension $f$. For every edge $e$
offer its incidence vector in either of the first two summands.
If its group is full, offer also that group's unit vector in the
third summand. We seek a basis using at most one offer per edge.

For $A\subseteq E$, the incidence vectors of $A$ have rank at least
$|A|/4$, by restricting to whichever of the original four trees
contains the most edges of $A$. At most $|E\setminus A|/2$ full
groups miss $A$ entirely. Thus the rank of all offers from $A$ is
at least
\[
              |A|/2+f-|E\setminus A|/2
              =2s+f-|E\setminus A|.
\]
Add $|E|-(2s+f)\ge0$ new independent coordinates, offering every
new unit vector at each edge. For each nonempty $A$ the augmented
offers now have rank at least $|A|$.

For clarity, this rank condition suffices to choose one independent
representative per edge. Induct on the number of edges, the cases
of zero or one being immediate. If a nonempty proper subset has
rank equal to its size, first choose representatives there, then
work modulo their span on the remaining edges. The rank condition
in the quotient follows by adjoining the tight subset to each set
of remaining edges. Otherwise choose any nonzero representative at
one edge and contract it. Every nonempty subset of the remaining
edges had at least one unit of slack, so induction applies.

The representatives form a basis of the augmented space. Discard
the new unit vectors. Each of the first two summands now has a
basis of incidence vectors, hence a spanning tree. The third
summand uses one edge of every full group, leaving the required
unused slot in each. Nonfull groups already have an extra slot.
\end{proof}

Let $\Lambda$ be a nonempty set of labels partitioned into blocks
$\mathcal B$. Consider exterior vertices with fixed edges and
unfilled incidences, called slots, giving degree two at each
exterior vertex when slots are counted. Each available attachment
vertex $y$ lies outside the exterior and has a label $\iota(y)$.
A slot $i$ has an old choice $y_i$ and a private list $P_i$.
The private lists are pairwise disjoint, but an old choice may
belong to a private list. For the initial projection, attach every
slot to the label of its old choice, counting both incidences
if two slots use the same vertex. We assume this gives a connected
even multigraph on the exterior vertices and all labels. This
holds in particular when contracting all interior parts of a
Hamilton cycle and discarding the resulting loops. The new projection will use distinct contacts.

For every slot $i$, all its private choices and both endpoints
of every candidate $(i,y,z)$ must have labels in the block of
$\iota(y_i)$. The endpoints are allowed choices of $i$, and their
labels are the ends of the opportunity edge. Two candidates
conflict if they use the same slot, share a physical vertex or
meet a common private list, including across copies.

\begin{lemma}[Simultaneous realization]\label{lem:static}
In each block $B$ suppose four spanning trees of opportunity edges
have been selected, with no conflicts anywhere among the selected
candidates. Singletons require no selections. For every selected
candidate $(i,y,z)$ suppose both $y$ and $z$ remain available.
For each unselected slot suppose at least one private choice
remains available outside the selected resources.
Then the slots admit distinct available attachments giving a
connected even multigraph on all exterior vertices and labels.
Only the selected slots can require a fallback outside their
surviving private choices, so at most
$4\sum_{B\in\mathcal B}(|B|-1)$ such fallbacks are needed.
\end{lemma}
\begin{proof}
Fix one such private choice at every unselected slot. The choices
are distinct by disjointness of the lists. At every selected slot
the two options can be used independently and without collision.

Initially identify the labels of each block. The resulting graph
is connected and even for any settings of the selected slots.
Indeed, it is the quotient of the initial projection because each
slot stays attached to its own block regardless of its setting.

Separate the labels of one block $B$ at a time, preserving
connectivity and even degrees after each step. A singleton needs
no work. Hold all other choices fixed. Before separating $B$,
delete its contracted vertex. Group its former incident ends
according to the component containing the other endpoint. Every
group has positive even size by connectivity and degree parity.
Apply
Lemma~\ref{lem:anchors} to the four trees of $B$. Denote the two
resulting trees by $T_1,T_2$. Fix the settings of all other slots
of $B$ and designate one fixed slot per group as its anchor.

After separating $B$, connectivity is equivalent to connectivity
on the labels of $B$ obtained by joining every slot label to its
group's anchor label. Indeed, each outside component connects
exactly the labels incident to its group. Delete any one coordinate
of the binary incidence vectors on $B$. If a slot of $T_1$ has
options with labels $u,v$ and anchor label $a$, its two possible
rows are the reduced vectors of $e_u+e_a$ and $e_v+e_a$. Their
sum is the reduced vector of $e_u+e_v$. The determinant with all
these sums as rows is one, since $T_1$ is a tree. Multilinearity
therefore gives simultaneous choices with nonsingular determinant.
These rows alone certify connectivity, and the slots of $T_2$
are still free.

The parity vector on $B$ has even weight, since its
contracted degree was even. Changing a setting in $T_2$ adds
the incidence vector of the corresponding opportunity edge.
Those vectors span the entire even-weight subspace, so some
changes correct all parities. No outside degree changes and all
anchor and $T_1$ settings stay fixed. This completes the induction.
\end{proof}

\subsection{How many bonds can contain one edge?}

Sampling a resource can remove an opportunity edge. To control
the dependence among the cut tests, we bound the number of tests
that can involve a given edge. It suffices to consider \emph{bonds},
the inclusion-minimal nonempty edge cuts. In a connected graph,
both sides of a bond are connected.

\begin{lemma}[Counting bonds]\label{lem:cutcount}
Let $G$ be a finite connected multigraph with unit edge resistances
and effective resistance diameter at most $C$. For every $\ell\ge1$,
each edge of $G$ belongs to at most $\kappa(C)^\ell$ bonds of
size $\ell$, where
\[
 \kappa(C)=\left\lceil 3\bigl(128\mathrm e(2C+2)\bigr)^2\right\rceil .
\]
\end{lemma}
\begin{proof}
We adapt the walk of Easo, Severo and Tassion~\cite[Sections~7--8]{EST}.
Fix an edge $uv$, with its ends in this order. It suffices to give
one experiment that identifies each bond of size $\ell$ through
$uv$ with probability at least $\kappa(C)^{-\ell}$.

Discard loops, which belong to no bond. For $\ell=1$ the only
candidate is $\{uv\}$. For $\ell\ge2$, give each edge its own
midpoint and each new edge unit resistance. The resulting graph
$\widehat G$ has resistance diameter at most $D=2C+2$. Indeed,
subdivision doubles the resistance between original vertices.
Each midpoint is within resistance one of an endpoint, so the
claim follows by the triangle inequality.

Start a simple random walk at the midpoint $o$ of $uv$. Independently
choose $J$ uniformly from $\{0,\ldots,2\ell\}$. Observe the walk
up to its $J$th return to $o$, with $J=0$ denoting time zero.
These returns occur almost surely since $\widehat G$ is finite
and connected. Let $W$ be the set of vertices visited by then.

\paragraph{The walk on the boundary.}
Fix a candidate bond and let $U$ be its set of midpoints.
Then $o\in U$ and $\widehat G-U$ has exactly two components,
$A$ containing $u$ and $B$ containing $v$. Every $x\in U$ has
one neighbor $a(x)$ in $A$ and one in $B$.

In the full walk, record successive visits to $U$ until the walk
enters $B$. Let $P(x,y)$ be the probability that the next recorded
visit after $x$ is at $y$, allowing $y=x$. Path reversal gives
$P(x,y)=P(y,x)$ since both endpoints have degree two. Each row
sums to $1/2$, the probability of stepping into $A$ and hence
returning to $U$ before entering $B$.

For every partition $U=L\sqcup R$ into two nonempty sets we claim
\begin{equation}\label{eq:bondconductance}
 P(L,R):=\sum_{x\in L,\,y\in R}P(x,y)
       \ge \varepsilon,\qquad \varepsilon=\frac{1}{32D}.
\end{equation}
Let $h$ be harmonic on $A$ with boundary values zero on $L$ and
one on $R$. Thus $h(a(x))$ is the probability of first hitting
$U$ in $R$ from $a(x)$. Summing the current into $L$ at unit
voltage gives
\[
 \mathcal E(h):=\sum_{xy\in E(\widehat G[A\cup U])}
                  (h(x)-h(y))^2
    =\sum_{x\in L}h(a(x))=2P(L,R),
\]
where each undirected edge is counted once. The last equality
accounts for the first step from $x$ to $a(x)$.

Along a path from $L$ to $R$ in $\widehat G[A\cup U]$, either
some edge has voltage drop at least $1/2$ in absolute value or
some vertex has voltage in $[1/4,3/4]$. In the first case
$\mathcal E(h)\ge1/4$. In the second, extend $\min\{h,1-h\}$ by
zero to all of $\widehat G$. This function vanishes on $U$, so
the extension adds no energy. Its energy is at most $\mathcal E(h)$
and its value differs from that at $o$ by at least $1/4$ somewhere.
By the resistance bound and the Dirichlet principle, its energy is
at least $(1/4)^2/D$. This proves~\eqref{eq:bondconductance}.

\paragraph{Covering the boundary and returning.}
We show that the process with transition matrix $P$ visits all
of $U$ and returns to $o$ within $2\ell-2$ transitions with
probability at least $(\varepsilon/(4\mathrm e))^{2\ell}$.

Make two independent batches of $\ell-1$ independent draws each.
In each draw choose the ordered pair $(x,y)$ with probability
$P(x,y)/\ell$, leaving the draw blank with probability $1/2$.
Treat each pair as a separate undirected edge. Within a batch,
if there are $r\ge2$ components, summing~\eqref{eq:bondconductance}
over their vertex sets shows that the next draw merges two of
them with probability at least $r\varepsilon/\ell$. Each crossing
pair is counted at its first endpoint. Thus a batch forms a
spanning tree with probability at least
\[
 \prod_{r=2}^{\ell}\frac{r\varepsilon}{\ell}
 =\ell!\left(\frac{\varepsilon}{\ell}\right)^{\ell-1}
 \ge(\varepsilon/\mathrm e)^\ell .
\]

If both batches form trees, keep the first tree and root the
second. Process its nonroot vertices from the leaves up, adding
the parent edge whenever the current degree is odd. The root is
then even too. Start an Euler tour at $o$ and truncate it at the
first return to $o$ after visiting all of $U$.

Let $\Gamma$ be the set of \emph{distinct vertex sequences} so
obtained. For $\gamma=(x_0,\ldots,x_k)\in\Gamma$ put
$p(\gamma)=\prod_{i=1}^kP(x_{i-1},x_i)$. Its steps use distinct
draws, even for parallel edges. A union bound over injections
into the draw positions, allowing either orientation, bounds the
probability of realizing $\gamma$ by
\[
 (2\ell-2)^k(2/\ell)^k p(\gamma)\le4^k p(\gamma).
\]
Every successful pair of trees realizes some $\gamma\in\Gamma$.
By independence of the batches and $k\le2\ell-2$,
\[
 (\varepsilon/\mathrm e)^{2\ell}
 \le 4^{2\ell}\sum_{\gamma\in\Gamma}p(\gamma).
\]
No sequence is a proper prefix of another, by the stopping rule.
The strong Markov property gives probability $p(\gamma)$ for
each initial sequence $\gamma$ of the recorded walk. The sum is
therefore a lower bound on the probability of covering $U$ and
returning to $o$ within $2\ell-2$ transitions.

\paragraph{Recovering the bond.}
On this event the first return after covering $U$ is among the
first $2\ell-2$ returns of the original walk. Conditional on the
walk, $J$ selects that return with probability $1/(2\ell+1)$.
Then $U\subseteq W\subseteq A\cup U$. Thus $B$ is exactly the component
of $v$ in $\widehat G-W$. We recover the bond from
\[
                     U=N_{\widehat G}(B)\setminus B .
\]
Each midpoint identifies one original edge, even among parallel
edges. Hence different bonds have disjoint success events, each
of probability at least
\[
 \frac{1}{2\ell+1}\left(\frac{\varepsilon}{4\mathrm e}\right)^{2\ell}
 \ge \bigl[3(128\mathrm e D)^2\bigr]^{-\ell}
 \ge \kappa(C)^{-\ell},
\]
where $2\ell+1\le3^\ell$. Summing over bonds proves the lemma.
\end{proof}

A union of many spanning trees can have large resistance diameter.
The following decomposition lets us apply Lemma~\ref{lem:cutcount}
to smaller multigraphs while retaining control of every original cut.

\begin{lemma}[Blocks for the cut tests]\label{lem:cutblocks}
Let a loopless multigraph have $D\ge1$ edge-disjoint spanning trees.
Set $c=2-2^{3/4}$ and $C_0=400/c^2$. By restricting and contracting
the graph we can record edge-disjoint multigraphs, each with
minimum cut at least $cD$ and resistance diameter at most $C_0$.
If a set of original edges retains minimum cut at least $b$ in
every recorded graph, it does so in the original graph as well.
\end{lemma}
\begin{proof}
While at least two vertices remain, choose an inclusion-minimal
set $S$ of size $s\ge2$ inducing at least $D(s-s^{3/4})$ edges.
The whole graph qualifies by the tree packing. Record a graph $Q$
on $S$ with any $\lceil D(s-s^{3/4})\rceil$ of these edges.
Contract $S$ and discard loops. This removes the recorded edges,
and each original tree still contains a spanning tree in its image.

For any nontrivial original cut, consider the first contraction
that merges vertices on opposite sides. Every earlier contraction
stayed on one side, so the corresponding cut in $Q$ lies in the
original cut. This proves the transfer of minimum cuts.

\paragraph{Expansion.}
Every $A\subseteq S$ spans at most $D|A|$ edges of $Q$.
For $1\le u=|A|\le s/2$, minimality applied on both sides gives
\[
 |\partial_Q A|\ge D\bigl(u^{3/4}+(s-u)^{3/4}-s^{3/4}\bigr)
             \ge cD u^{3/4},\qquad c=2-2^{3/4}.
\]
Here the increment $(v+u)^{3/4}-v^{3/4}$ decreases for $v\ge u$.

\paragraph{Resistance.}
We need no upper bound on the maximum degree.
For a nonnegative function $f$ supported on at most half the vertices
and normalized by $\sum_x f(x)^4=1$, write $E=\sum_{xy}(f(x)-f(y))^2$
and $Z=\sum_x \deg_Q(x)f(x)^4$, counting edge multiplicities.
Integrating the cut estimate over the superlevel sets of $f^3$ gives
\[
 cD\le\sum_{xy}|f(x)^3-f(y)^3|\le 3\sqrt{EZ}.
\]
Indeed the integral of the $3/4$ power of the level-set size bounds
$\|f^3\|_{4/3}=1$ from below by the triangle inequality. Similarly,
the internal edge bound integrated over the levels of $f^4$ gives
$\sum_{xy}\min\{f(x)^4,f(y)^4\}\le D$. Consequently
\[
 Z\le2D+\sum_{xy}|f(x)^4-f(y)^4|\le2D+4\sqrt{EZ},
\]
by Cauchy--Schwarz and $f\le1$. Hence $Z\le4D+16E$. If
$E<c_1D$ for $c_1=c^2/100$, then
$9EZ<9c_1(4+16c_1)D^2<c^2D^2$, a contradiction.

Now take any voltage equal to zero and one at two specified
vertices. Subtract a median. The positive and negative parts
are each supported on at most half the vertices, and one has
maximum at least $1/2$. It has $\ell^4$ norm at least $1/2$ and
no greater energy than the original voltage. Rescaling the preceding
bound gives energy at least $c_1D/4$. Minimizing over voltages
bounds the resistance diameter by $4/(c_1D)\le C_0$.
\end{proof}

\subsection{Choosing trees and a tough reserve simultaneously}

Sampling vertices for expansion can destroy a whole cut. Reserving
all tree resources first can leave too few neighbors for expansion.
We therefore pack more trees than we need, sample while protecting
the cuts, and choose the final trees together with the paths that
connect the sample.

\begin{lemma}[Simultaneous trees and reserves]\label{lem:jointreserve}
Let $C,j,t$ be positive integers. There are polynomially bounded
thresholds $m=\mathfrak m(C,j)$ and $T=\mathcal T(C,j,t)$ with the
following property. For fixed $C,j$, we may take $T=O(t^4)$.
Let $(H_i)$ be a finite family of disjoint $T$-tough graphs of order
at least $T+1$. Consider a finite family of multigraphs, each with at least $m$
edge-disjoint spanning trees. Each edge uses at most $C$ resource
vertices in the union of the $H_i$, and each resource is used by at
most $C$ edges across the family. Each edge may also conflict with
at most $C$ other edges, possibly in other graphs.

One can select $j$ edge-disjoint spanning trees in each multigraph
so that all selected edges are mutually compatible and use pairwise
disjoint resource sets. Let $U$ be the union of those sets. Each
$H_i$ has a set $A_i\subseteq V(H_i)\setminus U$ such that
\begin{align*}
 |N_{H_i}(I)\cap A_i| &\ge t|I|
       &&\text{for every independent }I\subseteq V(H_i),\\
 H_i[B] &\text{ is }t\text{-tough}
       &&\text{for every } A_i\subseteq B\subseteq V(H_i).
\end{align*}
\end{lemma}

\begin{proof}
Discard loops and set aside one-vertex graphs, which need only
empty trees. We use the conflict-free forest criterion twice.
In a graph of minimum cut $b>0$, deleting $z$ edges adds at most
$2z/b$ components. To see this, sum the original cuts of the
remaining components if there is more than one.

\paragraph{First packing.}
Take $D=100(C+j+1)^2$ and $m=4D(1+C+C^2)$. Use $D$ copies of
each multigraph. Declare copies of the same edge, conflicting
edges and edges sharing a resource to be in conflict across all
copies. Counting itself, each edge conflicts with at most
$D(1+C+C^2)$ edges. Each copy has minimum cut at least $m$.
Thus $h$ conflicts increase the component count by at most
$4hD(1+C+C^2)/m=h$. Keep the resulting $D$ trees in each graph
and discard all other edges. Their union is its \emph{opportunity
graph}. All retained edges are compatible and their resource sets
are pairwise disjoint.

\paragraph{Sampling while protecting cuts.}
Apply Lemma~\ref{lem:cutblocks} to each opportunity graph and use
its constants $c,C_0$. Put $K_{\rm b}=\kappa(C_0)$. Each resource
occurs on at most one retained edge, and each such edge belongs
to at most one recorded multigraph. By Lemma~\ref{lem:cutcount}, at most
$K_{\rm b}^\ell$ bonds of size $\ell$ can therefore involve a
given resource.

The following parameters are local to this proof. Set
\begin{align*}
 p&=\frac{1}{C(8K_{\rm b})^8},\quad s=8t,\quad M=100s,\quad
 N=1+s+1/p,\quad g=2N^4,\\
 T&=\max\{2g,100s(2C+8)(1+2/p)\}.
\end{align*}
For fixed $C,j$ this gives $T=O(t^4)$. Since $g$ is even, each
$H_i$ has a $g$-factor by~\cite[Theorem~3.2]{CFS}. Every independent
set $I$ has at least $1.04g|I|$ neighbors. Indeed, deleting its
neighborhood isolates every vertex of $I$. Apply toughness if at
least two components remain and the order bound otherwise.

Sample each vertex independently with probability $p$ to obtain
$W_i$ in each $H_i$. We require two properties.
\begin{itemize}
\item Every factor neighborhood and every expansion list of
\cite[Lemma~4.3]{CFS} contains at least $p/2$ times its size
in sampled vertices.
\item In each recorded multigraph, on each bond of size $\ell$,
at most $\ell/2$ edges use a sampled resource.
\end{itemize}
\paragraph{Why the tests can hold simultaneously.}
Apply the asymmetric local lemma~\cite[Lemma~3.5]{CFS}, joining
tests that share a vertex coin and discarding vacuous tests.
We bound the sum of the test weights through each coin.

For a neighborhood or list of size $gk$, assign weight
$e^{-pgk/16}$. A Chernoff bound gives failure probability at most
its square. By regularity and~\cite[Lemma~4.3]{CFS}, at most
$g+10^4g(10^{20}g^2)^{2k-1}\le(32g)^{32k}$ such tests use one
coin. Their total weight over all $k\ge1$ is at most
$\rho/(1-\rho)$, where $\rho=(32g)^{32}e^{-pg/16}$. Since
$N\ge 2^{24}$ and $1/p\le N$,
\[
 \ln\rho\le320\ln N-N^3/8\le-192\ln N,\qquad
 \rho/(1-\rho)\le p/2000 .
\]

For a bond of size $\ell$, assign weight $(4K_{\rm b})^{-\ell}$.
The edges use disjoint resources, so the failure probability is
at most $2^\ell(Cp)^{\ell/2}\le(4K_{\rm b})^{-2\ell}$.
Since $c>0.3$, $C_0<4445$ and $\mathrm e<3$, we have
$K_{\rm b}<2^{45}$ and $1/p<2^{384}C$. Thus
$2cD>60(C+2)^2>396+\log C$ and the bond tests through one coin
have total weight at most
\[
 \sum_{\ell\ge cD}4^{-\ell}
 \le (4/3)2^{-2cD}<p/2000 .
\]

The combined weight per coin is at most $p/1000$. Each test of
weight $x$ on $v$ coins has $x\le e^{-2pv/1000}$, using
$v\le C\ell$ for a bond. Since $1-y\ge e^{-2y}$ for
$0\le y\le1/2$, the product of the complementary weights over
all dependent tests is at least $e^{-2pv/1000}\ge x$. This proves
the local lemma condition.

Fix a successful sample and remove the opportunities using sampled
resources. Every nonempty cut in a recorded graph contains a bond,
so Lemma~\ref{lem:cutblocks} leaves minimum cut at least $cD/2$
in every opportunity graph. For each independent $I$ in $H_i$,
the disjoint lists in $N_{H_i}(I)$ from~\cite[Lemma~4.3]{CFS}
have total size at least $(49/50)g|I|$. Consequently
\[
 |N_{H_i}(I)\cap W_i|\ge (49/100)pg|I|\ge 2M(s+1)|I|,
\]
since $pg\ge2N^3$ and $N\ge2^{24}$.

\paragraph{Joining the reserves and choosing the final trees.}
Apply~\cite[Lemma~4.5]{CFS} with $a=m=M$ and the above $s$ to
each $W_i$. It gives $s$ partitions of $W_i$ into nodes of order at
least $M$. To make every superset of the enlarged sample $t$-tough,
it suffices to connect the nodes of each partition by a spanning tree
of paths, with all paths mutually vertex-disjoint and their interiors
outside $W_i$. Here $s/8=t$. For each partition make a multigraph on its nodes,
with an edge for each path of length at most three between distinct
nodes with interior outside $W_i$. Take the disjoint union of all
these multigraphs and $j$ copies of every surviving opportunity graph.
Make paths conflict if they intersect, different copies of an
opportunity conflict with each other, and paths conflict with
opportunities if they meet the corresponding resource set.

For $h$ conflicts, let $Z$ be the union of the vertices of the
involved paths and the resources of the involved opportunities.
We have $|Z|\le(2C+8)h$ and at most $4h$ of its vertices lie in
the sampled sets, since all surviving opportunity resources avoid
them. In each copy, removed opportunities have resources meeting $Z$
or are copies of one of at most $2h$ involved opportunities.
By resource disjointness the total component increase across all
opportunity graphs is at most
\[
                   \frac{4j}{cD}(|Z|+2h)\le h/2 .
\]
Here $cD>30(C+j+1)^2\ge120j(C+1)$ and $2C+10\le6(C+1)$.

Inside $H_i$, temporarily remove $Z_i=Z\cap V(H_i)$, as well as the
vertices outside $W_i\cup Z_i$ having no neighbor in $W_i\setminus Z_i$.
The latter number is at most $2|Z_i|/p$, by counting factor edges
into $W_i\cap Z_i$ and using the factor neighborhood tests.
For one partition, label each node by the component of the
remaining path multigraph that contains it. Give each surviving
vertex outside $W_i$ the label of a surviving neighbor in $W_i$.
This is unambiguous and adjacent surviving vertices agree, since
a disagreement gives a path of length at most three avoiding $Z_i$
and hence still present. By toughness the number of surviving labels
is at most $1+(1+2/p)|Z_i|/T$. Each missing label costs at least
$M$ deleted vertices of $W_i$. Thus the total increase over the
path multigraphs is at most
\[
 s\left((1+2/p)|Z|/T+4h/M\right)\le h/2 .
\]
The same argument at $h=0$ shows each is connected.

The conflict-free forest criterion now gives all the trees at once.
For each $i$, add the internal vertices of its selected paths to
$W_i$ to form $A_i$. No selected resource lies in $A_i$, and the
last assertion of~\cite[Lemma~4.5]{CFS} yields the claimed
$t$-toughness for every superset in $H_i$. The expansion estimate
already holds in $W_i$.
\end{proof}

\subsection{Securing the terminal contacts}\label{sec:secure}

Use Lemma~\ref{lem:jointreserve} with resource bound $C=2$, $j=4$,
and a demand $T\ge\max\{f^{16},2d_*,t_*\}$. Its first packing
gives $m_*=\mathfrak m(2,4)=137{,}200$. Now choose
\[
 D=m_*+2,\qquad c=m_*(2+4D),\qquad
 t_0\ge \mathcal T(2,4,T),\qquad T_0\ge64(4t_0+2c).
\]
Since $\mathcal T(2,4,T)=O(T^4)$, these choices allow the scales
in~\eqref{eq:scales}. The constants $D,c$ are independent of the
sampling parameters. Section~\ref{sec:localcheck} fixes the remaining
lower bounds on $T_0$ before the algorithm constructs $S$.

Fix the terminal state of Lemma~\ref{lem:refine}, with residual
$H=G-W$. Write $r=c(H)$, $a_0$ for the number of slots and $b_0$
for the number of blocks. If $H$ is empty, no attachments are
required. Otherwise use Lemma~\ref{lem:extract} with $m_*$ trees
per block and the private lists of size $D$. Retain just these trees.
Each slot's list loses at most two vertices to their resources,
since at most one retained edge meets it.

We need a private option even for a slot that is absent from the
final four trees. For \emph{each} slot add a two-vertex multigraph with
$m_*$ parallel edges. Assign a different surviving private vertex
as the sole resource of each such edge. All resources of this
enlarged family are disjoint and no further conflicts are required.
Apply Lemma~\ref{lem:jointreserve}. Let $U$ consist of the resources
of all the trees it selects, including the auxiliary trees. Then
\begin{equation}\label{eq:U}
                |U|\le 8(r-b_0)+4a_0 .
\end{equation}
The four selected trees per block satisfy Lemma~\ref{lem:static}.
The auxiliary trees provide a private option for every unselected
slot. Thus the slots can be filled with distinct vertices of $U$
giving a connected even projection. Each component of $H$ contains
a set $A_i$ disjoint from $U$ with the expansion and toughness
guarantees of Lemma~\ref{lem:jointreserve}.
In particular each component stays connected after deleting $U$.

\begin{corollary}[Total exceptional incidences]\label{co:total}
Charge an opportunity split for every old slot whose actual
contact enters the exterior in that split. At termination charge
one incidence for each slot assigned outside its private list.
If $G-S$ is nonempty, the total charge $E$ satisfies
\[
 E\ \le\ 4\sum_{\rm opportunity\ splits} b+4\Phi_{\rm end}
    \ \le\ 4c\bigl(\alpha(G-S)-1\bigr).
\]
For the cycle of Lemma~\ref{lem:refine}, even including the old
slots consumed in the other actions gives $O(\alpha(G))$ in total.
\end{corollary}
\begin{proof}
At most $2b$ physical vertices enter the exterior in a split, and
each bears at most two old incidences. The final choice costs at
most $4\Phi_{\rm end}$ by Lemma~\ref{lem:static}, also when no
labels remain. By~\eqref{eq:oppcharge}, the combined charge is at
most $4c(\Phi_0+Q)$ since $c\ge1$. The physical trees have $r_0+Q$
leaves in total, including the consumed leaves. A representative
per leaf is independent in $G-S$, so $\Phi_0+Q\le\alpha(G-S)-1$.
When $G-S$ is empty all charges vanish.

For the additional assertion, removing the cut of $S$ leaves
independence number at most $2\alpha(G)$. Lemma~\ref{lem:cross}
therefore gives $m\le126K\alpha(G)$, and~\eqref{eq:refbound}
bounds $x$ by $O(\alpha(G))$. All actions together consume at most
$2x$ old incidences, to which we add the terminal choices.
The localized estimate below will be needed when a trial threshold
is smaller than $\alpha(G)$.
\end{proof}

\subsection{Lifting a cycle and bounding the initial cut}\label{sec:lift}

We now use the terminal contacts to bound the number of cycle
edges crossing the original cut of $S$. The key is that we can
change the cycle in a smaller graph and then lift it to $G$
without changing any exterior edge.

\paragraph{A general lifting rule.}
Suppose a piece has a $t_*$-tough reserve $A$ of order at least
three and a disjoint set $B$ with
\begin{equation}\label{eq:lift}
        |N(I)\cap A|\ge 2d_*|I| \quad
            \text{for every independent }I\subseteq B .
\end{equation}
Represent the piece by a clique on $B$ plus a dummy vertex having
no neighbors outside that clique. Exterior edges use actual
vertices of $B$. Any Hamilton cycle in this representation can be
lifted while keeping every exterior edge.

Delete the dummy and all edges internal to the
clique from the cycle. This leaves paths, allowing singleton
vertices in $B$, and every free end lies in $B$. A vertex with
two exterior edges remains an internal vertex of a path. Join
distinct paths at free ends whenever an original edge permits.
When this stops, any choice of one free end from each of several
different paths is independent. For any subset of the end incidences,
choose one per represented path. There are at least half as many
chosen vertices as incidences, also for singletons. By~\eqref{eq:lift}
Hall's theorem supplies $d_*$ disjoint neighbors per incidence.
Path absorption in $A$ finishes the lift, including the case of no
paths. Pieces can be lifted in any order. If the piece is the entire
graph the argument can start with singleton paths for $B$.

\paragraph{Bounding the original crossings locally.}
Write $x=|W\setminus S|$ and $w=\alpha(G[W])$.
For each terminal label take a clique of the assigned contact vertices
plus a private dummy, and keep the assigned edges to $W$.
Use the full graph $G[W]$. If $W$ and $H$ are nonempty the
connected even projection gives a Hamilton cycle in this auxiliary
graph. An Euler tour visits every exterior vertex once because it
has degree two. At a label, replace each passage by its
two distinct contact vertices and insert the dummy in one passage.
Every label is incident to at least two slots. Conversely, an arbitrary
cycle spanning the auxiliary graph lifts to $G$. In the lifting
rule take $B=V(H_i)\setminus A_i$ for each residual component
$H_i$ and insert any extra vertices of $B$ into its dummy
gap first. All edges between $S$ and its complement are preserved.

Apply Lemma~\ref{lem:cross} to the auxiliary graph with $F$ the cut
of $S$. Deleting the cut gives independence number at most $2w+r$,
by considering $S$, $W\setminus S$ and the $r$ cliques separately.
The original cycle minimized this cut in $G$. Hence
\begin{equation}\label{eq:localm}
         m\le 63K(2w+r),\qquad r\le r_0+x/T_0 .
\end{equation}
If $H$ is empty, apply the crossing lemma directly in $G[W]$.
If $W$ is empty then $m=0$. The second bound follows from
\eqref{eq:physcharge}. This uses only a bound on the independence
number of the exposed vertices.

\section{Bounding the hidden exterior at a trial threshold}\label{sec:trial}

The bound $O(\alpha(G))$ in Corollary~\ref{co:total} is too large
when $q\ll\alpha(G)$. We need either an independent $q$-set or,
on a Hamiltonian input, a choice with $|W\setminus S|+|U|=O(q)$.
We obtain this alternative by searching for certificates in
small sets of vertices. These searches let us construct $S$ and
bound the final exterior without identifying it.

For the remaining running-time bounds, write
\[
 R(x)=\frac{x}{\sqrt{\log(2+x)}},\qquad
 \LL(x)=\log\log(4+x)\qquad(x\ge0).
\]

\subsection{Searching for sets with small neighborhoods}

A \emph{pool} is an explicit set of vertices on which we may search
for an independent $q$-set. We distinguish listing pools from testing
them. The sets we want to capture inside pools need not themselves
be independent.

\begin{lemma}[Small neighborhoods]\label{lem:pool}
Let $1\le B=O(f^{130})$. Given a graph $J$, a deterministic algorithm
running in time $\cost$ either returns an independent $q$-set or
lists at most $2^{O(\sigma_q)}$ pools of size $O(q B^2 f^2)$ such
that every set $I$ with $|N_J(I)|\le Bq$ lies in a pool. In particular,
if an independent $q$-set with that neighborhood bound exists
one can find an independent $q$-set in time $\generalcost$.
\end{lemma}
\begin{proof}
Take an integer $b=\lceil B^2 f^2\rceil$. Starting at
$Z=\varnothing$, use thresholds $d=2^j b\le Bq$, $j\ge0$ in
decreasing order. Maintain $|Z|\le Bq$. At the start of each
stage form
\[
        P_{2d}(Z)=\{v:|N_J(v)\setminus Z|\le2d\}.
\]
If $|P_{2d}(Z)\setminus Z|>(2d+1)q$, greedily find $q$
independent vertices there, since the maximum induced degree is at
most $2d$. Otherwise try every subset of at most $\lfloor Bq/d\rfloor$
vertices of $P_{2d}(Z)$ and add their neighborhoods to $Z$, discarding
oversize outcomes. End with pool $P_b(Z)$ using the analogous size test.

To cover $I$, choose its members with at least $d$ fresh neighbors
one at a time until none remains. Inductively they all belong to
the pool at the start of the stage. The first pool contains $I$
because $2d>Bq$ at the largest threshold. The final union of
neighborhoods depends only on the chosen subset, and each choice
accounts for at least $d$ fresh neighbors. If the threshold list
is empty, $b>Bq$ and $I\subseteq P_b(\varnothing)$.

There are $O(dq)$ candidates per stage since $|Z|\le Bq$ and $d\ge b$.
The logarithms of the binomial sums over the dyadic thresholds add
up to
\[
 O\bigl((Bq/b)\log(2b^2)\bigr)
   =O\bigl((q/f^2)\log f\bigr)=o(\sigma_q).
\]
Each final pool has size $O(bq)=O(q f^{262})$. If a search is
required, apply Corollary~\ref{cor:select} to each induced pool.
Multiplying its cost by the number of pools preserves $\generalcost$.
\end{proof}

\subsection{A deterministic gap test for toughness}

The test may split a graph that is already $\tau$-tough. The
important guarantee is that any split it returns costs at most
$2\tau^2 f$ vertices per resulting component. Conversely, if the
test returns neither a split nor an independent set, the graph is
$\tau$-tough.

\begin{lemma}[Toughness test]\label{lem:gap}
For integers $\tau\ge1$, $f\ge8$ and $q\ge2$, a deterministic
algorithm on an $n$-vertex graph $G$ returns an independent $q$-set,
a cut $S'$ with $r=c(G-S')\ge2$ and $|S'|\le2\tau^2fr$, or a
correct assertion that $G$ is $\tau$-tough. For the scale of
Section~\ref{sec:scale} and $\tau=O(f^{64})$, the algorithm runs
in time $\generalcost$. It needs no upper bound on $\alpha(G)$.
\end{lemma}
\begin{proof}
Exhaustive cut enumeration gives the three possible outcomes for
arbitrary parameters. We prove the time bound in the stated range.
Put $k=\tau f$ and try each component count $2\le c\le n$.
For the analysis suppose $S$ witnesses a violation with
$|S|<\tau c$ and $c(G-S)=c$. We describe the tests for this $c$.

\paragraph{Two families of maps.}
For sampling at any rate $1/n\le p\le1$, take a prime $n<P<2n$,
give the vertices distinct names in $\mathbb F_P$, and try all
affine maps $x\mapsto ax+b$ over that field. Include the vertices
mapped to residues below $\lceil pP\rceil$. Under a uniform choice
of map these indicators are pairwise independent, with a common
mean in $[p,2p]$. The second family maps a sample $U$ into $L$
bins by reducing affine images modulo $L$. Two distinct vertices
collide with probability at most $2/L$ when $L<n$. Use distinct
bins outright when $L\ge n$.

Suppose $U$ contains representatives of $2h$ distinct components
of $G-S$ and $|U\cap S|\le s$. If $L\ge8s$, the expected number
of these representatives sharing a bin with $U\cap S$ is at most
$4hs/L\le h/2$. For every map try discarding every subset of at
most $\lfloor s\rfloor$ bins. For some trial discarding exactly
the bins hit by $U\cap S$, at least $h$ representatives survive
in distinct components of the remaining induced graph. Whenever
an induced graph considered has at least $q$ components, take a
vertex from each of $q$ components and return the independent set.

\paragraph{At most $8q$ components.}
For $4\le c\le8q$ put $h=\max\{2,\lceil c/k\rceil\}$, so
$2h\le c$. Sample at rate $\min\{1,16h/c\}$. If the rate is one,
take the full sample. It contains $c\ge 2h$ representatives and
at most $\tau c\le16\tau h$ cut vertices. Otherwise fix one representative per
component. The number sampled has mean $\mu\ge16h$ and variance
at most $\mu$, hence the probability of fewer than $2h$ is at
most $\mu/(\mu-2h)^2\le 4/(49h)$. Also
$\mathbb E|U\cap S|\le32\tau h$, so a sample exists with at
least $2h$ representatives and $|U\cap S|\le128\tau h$.
Use the bin test with $L=1024\tau h$ and $s=128\tau h$.

In each remaining trial take one vertex per surviving component.
Try every $h$-subset of these vertices as undeletable terminals
in the full graph $G$. If $c=2$ or $3$, simply try all pairs
of vertices as terminals, with $h=2$. Some trial has its terminals
in distinct components of $G-S$. In that trial, a factor-two
approximation to a minimum vertex cut separating all terminals
returns a cut $S'$ with
\[
 r=c(G-S')\ge h,\qquad |S'|\le 2|S|<2\tau c\le2\tau k r .
\]
For arbitrary trials check the actual cut size and component
count before returning.

Here is the approximation argument. Minimize $\sum_v x_v$ over
$0\le x_v\le1$, with terminal lengths zero and every path between
different terminals of total vertex length at least one. This is
a polynomial-size linear program using one distance variable per
source terminal and vertex, zero at its source, at least one at
other terminals, and bounded above by the preceding distance plus
the next vertex length on each oriented edge. Discard infeasible
choices. For the optimal lengths write $d_i(v)$ for the shortest
distance from terminal $i$ including the length of $v$. For a
common radius $\rho$ uniform in $(0,1/2)$ delete $v$ if
\[
                   d_i(v)-x_v<\rho<d_i(v)
\]
for some $i$ reaching $v$. Ignore the finitely many breakpoints.
Each path to another terminal must cross such a boundary, and
no terminal is deleted. For a given $v$ the union of the intervals
clipped to $(0,1/2)$ has length at most $x_v$. Indeed, if
$d_i(v)<1/2$ then $d_j(v)-x_v\ge1-d_i(v)>1/2$ for every other
finite distance, by concatenating shortest paths. Otherwise the
clipped intervals are nested. Thus the expected size is at most
$2\sum_v x_v$. Trying one radius in each open interval between
breakpoints achieves the bound deterministically.

\paragraph{More than $8q$ components.}
Use both of the following tests. If at least $c/2$ components have
order at least $k^2$, fix $k^2$ vertices in each such component,
and sample at rate $64q/(ck)$. This rate is at most one and is
at least $1/n$ under the size assumption. If the prescribed rate
is below $1/n$, skip this test. Let $X_j$ count the sampled
prescribed vertices of component $j$. Let $d$ be the number of
large components and put $X=\sum_j X_j$, $\nu=\mathbb E X_j$
and $\mu=\mathbb E X=d\nu$. Then
\[
 \nu\ge64qk/c,\qquad \mu\ge32qk\ge512,\qquad
 \operatorname{Var}(X)\le\mu,\qquad
 \mathbb E\sum_j X_j^2\le\mu(1+\nu).
\]
Also $\mathbb E|U\cap S|\le128q/f$. By Chebyshev and Markov
there is a sample with
\[
 X\ge0.9\mu,\qquad \sum_j X_j^2\le1.4\mu(1+\nu),\qquad
 |U\cap S|\le4096q/f,
\]
since $100/512+1/1.4+1/32<1$. Cauchy--Schwarz gives at least
\[
 \frac{X^2}{\sum_j X_j^2}\ge
 \frac{0.81}{1.4}\frac{\mu}{1+\nu}
 \ge\frac{0.81}{1.4}\frac{32qk}{1+64qk/c}>2q
\]
distinct components met. Indeed, $d\ge c/2$ and $d\nu/(1+\nu)$
increases with $\nu$, so we may substitute $\nu=64qk/c$ for a
lower bound. The last inequality uses $c>8q$ and $k\ge8$.
Use the bin test with $h=q$, $L=65536q$ and $s=4096q/f$.

Otherwise at least $c/2$ components have order below $k^2$.
Sample $U$ at rate $8q/c$. Fix one representative in each small
component. The number sampled has mean at least $4q$ and variance
at most its mean. Also $\mathbb E|U\cap S|\le16\tau q$.
Since $4/(9q)+1/8<1$, some sample contains at least $q$
representatives and at most $128\tau q$ vertices of $S$.
Any $q$ of these representatives form an independent set $J$ in
$G[U]$ with
\[
               |N_{G[U]}(J)|\le(k^2+128\tau)q .
\]
Indeed, every such neighbor lies in a chosen small component or
in $S\cap U$. Apply Lemma~\ref{lem:pool} to each $G[U]$ with
$B=k^2+128\tau$ and search all the resulting pools.

\paragraph{Time.}
If all tests fail, no violating cut exists. Both families of maps
have polynomial size. In the first range the bin guesses cost
$2^{O(\tau+q/f)}$ and the terminal guesses cost at most
$2^{O((1+q/k)\log(2k))}$ up to polynomial factors, since fewer
than $q$ components remain after the certificate test.
In the second range the binomial sum for the bin guesses costs
$2^{O((q/f)\log(2f))}$. Since $k=\tau f$ and $\tau=O(f^{64})$,
all these exponents are $O(\sigma_q)$. The last test has
$B=(\tau f)^2+128\tau=O(f^{130})$, so Lemma~\ref{lem:pool} applies.
\end{proof}

\subsection{Localizing the exterior without knowing the cycle}\label{sec:localcheck}

We first fix the constants needed to bound the hidden exterior.
Write $L_{\rm ref}=192KD$ for the constant $L$ in
Section~\ref{sec:refine}, with $D,c$ as in Section~\ref{sec:secure}.
Set
\[
 A=\max\{16,28c,48K(2+L_{\rm ref}),126K\},\qquad
 \eta=\frac{1}{16A(A+1)} .
\]
In addition to the requirements in Section~\ref{sec:secure}, impose
$T_0\ge8A^2$ and $(4t_0+2c)/T_0\le\eta$. These conditions preserve
$T_0=\Theta(f^{64})$.

Start with $S=\varnothing$. Process the components of $G-S$
recursively. Move any component of order at most $T_0$ into $S$.
On larger components use Lemma~\ref{lem:gap} with $\tau=T_0$.
Add each cut to $S$ and recurse on the resulting components.
Stop immediately if the test returns an independent $q$-set. Retain a representative of every
terminal component, including those moved wholesale. These are
independent, so stop with a certificate upon reaching $q$ leaves.
If no such stop occurs then
\[
 r_0<q,\qquad |S|\le (4T_0^2 f+T_0)q,
\]
since $\sum r\le2\sum(r-1)<2q$ over genuine splits. The remaining
components have the required toughness and order. In particular $|S|=O(qf^{129})$ by~\eqref{eq:scales}.

For a Hamiltonian input, fix a cycle as in Lemma~\ref{lem:refine}.
We call its terminal state \emph{canonical}. Ties among minimizing
cycles can be broken arbitrarily.

\begin{lemma}[Local bound on the hidden sets]\label{lem:local}
In time $\generalcost$ we can find an independent $q$-set or
guarantee that on a Hamiltonian input the canonical terminal
state satisfies
\[
          |W\setminus S|+m+r+|U|\le K_0q
\]
for an absolute constant $K_0$. We need not compute this state.
\end{lemma}
\begin{proof}
Recall $x=|W\setminus S|$, $w=\alpha(G[W])$ and let $m$ count
the cycle edges across the original cut of $S$. By the choice of $A$,
\eqref{eq:refbound} and~\eqref{eq:localm} give
\[
  x\le A(m+r_0+w)\quad\text{at every prefix},\qquad
  m\le A(w+r_0+x/T_0)\quad\text{at termination}.
\]
The first inequality controls the growth of $W$ and the second
closes the estimate at termination. Both require a bound on $w$.
To obtain one without knowing $W$, put
\[
 A'=2A(3+2c),\qquad N=10(A'+2c+2)(|S|+q)=O(qf^{129}).
\]
Unless they find a certificate, the following tests ensure that
every prefix with $x\le N$ satisfies
\begin{equation}\label{eq:localw}
               w\le (1+2c)q+2\eta x+\eta q .
\end{equation}
We then show that no prefix can exceed $N$.

\paragraph{Capturing all queried owners.}
Let $J=G-S$. For a fixed prefix, let $I_*$ and $I_S$ be the
Hall query owners outside and inside $S$, respectively. Then
\[
 |N_G(I_*\cup I_S)\cap V(J)|\le x+D(m+2x).
\]
At most $x$ vertices of $J$ were already exposed at the time of
a query. The remaining neighbors are counted by
the Hall tests, whose queried sets have total size at most $m+2x$.
Take
\[
 B=\left\lceil\frac{N+D(2|S|+2N)}q\right\rceil .
\]
Here $B=O(f^{129})$. Since $m\le2|S|$, Lemma~\ref{lem:pool}
supplies a pool $P$ containing $I_*$ unless it returns a certificate.
For each pool, form a bipartite graph from $S\cup P$ to $V(J)$
using original adjacencies and separate copies on the two sides.
Compute a maximal matching with left capacity
$b'=\lceil2B/\eta\rceil$ and right capacity one. Let $Y$ consist of
the matched right vertices. Test $S\cup P\cup Y$ for an independent
$q$-set by Corollary~\ref{cor:select}. Since $|P|=O(qf^{260})$
and $b'=O(f^{129})$, the test involves $O(qf^{389})$ vertices.
Including the enumeration of pools, the time is $\generalcost$.

If no test finds a certificate, consider the pool containing $I_*$.
At most $\eta q$ vertices moved by Hall queries on this prefix
lie outside the corresponding $Y$. Indeed a queried owner with
any neighbor in $V(J)\setminus Y$ must be saturated by maximality. All its assigned
vertices are among the at most $Bq$ neighbors of queried owners
in $J$ by the same count, now including owners in $S$.
There are at most $Bq/b'$ such owners and each exposes at most
two actual contacts. The other actions move at most
$2c r_0+(4t_0+2c)x/T_0$ vertices. This proves~\eqref{eq:localw}
with slack.

\paragraph{Ruling out the first oversized prefix.}
For $x\le N$, substitute~\eqref{eq:localw} into $x\le A(m+r_0+w)$.
Since $m\le2|S|$, $r_0<q$ and $2A\eta<1/2$, this gives
$x\le A'(|S|+q)$. Suppose a first prefix violates this last bound.
A Hall query adds at most $2(|S|+x_{\rm before})$ vertices.
Any other action adds at most $2cq+\eta x_{\rm after}$ by the
cumulative physical and opportunity charges through that action.
Since $\eta\le1/2$, in either case
\[
 x_{\rm after}\le\max\{3A'+2,\,2(A'+2c)\}(|S|+q)\le N .
\]
Thus the estimate applies to the violating prefix too, a contradiction.

\paragraph{Bounding the terminal state.}
Substituting the terminal bound on $m$ and then~\eqref{eq:localw} gives
\[
\begin{aligned}
 x&\le A(A+1)(w+r_0)+A^2x/T_0\\
  &\le A(A+1)(3+2c)q+
          \bigl(2A(A+1)\eta+A^2/T_0\bigr)x .
\end{aligned}
\]
The coefficient of $x$ is at most $1/4$. Set
\[
\begin{aligned}
 C_x&=2A(A+1)(3+2c), & C_w&=2+2c+2\eta C_x,\\
 C_r&=1+C_x, & C_{\rm cut}&=A(C_w+1+C_x).
\end{aligned}
\]
Then $x\le C_xq$ and $w\le C_wq$. By~\eqref{eq:localm} and the
terminal bound, $r\le C_rq$ and $m\le C_{\rm cut}q$.
There are at most $m+2x$ slots, so~\eqref{eq:U} gives
$|U|\le8r+4(m+2x)$, also valid with $U=\varnothing$ if $H$ is empty.
Consequently $x+m+r+|U|\le K_0q$ for
\[
 K_0=\left\lceil9C_x+5C_{\rm cut}+9C_r\right\rceil .\qedhere
\]
\end{proof}

\subsection{What the reserve must guarantee}\label{sec:inputs}

Put $G_0=G-S$. For the completeness proof on a Hamiltonian input,
fix the terminal state of Lemma~\ref{lem:local} and all its choices
before the search begins. Write
\[
 X=W\setminus S,\quad H=G_0-X,\quad D_0=X\cup U,\quad J=H-U.
\]
The search knows $G_0$ but none of the sets $X,U,D_0$. There are
$h\le K_0q$ components $H_i$ of $H$. The graphs $J_i=H_i-U$ are
nonempty and $T$-tough by Section~\ref{sec:secure}. For
$A\subseteq V(J)$ put $\tr_A(I)=N_H(I)\cap A$ and
$b(I)=|\tr_{V(J)}(I)|$. By Lemma~\ref{lem:jointreserve}, for every
independent $I$ in $H$,
\begin{equation}\label{eq:full}
 b(I)\ge T|I|.
\end{equation}

\paragraph{A good reserve.}
Call $M\subseteq V(G_0)$ \emph{good} for the fixed state if it
avoids $D_0$ and satisfies the following two conditions.
\begin{enumerate}
\item Each $M_i=M\cap V(J_i)$ is connected, has order at least
three and, for every $S'\subseteq M_i$, satisfies
\begin{equation}\label{eq:limited}
 2\le c(M_i-S')<q\quad\Longrightarrow\quad
 |S'|\ge t\,c(M_i-S').
\end{equation}
\item For every independent $I$ in $H$ of size at most $q$,
\begin{equation}\label{eq:good}
                 |\tr_M(I)|\ge t|I|.
\end{equation}
\end{enumerate}
If $H$ is empty, the empty reserve is good. Goodness is used
only to prove existence. The algorithm does not know the hidden
state and tests candidates directly in $G_0$. The restriction
$c(M_i-S')<q$ in~\eqref{eq:limited} suffices because a larger
split gives a certificate.

\paragraph{Decomposing a known set.}
For use in the deterministic construction, apply
Lemma~\ref{lem:gap} recursively to the components of any induced
graph $K$ at an integer threshold $\tau=O(f^{64})$. Keep singletons
and all pieces certified $\tau$-tough. Return any certificate found,
also stopping if the current pieces number at least $q$. They are
mutually anticomplete, so one vertex per piece suffices. Otherwise
the union $Z$ of all cuts and the $r$ final pieces satisfy
\begin{equation}\label{eq:gap}
 |Z|\le 4\tau^2 f\bigl(r-c(K)\bigr),\qquad r<q.
\end{equation}
A split into $r'\ge2$ pieces costs at most $2\tau^2fr'$ and
increases the count by $r'-1\ge r'/2$. This also proves the bound
separately on any union of starting components.

\section{Deterministic construction of a reserve}\label{sec:det}

We enumerate $M=\Omega\cup A'$ using only $G_0$, $q$ and fixed
constants. For completeness we seek a first sample $D$ with good
expansion. Adding the interiors of disjoint short paths to $D$
gives $\Omega$ with $O(q/f^4)$ pieces in excess of $c(J)$.
At $O(f^3)$ vertices per excess piece, the second sample $A'$
need only include $O(q/f)$ prescribed vertices.

\subsection{One family for both samples}\label{sec:bias}

Both samples must avoid $D_0$. We use the conditional tail bound
for the first sample and the prescribed set $Y$ for the second.
Section~\ref{sec:join} fixes the constant $C_Y$.

\begin{lemma}[Sampling with prescribed vertices]\label{lem:bias}
Fix an integer $C_Y\ge1$. Let $q$ be an integer and $f$ a power
of two with $8\le f\le q$. Put $p=1/f$ and $\sigma_q=(q/f)\log f$.
For any set $V$ of size at most $n$, we can enumerate an indexed
family $\A$ of subsets of $V$ in time $2^{O(\sigma_q)}(n+2)^{O(1)}$.
For every $D_0\subseteq V$ of size at most $2K_0q$, the family has
two guarantees.

\emph{Prescribed vertices.} For every $Y\subseteq V\setminus D_0$
of size at most $C_Yq/f$, some member avoids $D_0$ and contains $Y$.

\emph{Conditional lower tail.} Choose $A\in\A$ by a uniform seed
and let $\mathcal E=\{A\cap D_0=\varnothing\}$. For every
$R\subseteq V\setminus D_0$ of size $d$ and every integer
$1\le u\le\min\{pd,q/f\}$,
\begin{equation}\label{eq:tail}
 \Pr\bigl[|A\cap R|<pd/2\mid\mathcal E\bigr]
 \le \frac52\left(\frac{C_1u}{pd}\right)^u+\xi,\qquad
 \xi=(n+2)^{-2}2^{-(C_Y+2)\sigma_q},
\end{equation}
where $C_1=8\mathrm e$.
\end{lemma}
\begin{proof}
If $V=\varnothing$, one seed returning $\varnothing$ suffices,
since $D_0=Y=\varnothing$ and no positive $u$ is admissible.
Otherwise write $z=q/f\ge1$, so $\sigma_q=z\log f$.

\paragraph{A small-bias sample.}
Set
\[
 C_2=\lceil32(K_0+1)\rceil,\qquad
 \gamma=C_2+C_Y+13,\qquad
 \epsilon=(n+2)^{-4}2^{-\lceil\gamma\sigma_q\rceil}.
\]
Generate $L_0=|V|\log f$ bits as in~\cite{AGHP}. Let $N$ be the
least power of two at least $L_0/\epsilon$. Enumerate all pairs
$(x,y)$ in the field of order $N$ and output $\varphi(yx^i)$ for
$0\le i<L_0$, where $\varphi$ is a fixed nonzero binary linear
functional. For a nonempty set of positions $S$, the parity
$\varphi(y\sum_{i\in S}x^i)$ is balanced over $y$ unless $x$ is a
root of $\sum_{i\in S}X^i$. This nonzero polynomial has at most
$L_0-1$ roots, so the parity sign has absolute expectation at most
$(L_0-1)/N<\epsilon$.

Since $\log f$ is integral, integer division gives
$\lceil\gamma\sigma_q\rceil$. We have
$\log N=O(\log(n+2)+\sigma_q)$. Finding an irreducible monic
binary polynomial of degree $\log N$ by trial division and producing
the $N^2$ samples take time polynomial in $N$. We retain repeated
outputs with their multiplicities.

Give each vertex $v$ a separate block of $\log f$ bits. Let $Y_v$
indicate that its block is all zero and put $A=\{v:Y_v=1\}$.
Use $\E$ for expectation over seeds and $\E_0$ for expectation
under independent fair bits. Under $\E_0$ the $Y_v$ are independent
with mean $p$.

Write $\|H\|_1$ for the sum of the absolute Fourier coefficients
of $H$ in the basis of $\{-1,1\}$-valued parity characters.
Products of characters are characters, and $Y_v$ is the average
of the characters on its block. Hence $\|FG\|_1\le\|F\|_1\|G\|_1$
and $\|Y_v\|_1=1$. The constant coefficient cancels, so
\[
 |\E H-\E_0H|\le\epsilon\|H\|_1 .
\]

\paragraph{Approximating avoidance.}
Write $D=|D_0|$ and $P_0=(1-p)^D=\E_0\ind_{\mathcal E}$.
Truncate the expansion of $\prod_{v\in D_0}(1-Y_v)$ at the
smallest odd and even integers at least $C_2z$ to obtain $B_-$
and $B_+$, respectively. For either cutoff $l$ we have
$C_2z\le l\le C_2z+2$. If $l\ge D$, the expansion is exact.
Bonferroni's inequalities give
$B_-\le\ind_{\mathcal E}\le B_+$ pointwise and
\[
 |\E_0 B_\pm-P_0|
 \le\binom D{l+1}p^{l+1}
 \le\left(\frac{\mathrm e Dp}{l+1}\right)^{l+1}
 \le 2^{-C_2z}\le P_0/4 .
\]
Indeed $\mathrm e Dp/(l+1)\le2\mathrm e K_0/C_2<1/2$.
Also $P_0\ge\exp(-2Dp)\ge\exp(-4K_0z)$ and
$(C_2\ln 2-4K_0)z\ge\ln 4$.

\paragraph{A relative norm bound.}
Conditioning can amplify errors by a factor of order $1/P_0$.
To account for this loss, weight terms of degree $j$ by $(2/f)^j$.
\[
 \frac{\|B_\pm\|_1}{P_0}
 \le\frac{\sum_{j=0}^l\binom Dj}{(1-1/f)^D}
 \le(f/2)^l\left(\frac{1+2/f}{1-1/f}\right)^D
 \le(f/2)^l\exp(8K_0z).
\]
Indeed $(2/f)^j\ge(2/f)^l$ for $j\le l$ and
$\ln(1+2/f)-\ln(1-1/f)\le4/f$. The factor $2$ in the weight
saves $l$ in the binary logarithm, which absorbs the exponential
factor above. More precisely,
\[
\begin{aligned}
 \log\frac{\|B_\pm\|_1}{P_0}
 &\le l(\log f-1)+8K_0z/\ln 2\\
 &\le C_2\sigma_q-(C_2-16K_0)z+2\log f
 \le (C_2+2)\sigma_q .
\end{aligned}
\]
Thus for every $H$ with $\|H\|_1\le2^{4\sigma_q}$,
\begin{equation}\label{eq:bias}
 \frac{2\epsilon\|B_\pm H\|_1}{P_0}
 \le 2(n+2)^{-4}2^{-(C_Y+7)\sigma_q}\le\xi .
\end{equation}
For any such $H\ge0$ depending only on blocks outside $D_0$,
the pointwise bounds on $\ind_{\mathcal E}$ give
\[
 \tfrac34\E_0H-\tfrac12\xi
 \le \frac{\E[\ind_{\mathcal E}H]}{P_0}
 \le \tfrac54\E_0H+\tfrac12\xi .
\]
Indeed $\E_0[B_\pm H]=(\E_0 B_\pm)(\E_0 H)$, and~\eqref{eq:bias}
bounds the error for both products.

\paragraph{Prescribed vertices.}
Apply the lower bound to $H=\prod_{v\in Y}Y_v$, whose norm is at
most one and whose mean under fair bits is $p^{|Y|}$. Since
$p^{|Y|}\ge2^{-C_Y\sigma_q}$ and
$\xi/p^{|Y|}\le(n+2)^{-2}2^{-2\sigma_q}\le1/2$,
\[
 \Pr[\mathcal E,\ Y\subseteq A]\ge \tfrac12 P_0p^{|Y|}>0 .
\]
Taking $Y=\varnothing$ gives $\Pr(\mathcal E)\ge P_0/2$.

\paragraph{Conditional lower tail.}
For an admissible $u$, put $Z=\sum_{v\in R}(Y_v-p)$ and
$P=(2Z/(pd))^{2u}$. This nonnegative polynomial dominates the
indicator of the lower-tail event. Terms of $\E_0 Z^{2u}$ with
an index appearing once vanish. For a multiplicity $h\ge2$,
$\E_0|Y_v-p|^h\le p(1-p)\le p$. Grouping terms by the number
$j$ of distinct indices gives
\[
 \E_0 Z^{2u}\le\sum_{j=1}^u\binom dj j^{2u}p^j
 \le u\left(\frac{\mathrm e dp}{u}\right)^u u^{2u},
\]
since $(\mathrm e dp/j)^j$ is increasing up to $dp\ge u$.
Consequently
\[
 \E_0P\le u\left(\frac{4\mathrm e u}{pd}\right)^u
 \le\left(\frac{8\mathrm e u}{pd}\right)^u ,
\]
where $u\le2^u$. Also $\|Z\|_1\le d(1+p)$, so
$\|P\|_1\le(4f)^{2u}\le2^{4\sigma_q}$ by $u\le z$ and $f\ge8$.

Since $R\cap D_0=\varnothing$, the upper bound above applies to
$H=P$. Dividing by $\Pr(\mathcal E)\ge P_0/2$ gives
\[
 \Pr[|A\cap R|<pd/2\mid\mathcal E]
 \le\frac{\E[\ind_{\mathcal E}P]}{\Pr(\mathcal E)}
 \le\tfrac52\E_0P+\xi ,
\]
which proves~\eqref{eq:tail}.
\end{proof}

From now on take $f$ as in Section~\ref{sec:scale}, so $q/f\to\infty$.
When $pd\to\infty$, choose $u=\lfloor\min\{pd/(4C_1),q/f\}\rfloor$.
The first term in~\eqref{eq:tail} is then at most
$(5/2)4^{-u}=\exp(-\Omega(\min\{pd,q/f\}))$. For larger $d$ we
will use~\eqref{eq:tail} directly to keep its dependence on $d$.

\subsection{Expansion from one sample}

Fix the hidden state of Section~\ref{sec:inputs} on a Hamiltonian
input. Put
\[
 B=qf^{12},\qquad k=f^{11}/8,\qquad Q=qf^8 .
\]
\paragraph{Degree test.}
If more than $q(d+1)$ vertices have degree at most $d$ in $G_0$
for some $d$, greedy selection among them gives a certificate.
It suffices to check the integers $0\le d\le |V(G_0)|$.

\paragraph{Counting independent sets.}
Suppose the degree test finds no certificate. For an independent
set $I$ in $H$ of size $r\ge1$, put $b=b(I)$ and $x=b/r$.
By~\eqref{eq:full}, $x\ge T$. Each vertex of $I$ has degree at
most $b+2K_0q$ in $G_0$, since all its neighbors outside $J$
belong to $D_0$. Thus $I$ lies among $O(q(b+q))$ vertices.
By the binomial bound, the number $N_{r,b}$ of such sets satisfies
\begin{equation}\label{eq:samplecount}
 \log\max\{1,N_{r,b}\}
 \le r\log\left(\frac{Cq(b+q)}{r}\right)
 \le \frac b x\log\bigl(Cq(x+q)\bigr)
\end{equation}
for an absolute $C$, independently of $|V(G_0)|$.

\begin{lemma}[Expansion from one sample]\label{lem:capped}
If the degree test finds no certificate, some $A\in\A$ on $V(G_0)$
avoids $D_0$ and satisfies
\begin{equation}\label{eq:cap}
 |\tr_A(I)|\ge (p/2)\min\{b(I),B\}
\end{equation}
for every independent $I$ in $H$ of size at most $q$.
\end{lemma}
\begin{proof}
Condition on $\mathcal E$ from Lemma~\ref{lem:bias}. We show that
with probability $1-o(1)$ the bound holds simultaneously for all
nonempty $I$ under consideration.

\paragraph{Moderate neighborhoods.}
For $T\le b\le2B$ we have $r\le b/T$ and $\log(b+q)=O(\log q)$.
Bounding each summand using~\eqref{eq:samplecount} gives
\[
 \log\max\left\{1,\sum_{1\le r\le b/T}N_{r,b}\right\}
 \le O\left(\frac bT\log q\right)
 =o\bigl(\min\{b/f,q/f\}\bigr).
\]
Indeed $T\ge f^{16}$ and $b\le 2qf^{12}$, so the ratios to $b/f$
and $q/f$ are respectively $O(\log q/f^{15})$ and
$O(\log q/f^3)$. Apply~\eqref{eq:tail} to each neighborhood in $J$.
The leading terms contribute $o(1)$ in total, since
$\min\{T/f,q/f\}\gg\log(2B)$. The total additive error is at most
$2^{o(q/f)}\xi=o(1)$.

\paragraph{Large neighborhoods.}
If $b(I)>2B$, either some vertex has more than $B$ neighbors
in $J$, or a shortest prefix of $I$ with at least $B$ neighbors
has at most $2B$. In the latter case the previous bound for
the prefix suffices by monotonicity. It remains to check
singletons with $d=b(\{v\})>B$. For $2^jB<d\le2^{j+1}B$, the
degree in $G_0$ is at most $2^{j+1}B+2K_0q$, so the degree test
leaves $O(q\,2^jB)$ such vertices. With $u=\lfloor q/f\rfloor$,
\eqref{eq:tail} bounds their total failure probability by
\[
 n\xi+\sum_{j\ge0} O(q\,2^j B)
       \left(\frac{C_1 q}{2^j B}\right)^{\lfloor q/f\rfloor}=o(1).
\]
Indeed $n\xi=o(1)$ uniformly in $n$. The sum is bounded by a geometric
series with ratio $2^{1-\lfloor q/f\rfloor}$ and first term
$O(qB)(C_1/f^{12})^{\lfloor q/f\rfloor}=o(1)$.
\end{proof}

\begin{corollary}[Expansion of the first sample]\label{lem:base}
If the degree test finds no certificate, some $D\in\A$ with
$D\subseteq V(J)$ satisfies
\begin{align}
 |\tr_D(I)|&\ge (k/3)|I|
   &&\text{for independent }I\subseteq V(H),\quad |I|\le q,
       \label{eq:ind}\\
 |\tr_D(Z)|&\ge |Z|/(8f)
   &&\text{for }Z\subseteq V(J),\quad |\tr_D(Z)|\le Q.
       \label{eq:weak}
\end{align}
Both properties persist for every superset of $D$ in $J$.
\end{corollary}
\begin{proof}
Take $D=A$ from Lemma~\ref{lem:capped}. For~\eqref{eq:ind},
both $b(I)$ and $B$ are at least $f^{12}|I|$ by~\eqref{eq:full}
and $|I|\le q$. For~\eqref{eq:weak}, take a maximal independent
set $I$ in $J[Z]$. If $|I|\ge q$, a $q$-subset has at least
$Tq\ge B$ neighbors in $J$, so $|\tr_D(Z)|\ge pB/2>Q$.
Thus $|I|<q$, and the same contradiction excludes $b(I)\ge B$.
By maximality,
\[
 |Z|\le |I|+b(I)\le(1+1/T)b(I),\qquad
 |\tr_D(Z)|\ge |\tr_D(I)|\ge p b(I)/2\ge |Z|/(4f).
\]
Enlarging $D$ increases traces and can only reduce the collection
of sets subject to~\eqref{eq:weak}.
\end{proof}

\subsection{Reducing the number of pieces by disjoint forests}
\label{sec:forest}

The goal is to bound the excess $e=r-h$ of the number of
pieces $r$ over $h=c(J)$. Set
\[
 s=8t,\qquad m=100s,\qquad \lambda=4m^2f,\qquad L=8\lambda .
\]
To keep the bound on the second sample explicit, define
\[
\begin{aligned}
 c_s&=8\max\{2s_0,2t_*^2+1\}, & c_m&=100c_s,\\
 C_L&=32c_m^2, & C_F&=4C_L^2+5C_L .
\end{aligned}
\]
By~\eqref{eq:scales}, $s\le c_s f$, $m\le c_m f$ and
$f^3\le L\le C_L f^3$. With $K_0$ from Lemma~\ref{lem:local}, set
\[
 C_e=\left\lceil\tfrac43(2K_0+25C_F)\right\rceil .
\]
A \emph{short path} has length at most three and may be a single
edge. The search takes place in $G_0$.

\begin{lemma}[Disjoint forests]\label{lem:forest}
Given $D\subseteq V(G_0)$, a deterministic procedure either returns
a certificate or enumerates at most $2^{O((q/f)\log f)}$ sets
$\Omega\supseteq D$ with decompositions at threshold $m$.
Apart from the decomposition tests, the work per candidate is
polynomial.

If $D\subseteq V(J)$ satisfies~\eqref{eq:ind} and~\eqref{eq:weak}
and the procedure finds no certificate, some enumerated
$\Omega\subseteq V(J)$ has
$r<q$ final pieces and a separator $Z$ satisfying
\begin{equation}\label{eq:excess}
 0\le e:=r-h\le C_e q/f^4,\qquad |Z|\le\lambda e .
\end{equation}
\end{lemma}
\begin{proof}
For $D=\varnothing$ output the empty set with its empty
decomposition. In this case~\eqref{eq:ind} on singletons forces
$J=\varnothing$, so $r=h=0$. Otherwise decompose $D$ at threshold
$L$ as in~\eqref{eq:gap}. Stop at any certificate. Denote the
old pieces by $P_1,\ldots,P_b$ and the separator by $Z_{\rm old}$,
where $b<q$ and $|Z_{\rm old}|\le4L^2fq=O(qf^7)$.

\paragraph{Constructing the forests.}
Run $fL$ rounds, each starting with an edgeless forest on the $b$
old pieces. Greedily join distinct forest components by short
paths between old pieces, with interiors outside $D$. No vertex,
including an endpoint, may appear on two paths, even in different
rounds. Each round stops when no eligible path remains. It selects
fewer than $q$ paths and takes polynomial time.

Group consecutive rounds into $f$ batches of $L$ rounds. For each
batch enumerate every set of at most $\lfloor 2K_0q/f\rfloor$ paths
to omit. Form $\Omega$ from $D$ by adding the interiors of the
remaining paths of this batch only. Decompose $\Omega$ at threshold
$m$, returning any certificate. The number of choices is at most
\[
 f\sum_{j\le2K_0q/f}\binom{Lq}{j}=2^{O((q/f)\log f)} .
\]

\paragraph{A batch avoiding the hidden set.}
Now assume that $D$ has the properties of Corollary~\ref{lem:base}.
At most $|D_0|\le2K_0q$ paths meet $D_0$ by disjointness across rounds.
In some batch at most $2K_0q/f$ do. Omitting precisely those paths
gives $D\subseteq\Omega\subseteq V(J)$. Every $J_i$ meets $D$ by
\eqref{eq:ind} on singletons, so $c(\Omega)\ge h$. The decomposition
has $r<q$ final pieces, and~\eqref{eq:gap} gives
\begin{equation}\label{eq:charge}
 |Z|\le\lambda(r-c(\Omega))\le\lambda e .
\end{equation}
It remains to bound $e$. We count the same classes in two ways,
first by the cost of merging labels and then by toughness in $J$.

\paragraph{A lower bound on the number of classes.}
Give each of the $r$ pieces of $\Omega-Z$ a distinct label. Merge
all labels meeting $P_j-Z$ for each old piece $P_j$. If $P_j-Z$
has $c_j$ components, this reduces the count by at most
$\max\{0,c_j-1\}\le |P_j\cap Z|/L$ labels by $L$-toughness.
Associate with $P_j$ the common label of its surviving fragments,
or a distinct auxiliary label if $P_j$ has disappeared.

Some round of the chosen batch has at most $(|Z|+2K_0q/f)/L$
paths omitted or meeting $Z$, by disjointness. For each forest
edge of this round, merge the labels of the two old pieces it joins,
even for an omitted path or a deleted endpoint. These mergers
are for counting only and may cross between different $J_i$.
A retained path avoiding $Z$ costs nothing, since its endpoints
already have the same label. Thus the number of classes containing
a final piece is at least
\begin{equation}\label{eq:classes}
 r-|Z|/L-(|Z|+2K_0q/f)/L .
\end{equation}

\paragraph{An upper bound on the number of classes.}
Let $F$ consist of $Z_{\rm old}$, $Z$ and the vertices of $J$
used by paths in \emph{any} of the $fL$ rounds. For $f\ge C_F$,
using $L\le C_Lf^3$ and $\lambda\le L$ gives
\[
 |F|\le4L^2fq+\lambda q+4fLq
 \le(4C_L^2+5C_L)qf^7=C_F qf^7\le Q .
\]
Consider a short path in $J-F$ with endpoints in $D$ and interior
outside $D$. Its endpoints lie in old pieces, since $Z_{\rm old}$
was removed. No round used any vertex of this path. If the two
pieces belonged to different forest components at the end of
the chosen round, the path would contradict maximality. Thus its
endpoints have the same class.

Delete $F$ from $J$, then remove every remaining vertex outside $D$
having no neighbor in $D\setminus F$. The latter vertices together
have trace in $D$ contained in $F$, so~\eqref{eq:weak} bounds
their number by $8f|F|$. Assign each remaining vertex outside $D$
the class of a surviving neighbor in $D$. The short-path property
makes the class unique, since two neighbors give a path of length
two. Adjacent vertices likewise agree by paths of length at most
three. By $T$-toughness of the $J_i$, at most
\[
 h+(1+8f)|F|/T
\]
classes are represented. For each missing class counted
in~\eqref{eq:classes}, take one representative from a final piece.
These representatives are independent and fewer than $q$ in number.
All their neighbors in $D$ lie in $F$. Indeed any neighbor in
$D\setminus F$ would be in the same final piece and represent that
class. Thus~\eqref{eq:ind} bounds the missing classes by $3|F|/k$.

\paragraph{The excess.}
Comparing~\eqref{eq:classes} with the counts of represented and
missing classes and applying~\eqref{eq:charge} gives
\[
 e\le \frac{2\lambda}{L}e+\frac{2K_0q}{fL}
      +\left(\frac{1+8f}{T}+\frac3k\right)|F| .
\]
Now $2\lambda/L=1/4$ and $L\ge f^3$. Also
$(1+8f)/T\le f^{-11}$ since $T\ge f^{16}$ and $f\ge8$, while
$3/k=24f^{-11}$. Hence
\[
 \tfrac34 e\le 2K_0q/f^4+25 f^{-11}|F|
 \le (2K_0+25C_F)q/f^4 .
\]
This is~\eqref{eq:excess} by the definition of $C_e$.
\end{proof}

\subsection{Joining the remaining pieces}\label{sec:join}

We adapt Chen, Folz and Shan~\cite[Lemmas~4.5--4.6]{CFS} to
expansion on independent sets of size at most $q$. Prescribing
$O(f^3e)$ additional vertices will force~\eqref{eq:limited} in
every allowed superset. The same argument applies to the random
sample in Section~\ref{sec:sample}. Recall that $s=8t$, $m=100s$,
$\lambda=4m^2f$, $k=f^{11}/8$ and $Q=qf^8$.

\begin{lemma}[Joining pieces]\label{lem:final}
Let $\Omega\subseteq V(J)$ meet every $J_i$. Assume that
\begin{align}
 |\tr_\Omega(I)|&\ge(k/3)|I|
    &&\text{for independent }I\subseteq V(J),\quad |I|\le q,
       \label{eq:joinind}\\
 |\tr_\Omega(R)|&\ge |R|/(24f)
    &&\text{for }R\subseteq V(J),\quad |\tr_\Omega(R)|\le Q.
       \label{eq:joinweak}
\end{align}
For each $\Omega_i=\Omega\cap V(J_i)$, suppose that deleting a
set $Z_i\subseteq\Omega_i$ leaves $r_i\ge1$ components and that
each such component $P$ satisfies
\begin{equation}\label{eq:piece}
 |R|\ge m\bigl(c(P-R)-1\bigr)\qquad(R\subseteq P).
\end{equation}
Assume $|Z_i|\le\lambda(r_i-1)$ for all $i$ and
$e=\sum_i(r_i-1)\le C_e q/f^4$.

Then there exists $Y\subseteq V(J)\setminus\Omega$ with
$|Y|\le2s(3+\lambda/m)e=O(f^3e)$ such that for every
$\Omega\cup Y\subseteq M\subseteq V(J)$ each
$M_i=M\cap V(J_i)$ is connected, has order at least $k/3$ and
satisfies~\eqref{eq:limited}.
\end{lemma}
\begin{proof}
If $J$ is empty, take $Y=\varnothing$. Otherwise set
$Z=\bigcup_i Z_i$. By~\eqref{eq:joinind} on singletons,
$|\Omega_i|\ge k/3>m$. If $r_i=1$ then $Z_i=\varnothing$.

We build $s$ partitions of each $\Omega_i$, connect their nodes
by disjoint paths and average the cost of a cut over the
partitions.

\paragraph{Choosing large pieces.}
In $\Omega_i$ keep all components of $\Omega_i-Z_i$ of order at
least $m$. Add disjoint pieces $P$ of order at least $m$ satisfying
\eqref{eq:piece} until no further piece can be added. If $r_i=1$
the initial component covers $\Omega_i$. Otherwise
$r_i\le2(r_i-1)$. Thus even before adding pieces, the total
number of uncovered vertices is at most
\[
 |Z|+(m-1)\sum_{i:r_i\ge2} r_i
 \le(\lambda+2m)e\le (4c_m^2+2c_m)C_e\,q/f .
\]
We require $f>(4c_m^2+2c_m)C_e$ so that this number is below $q$.
Write $b_i$ for the new number of pieces and $B_i'$ for the set
left uncovered. Since every added piece consumes at least $m$ vertices,
\begin{equation}\label{eq:nodecount}
 \sum_i(b_i-1)\le e+(\lambda/m+2)e=O(f^2 e)=O(q/f^2).
\end{equation}

\paragraph{Attaching uncovered vertices.}
Fix $i$. Every nonempty $R\subseteq B_i'$ contains an independent
set of size at least $|R|/(2m)$. To see this, recursively split
sets of order at least $m$ at a violation of~\eqref{eq:piece}.
A violation always exists by maximality. Each split deletes fewer
than $m$ vertices per unit increase in the number of fragments.
If $\ell$ fragments remain, fewer than $m\ell$ vertices have been
deleted and fewer than $m\ell$ remain. One vertex per fragment
gives an independent set of size $\ell\ge |R|/(2m)$. Since
$\ell\le |B_i'|<q$, \eqref{eq:joinind} gives
$|\tr_{\Omega_i}(R)|\ge k|R|/(6m)\ge(s+1)|R|$.

Apply Hall's theorem to $s+1$ copies of each uncovered vertex
with $\Omega_i$ on the other side. Direct an arc from each
uncovered vertex to each of its assigned neighbors. All indegrees
are at most one, so directed cycles are vertex-disjoint. Delete one
arc per cycle, retain $s$ outgoing arcs at each uncovered vertex
and give them distinct colors from $1$ to $s$.

Contract each piece. In a fixed color, following arcs from any
uncovered vertex leads to a piece, so $b_i\ge1$. Both ends of
each arc reach the same piece. Thus every component is a tree
directed toward its unique piece. Expanding the pieces gives $s$
partitions of $\Omega_i$ into $b_i$ nodes of order at least $m$.

\paragraph{Trees represented by short paths.}
For each partition form a multigraph on its nodes, with one edge
for each short path in $J_i$ joining different nodes with interior
outside $\Omega_i$. In the disjoint union of the $s$ multigraphs
declare two edges in conflict when their paths share any vertex.
The forest criterion of~\cite[Lemma~3.6]{CFS} asks that deleting
the edges of any $d$ conflicts and all their conflicting edges
increase the component count by at most $d$.

If $d\ge s(b_i-1)$ this follows just by counting nodes. Otherwise
$d\le sq$, since~\eqref{eq:nodecount} and $b_j\ge1$ imply
$b_i-1<q$. For these $d$ conflicts temporarily remove the vertices
of their at most $2d$ paths from $J_i$. This removes at most $4d$
ends and $4d$ internal vertices. Also remove all remaining vertices
outside $\Omega_i$ with no surviving neighbor in $\Omega_i$.
Their trace in $\Omega$ lies among the removed ends, and $4d\le Q$.
By~\eqref{eq:joinweak} there are at most $96fd$ additional removals.

In each partition label every node by its component in the
remaining multigraph. Surviving vertices of $\Omega_i$ inherit
their node's label. Assign every other survivor the label of a
surviving neighbor in $\Omega_i$. As in Lemma~\ref{lem:forest},
a disagreement at a vertex or across an edge gives a surviving
short path joining different labels, a contradiction. Each
component of the surviving graph therefore carries only one label
per partition. By $T$-toughness, at most $1+(8+96f)d/T$ labels
survive per partition. Each missing label costs at least $m$
removed ends. Thus the total component count is at most
\[
 s+sd\left(\frac{8+96f}{T}+\frac4m\right)\le s+d .
\]
In particular $d=0$ gives connectivity. The criterion now supplies
a spanning tree in each partition with all representing paths
mutually vertex-disjoint. Across the $J_i$ their internal vertices form a
set $Y$ with $|Y|\le 2s\sum_i(b_i-1)\le2s(3+\lambda/m)e$
by~\eqref{eq:nodecount}.

\paragraph{Cuts in a superset.}
Fix $\Omega\cup Y\subseteq M\subseteq V(J)$. Each piece is connected
by~\eqref{eq:piece} with $R=\varnothing$. In each color the arcs
and joining paths therefore connect $\Omega_i$ inside $M_i$.
Each vertex of $M_i\setminus\Omega_i$ has a neighbor in $\Omega_i$
by~\eqref{eq:joinind}.

Fix $S'\subseteq M_i$ with $2\le c'=c(M_i-S')<q$. First count the
components meeting $\Omega_i$. For one color, expand each node of
the spanning tree into its directed tree. This gives a tree on the
pieces and the individual vertices of $B_i'$. Delete the $w$ edges
whose paths meet $S'$, treating each arc as a path of length one.
Splitting the surviving parts of each piece into components adds
at most $|S'|/m$ nodes in total by~\eqref{eq:piece}. Keep an
isolated node for any vanished piece. Splitting creates no cycle,
as one would project to a closed trail in the original tree.
Removing the isolated vertices in $B_i'\cap S'$ leaves at most
\[
 1+|S'|/m+w-|B_i'\cap S'|
\]
forest components, an upper bound on the number of components of
$M_i-S'$ meeting $\Omega_i$.

Across all colors, each deleted uncovered vertex loses its $s$
outgoing arcs. Each deleted vertex is an assigned neighbor at
most once and lies on at most one joining path. Thus the sum of
$w$ over all colors is at most $s|B_i'\cap S'|+2|S'|$. Averaging
cancels the term $|B_i'\cap S'|$.

For the components disjoint from $\Omega_i$, choose one vertex
from each. These representatives are independent, fewer than $q$
in number, and all their neighbors in $\Omega$ lie in $S'$.
By~\eqref{eq:joinind} there are at most $3|S'|/k$ of them.
Combining the two bounds gives
\[
 c'\le 1+|S'|\left(1/m+2/s+3/k\right),\qquad
 c'\le 2(c'-1)\le 8|S'|/s=|S'|/t .
\]
This proves~\eqref{eq:limited}.
\end{proof}

\paragraph{The second sample.}
Fix $K_0$ by Lemma~\ref{lem:local} and $C_e$ by
Section~\ref{sec:forest}, independently of the sampling family.
By Lemma~\ref{lem:final} and $\lambda/m=4mf$,
\[
 |Y|\le 2s(3+4mf)e\le 2c_s(3+4c_m)C_e\,q/f .
\]
We therefore take
\[
 C_Y=\left\lceil\max\{1,\,2c_s(3+4c_m)C_e\}\right\rceil .
\]
In particular $50C_Y\ge(4c_m^2+3c_m)C_e$ because $c_m=100c_s$.
Thus $f\ge50C_Y$ suffices for the uncovered-vertex estimate in
Lemma~\ref{lem:final}.

This fixes the bias in Lemma~\ref{lem:bias}. Choose $q_0$ last
so that $f\ge\max\{C_F,50C_Y\}$ and all asymptotic estimates hold
for $q\ge q_0$.

\begin{corollary}[Deterministic reserve search]\label{co:det}
After the preprocessing of Section~\ref{sec:trial}, a deterministic
algorithm returns a certificate or enumerates candidate reserves.
On a Hamiltonian input, if it returns no certificate then at least
one candidate is good. The search takes $\generalcost$ time,
including $\cost$ time outside the toughness tests.
\end{corollary}
\begin{proof}
Run the degree test. For each $D\in\A$, enumerate the sets
$\Omega$ in Lemma~\ref{lem:forest}. For each $\Omega$, enumerate
every $A'\in\A$ and output $M=\Omega\cup A'$. Stop if any test
returns a certificate.

\paragraph{Completeness.}
Suppose the input is Hamiltonian and no test returns a certificate.
Choose $D$ by Corollary~\ref{lem:base} and then $\Omega$ by
Lemma~\ref{lem:forest}. Its $m$-tough final pieces satisfy
\eqref{eq:piece}. For each component $J_i$ of $J$, put
\[
 \Omega_i=\Omega\cap V(J_i),\qquad Z_i=Z\cap\Omega_i,\qquad
 r_i=c(\Omega_i-Z_i).
\]
Singleton expansion ensures that $D$ meets every $J_i$. Since
$D\subseteq\Omega\subseteq V(J)$, each $\Omega_i$ is a nonempty
union of components of $\Omega$ before decomposition. Applying
\eqref{eq:gap} to this union with $\tau=m$ gives
\[
 |Z_i|\le\lambda\bigl(r_i-c(\Omega_i)\bigr)
        \le\lambda(r_i-1),\qquad \lambda=4m^2f .
\]

The excess $e=\sum_i(r_i-1)=r-h$ satisfies~\eqref{eq:excess}.
The trace bounds~\eqref{eq:ind} and~\eqref{eq:weak} persist in
$\Omega$, giving~\eqref{eq:joinind} and~\eqref{eq:joinweak}.
Lemma~\ref{lem:final} now supplies at most $C_Yq/f$ joining
vertices $Y$. Although $Y$ depends on $\Omega$, we try every
second seed for this $\Omega$. By Lemma~\ref{lem:bias} some $A'$
contains $Y$ and avoids $D_0$. Hence
$\Omega\cup Y\subseteq M\subseteq V(J)$. Lemma~\ref{lem:final}
gives the component condition, and~\eqref{eq:ind} gives
\eqref{eq:good} since $k/3\ge t$.

\paragraph{Running time.}
Each of the two seed enumerations and the forest enumeration
costs $2^{O(\sigma_q)}\poly$ apart from the decomposition tests.
Their product has the same bound. Each decomposition makes
polynomially many calls to Lemma~\ref{lem:gap}. Section~\ref{sec:time}
accounts for the cost of these calls.
\end{proof}

\section{A reserve from independent sampling}\label{sec:sample}

A \emph{$p$-sample} includes each vertex independently with
probability $p$. We use one such sample as the candidate reserve.
We also draw sparser samples. Either one of these is likely enough
to yield an independent $q$-set, or their low probability of
splitting into many components lets us bound the number of joins
needed by the main sample.

\begin{lemma}[Independent sampling]\label{lem:sampling}
Given $G_0$ and $q$, a polynomial-time trial returns a certificate
or a candidate reserve. On a Hamiltonian input, fix the state of
Section~\ref{sec:inputs} and use the parameters~\eqref{eq:scales}.
With probability at least $\exp(-O(q/f))$, the trial returns a
certificate or a good reserve.
\end{lemma}

\begin{proof}
Run the degree test of Section~\ref{sec:det} and return any
certificate it finds. Otherwise~\eqref{eq:samplecount} holds.
Put $n=|V(G_0)|$, $\rho=p/3$, $s=8t$ and $m=100s$. Draw a main
$p$-sample of $G_0$ and $n+1$ auxiliary samples of $G_0$ at each
rate $\rho\nu$, all independently, where
\[
 \nu=\frac1{fm}\qquad\text{or}\qquad
 \nu=\frac{q}{fmR_0}\quad
 (R_0\text{ a power of two},\quad 4q\le R_0\le n).
\]
If an auxiliary sample induces at least $q$ components, return
one vertex from each of $q$ components. Otherwise return the main sample.

\paragraph{Worst-case running time.}
Schedule all $L$ Bernoulli draws in advance. For a rate with
denominator $b$, draw a uniform integer in
$\{0,\ldots,2^{\lceil\log b\rceil}-1\}$, retrying if it is at
least $b$. Allow $\lceil\log(2L+2)\rceil$ attempts per draw.
Return the empty candidate on any timeout. The timeout probability
per draw is at most $1/(2L+2)$, so all draws finish with probability
at least $1/2$. The accepted integers are independent of the
attempt counts. Conditional on completion we may therefore use
the exact sampling law throughout the proof.

\paragraph{Reduction to the hidden graph.}
Fix the hidden state before sampling. Call a sample on $J=G_0-D_0$
\emph{ideal}. At any rate $v\le p$, a sample of $G_0$ avoids
$D_0=X\cup U$ with probability at least
$(1-v)^{2K_0q}\ge e^{-4K_0q/f}$. Conditional on avoidance, it has
the ideal law at rate $v$.

Suppose that at some auxiliary rate an ideal sample induces at least
$q$ components with probability at least $e^{-100q/f}/(n+1)$.
Then one actual sample succeeds with probability at least $z/(n+1)$,
where $z=e^{-(100+4K_0)q/f}$. The $n+1$ repetitions succeed with
probability at least $1-e^{-z}\ge z/2$, as required.

We may therefore assume that at every auxiliary rate the ideal
sample has at least $q$ components with probability below
$e^{-100q/f}/(n+1)$. It remains to show that the ideal main
sample is good with probability $\exp(-O(q/f))$. We pay for
avoiding $D_0$ only in the main sample, since any auxiliary
certificate already gives success.

For the analysis, generate an ideal $\rho$-sample $\Omega$ of $J$
and enlarge it to the main sample in Step~5. Independently retain
each vertex of $\Omega$ with probability $\nu$ to form $D$.
For any fixed $\nu$, $D$ has the ideal auxiliary law at rate
$\rho\nu$. This coupling lets us study the pieces of $\Omega$
using the bound on the components of $J[D]$. The trial itself
never computes the pieces or the paths between them.

\paragraph{Step 1. Expansion.}
With probability at least $3/4$, every independent set $I$ of $H$
satisfies
\begin{equation}\label{eq:samplelarge}
 |\tr_\Omega(I)|\ge \rho b(I)/2 .
\end{equation}
Indeed, for $r=|I|\ge1$, $b=b(I)$ and $x=b/r\ge T$,
\eqref{eq:samplecount} gives
\[
 \ln\max\{1,N_{r,b}\}
 \le \frac b x\ln\bigl(Cq(x+q)\bigr)
 \le \frac b T\ln\bigl(Cq(T+q)\bigr)\le \rho b/16 .
\]
Here $\ln(Cq(x+q))/x$ decreases for $x\ge T$ and $\rho T\gg\log q$.
For fixed $I$ the Chernoff failure bound is $e^{-\rho b/8}$.
Summing over at most $b$ choices of $r$ per $b$ gives total
failure probability at most $\sum_{b\ge T}b e^{-\rho b/16}=o(1)$.

Write $k_{\rm r}=\lfloor \rho T/4\rfloor$.
By~\eqref{eq:full} and~\eqref{eq:samplelarge},
\begin{equation}\label{eq:samplehall}
\begin{aligned}
 |\tr_\Omega(I)|&\ge(k_{\rm r}/2)|I|
     &&\text{for independent }I\subseteq V(H),\\
 |\tr_\Omega(Z)|&\ge(\rho/8)|Z|
     &&\text{for } Z\subseteq V(J).
\end{aligned}
\end{equation}
For the second inequality take a maximal independent set $I$ of
$J[Z]$. Then $|Z|\le |I|+b(I)\le(1+1/T)b(I)$ and
$|\tr_\Omega(Z)|\ge\rho b(I)/2$. Both estimates apply to sets
of arbitrary size, which will let us bound the number of pieces.

\paragraph{Step 2. Few pieces.}
For each $\Omega_i=\Omega\cap V(J_i)$ recursively split any set $P$
violating~\eqref{eq:piece}. Delete a set $S\subseteq P$ with
$|S|<m(c(J[P\setminus S])-1)$ and recurse on the remaining components.
Fix all tie breaking in advance. Let $Z_i$ be the deleted vertices
and $r_i$ the number of final pieces, taking $r_i=0$ for empty
$\Omega_i$. Put $Z=\bigcup_i Z_i$ and $r=\sum_i r_i$.
The pieces are the components of $J[\Omega\setminus Z]$.
Each split costs at most $m$ times the increase in the piece count,
so $|Z|\le mr$. Under~\eqref{eq:samplehall} every $\Omega_i$
has at least $k_{\rm r}/2\ge m$ vertices by singleton expansion,
and $|Z_i|\le m(r_i-1)$.

Fix a dyadic $R_0$ in the schedule. Consider outcomes $\Omega$
satisfying~\eqref{eq:samplehall}, $r\ge8q$ and $R_0\le r<2R_0$.
At most $4|Z|/k_{\rm r}$ pieces have size below $k_{\rm r}/4$.
Indeed, one representative per small piece gives an independent
set whose neighbors in $\Omega$ all lie in those pieces or in $Z$.
Apply the first inequality of~\eqref{eq:samplehall}.

For such an $\Omega$, thin at rate $\nu=q/(fmR_0)$. The set $D$
misses $Z$ with probability at least $(1-\nu)^{mr}\ge e^{-4q/f}$.
Conditional on avoidance, the large pieces are hit independently,
and the expected number hit is at least
\[
 (1-4m/k_{\rm r})r(1-e^{-\nu k_{\rm r}/4})
 \ge (1-4m/k_{\rm r})\min\{r/2,qk_{\rm r}/(8fm)\}\ge2q .
\]
We used $1-e^{-x}\ge\min\{x/2,1/2\}$ and $k_{\rm r}\gg fm$.
By Chernoff's bound, with conditional probability at least $1/2$
at least $q$ pieces are hit. Each gives a distinct component of $J[D]$.

Thus the probability of these outcomes $\Omega$ times $e^{-4q/f}/2$
is at most the unconditional auxiliary success probability at this
fixed rate. Summing over at most $n+1$ rates covers all $r\ge8q$ and gives
\[
 \Pr[\eqref{eq:samplehall}\text{ holds and }r\ge8q]
 \le 2e^{-96q/f}\le e^{-50q/f}.
\]

\paragraph{Step 3. Few disjoint paths between pieces.}
Fix $\nu=1/(fm)$ and put
\[
             R=\left\lceil\frac{2048mq}{\nu^2\rho^2}\right\rceil .
\]
A \emph{crossing path} has length at most three, ends in distinct
pieces and interior outside $\Omega$. We bound the probability of
\[
 \mathcal E=\{r<8q\text{ and }J\text{ contains }R
               \text{ vertex-disjoint crossing paths}\}
\]
by exposing the same pair $(\Omega,D)$ in two orders.

\emph{Condition on $\Omega$.}
On $\mathcal E$ fix $R$ such paths before thinning.
Since $|Z|<8mq$, the set $D$ avoids $Z$ with probability at least
$e^{-16q/f}$. Given avoidance, the number of paths with both ends
in $D$ is binomial with mean $\nu^2 R$, since their endpoints
are distinct and outside $Z$. With conditional probability at least
$1/2$ this number is at least $\nu^2R/2$. Let $\mathcal F$ be the
event that $\mathcal E$, avoidance and this last bound all hold. Then
\[
        \mathbb P(\mathcal F)
           \ge \tfrac12 e^{-16q/f}\mathbb P(\mathcal E).
\]
On $\mathcal F$, some two-coloring of the pieces separates the ends
of at least $\nu^2R/4$ paths with both ends in $D$, by averaging.
It colors each component of $J[D]$ uniformly because $D$ avoids $Z$.

\emph{Condition on $D$ alone.}
If $J[D]$ has fewer than $q$ components, at most $2^q$ two-colorings
of $D$ are constant on components. For each coloring choose a new
maximum packing of vertex-disjoint paths of length at most three
with oppositely colored ends in $D$ and interiors outside $D$.
This packing depends only on $J$, $D$ and the coloring.

We have not conditioned on avoidance of $Z$, which depends on
$\Omega$. Thus each vertex outside $D$ belongs to $\Omega$
independently with conditional probability
\[
              \frac{\rho(1-\nu)}{1-\rho\nu}\ge \rho/2.
\]
Each path in a fixed packing has at most two internal vertices.
Hence the paths lie wholly in $\Omega$ independently, each with
probability at least $\rho^2/4$. For a packing of size at least
$\nu^2R/4$ the expected number of such paths is at least
$\nu^2R\rho^2/16\ge128mq$. By Chernoff's bound the probability that at most $8mq$ paths lie
in $\Omega$ is at most $e^{-16mq}$. Summing over all colorings
gives a bound of $2^qe^{-16mq}\le e^{-10mq}$.

\emph{Compare the bounds.}
On $\mathcal F$, the first coloring guarantees that its fixed
maximum packing has size at least $\nu^2R/4$. Every path of that
packing lying wholly in $\Omega$ meets $Z$, since its ends are in
different components of $J[\Omega\setminus Z]$. Disjointness limits
their number to $|Z|<8mq$. Thus $\mathcal F$ requires either at least
$q$ components in $J[D]$ or one of the rare outcomes just bounded.
Using the auxiliary law of $D$ gives
\[
 \mathbb P(\mathcal E)\le 2e^{16q/f}
                \bigl(e^{-100q/f}+e^{-10mq}\bigr)\le e^{-50q/f}.
\]

\paragraph{Step 4. Few joins.}
With probability at least $3/4-2e^{-50q/f}\ge1/2$,
\eqref{eq:samplehall} holds, $r<8q$ and every packing of crossing
paths has size below $R$. Fix such an $\Omega$. Give each piece a
distinct label. Let $F$ consist of $Z$ and the vertices of a maximal
packing of crossing paths, so $|F|\le8mq+4R$.

Delete $F$, then all vertices outside $\Omega\cup F$ with no neighbor
in $\Omega\setminus F$. Their trace in $\Omega$ lies in $F$, so
\eqref{eq:samplehall} bounds these further deletions by $8|F|/\rho$.
Each surviving vertex outside $\Omega$ inherits the label of a
surviving neighbor in $\Omega$. The label is unique and adjacent
survivors agree. Any disagreement would give a crossing path of length
at most three disjoint from the packing.

By $T$-toughness of the $h$ graphs $J_i$, at most
$h+(1+8/\rho)|F|/T$ labels survive. One representative per missing
label gives an independent set with all its neighbors in $\Omega$
in $F$. Thus at most $2|F|/k_{\rm r}$ labels are missing. We obtain
\[
 e=\sum_i(r_i-1)=r-h
 \le \left(\frac{1+8/\rho}{T}+\frac{2}{k_{\rm r}}\right)|F|
 = O\!\left(\frac{mq}{\nu^2\rho^3T}\right)=O(q/f^8),
\]
using $m=\Theta(f)$, $\nu=\Theta(f^{-2})$, $\rho=\Theta(f^{-1})$
and $T=\Theta(f^{16})$.

\paragraph{Step 5. Completing the main sample.}
We can now apply Lemma~\ref{lem:final}. Step~2 gives
\eqref{eq:piece}, $r_i\ge1$ and $|Z_i|\le m(r_i-1)\le\lambda(r_i-1)$.
Step~4 gives $e\le C_e q/f^4$ for sufficiently large $q$, with
the same $C_e$ as in Section~\ref{sec:forest}. Finally,
\eqref{eq:samplehall} implies~\eqref{eq:joinind}
and~\eqref{eq:joinweak}, since $k_{\rm r}/2\ge k/3$ and
$\rho/8=1/(24f)$. The lemma supplies a set $Y$ of joining vertices
of size $O(f^3e)=O(q/f^5)$.

Take the union $M$ of $\Omega$ and an independent sample of $J$ at
rate $(p-\rho)/(1-\rho)\ge\rho$. Unconditionally, $M$ is an ideal
$p$-sample. For every $\Omega$ fixed in Step~4, the second draw
contains $Y$ with probability at least
$\rho^{|Y|}=\exp(-O(qf^{-5}\log f))$. Whenever it does,
Lemma~\ref{lem:final} gives the required order, connectivity and
cut bound~\eqref{eq:limited} in each $M_i$. By monotonicity,
\eqref{eq:samplehall} gives~\eqref{eq:good} since $k_{\rm r}/2\ge t$.

Multiplying by the probability of Step~4, the single avoidance
factor for $D_0$ and the probability of no timeout gives the
claimed lower bound $\exp(-O(q/f))$.
\end{proof}

\section{Recovering and verifying a compressed cycle}\label{sec:recover}

Both algorithms use the same test for a candidate reserve $M$.
We compress the graph outside $M$, search for a cycle, then use
matchings to check whether the cycle lifts to $G$. Each failure
reveals vertices to consider keeping explicit in the next attempt.

We prove two guarantees. Acceptance implies Hamiltonicity for
every $M$ and $q$. Conversely, on a Hamiltonian input with a good
reserve, some sequence of attempts succeeds unless we find an
independent $q$-set. We return any such certificate immediately
and break all ties by a fixed rule.

\subsection{Testing the reserve}

Write $M_i$ for the vertex sets of the components of $G[M]$. Reject
$M$ if there are more than $K_0q$ components or any has fewer than
three vertices. The empty reserve is allowed. Apply
Lemma~\ref{lem:gap} with $\tau=t_*$ to each component. A split
into $r'\ge q$ components gives a certificate by taking one vertex
from each of $q$ components. Reject $M$ on any smaller split.

Every component of a passing reserve is therefore $t_*$-tough.
For a good reserve, the $M_i$ correspond exactly to the labels of
$H$, so the size tests pass. A split into $2\le r'<q$ components
would cost at most $2t_*^2fr'<tr'$, contradicting~\eqref{eq:limited}.
Thus a good reserve passes unless we obtain a certificate.

\subsection{Which vertices to keep explicitly}

For $v\in V(G_0)$ put $\Gamma(v)=N_{G_0}(v)\cap M$, extending
$\Gamma$ to sets by unions. This includes vertices of $X$.
Place $v\in V(G_0)\setminus M$ in
$V_i$ if $\varnothing\ne\Gamma(v)\subseteq M_i$, and in $E_0$
if no such $i$ exists. Reject $M$ if $|E_0|>K_0q$. For a good
reserve, every vertex of $H-M$ sees its own $M_i$
by~\eqref{eq:good} and no other $M_j$. Hence $E_0\subseteq X$,
and Lemma~\ref{lem:local} gives $|E_0|\le K_0q$.

Each simulation starts with the explicit set $P=S\cup E_0$.
After a failed lift we may move vertices from $B_i=V_i\setminus P$
into $P$. Abort the simulation if $|P\setminus S|>K_0q$. On a good
branch we aim to maintain
\begin{equation}\label{eq:invariant}
                    S\cup E_0\subseteq P\subseteq W .
\end{equation}
The algorithm never sees $W$ and may succeed before identifying
all of $X$.

At the start of \emph{each} attempt, search $G[P]$ for an independent
$q$-set by Corollary~\ref{cor:select}. If we continue, then
$\alpha(G[P])<q$. The size cap gives $|P|\le |S|+K_0q=O(qf^{129})$.
Section~\ref{sec:promise} explains when this test can be omitted.

\subsection{Representing each component by a clique}\label{sec:representation}

\paragraph{Two direct cases.}
If $M=\varnothing$, then $E_0=V(G_0)$ and $P=V(G)$. Test $G[P]$
directly by Lemma~\ref{lem:cycle}. If $M$ has one component and
$P=\varnothing$, go directly to Section~\ref{sec:verification}
with one singleton path for each vertex of $B_1$. If $B_1$ is also
empty, Corollary~\ref{lem:absorb} applies in $M_1=V(G)$ with no paths.

\paragraph{The clique representation.}
In every other case, omit $M$ and keep $G[P]$. Call the vertices
of $B_i$ \emph{ordinary} and make them a clique together with a
private dummy vertex. Keep all original edges between distinct
$B_i$ and between $B_i$ and $P$. These are the \emph{crossing edges}.
A dummy has no neighbors outside its clique.

\paragraph{Completeness under the invariant.}
Fix a good reserve and a set $P$ satisfying~\eqref{eq:invariant}.
Outside the two direct cases, $H$ and $W$ are nonempty. Indeed,
$H=\varnothing$ forces $M=\varnothing$, while $W=\varnothing$
forces $P=\varnothing$ and gives a single label by connectivity.

Use the Euler tour from the proof of~\eqref{eq:localm}. Its assigned
contacts lie in $U\subseteq V(H)\setminus M$. Insert each unused
vertex of $H-M$ next to the dummy of its label. The vertices of
$W\setminus P$ are now ordinary. Keep their positions and both
incident edges, which remain available even within a clique.
This gives a Hamilton cycle in the representation.

Call a maximal consecutive sequence of vertices in one clique a
\emph{run}. The run containing its dummy has two distinct ordinary
endpoints since the cycle visits a vertex outside the clique.
Every crossing uses a terminal slot or meets $W\setminus P$.
Write $m$ for the number of edges of the minimizing cycle across
the original cut of $S$, $x=|W\setminus S|$ and $a_0$ for the
number of terminal slots. Since $a_0\le m+2x$, the number of
ordinary vertices incident to crossings is at most
\[
  2(a_0+2|W\setminus P|)\le 2(m+4x)\le 8K_0q
\]
by Lemma~\ref{lem:local}. We call these vertices \emph{contacts}
of the cycle in the representation and take $K_1=8K_0$.

\subsection{Separating the contacts}\label{sec:buckets}

We need a partition of each $B_i$ into buckets with at most one
contact per bucket. The following enumeration works without knowing
the contacts.

\begin{lemma}[Deterministic separation]\label{lem:hash}
For at most $K_0q$ cliques a deterministic algorithm enumerates
partitions with $O(qf^2)$ buckets in total in time
$2^{O((q/f)\log f+\log^2 q)}n^{O(1)}$. For each fixed set of at
most $K_1q$ contacts, some partition separates all contacts in
each clique.
\end{lemma}
\begin{proof}
Use the affine maps of Lemma~\ref{lem:gap}. First map the vertices
to $\lceil 8(K_1q+1)^2\rceil$ names. Two distinct vertices collide
with probability at most twice the reciprocal of the range, so a
union bound gives a map injective on the contacts. All later maps
act on these names, a universe of size polynomial in $q$. We use
one common map per round and reduce its values separately for each
output range. When the range is at least the universe size, use the
names directly. We enumerate all maps at each step.

Let $s_i$ count the contacts in $B_i$. Guess nonnegative integers
$j_i$ with $\sum_i j_i\le K_1q/f$ and put $u_i=f(j_i+1)$. Map
the names in $B_i$ into $fu_i$ buckets, giving $O(qf^2)$ buckets
overall. For the guess $j_i=\lfloor s_i/f\rfloor$ we have $s_i<u_i$.
The expected number of contacts sharing a bucket with another
contact is at most
\[
 \sum_i\frac{2s_i(s_i-1)}{fu_i}\le 2K_1q/f .
\]
Some map therefore leaves at most $z=\lfloor2K_1q/f\rfloor$
such contacts.

Guess a vector of nonnegative integers indexed by the current
buckets, of sum at most $z$. The intended entry is the contact
count $c$ when $c\ge2$, and zero otherwise. Freeze each bucket
with entry zero. Subdivide every bucket with positive entry $c$
into $8c$ buckets using a fresh common map. For the intended vector
the expected number of contacts still sharing a bucket is at most
$\sum_c 2c(c-1)/(8c)\le z/4$, summing over positive entries.
Repeat on the new buckets with budget $\lfloor z/4\rfloor$ and
stop at zero. Some branch separates every contact, and every branch
creates only $O(q/f)$ extra buckets.

The vector $(j_i)$ and the first refinement vector have $O(q)$ and
$O(qf^2)$ coordinates, respectively, and sum $O(q/f)$. Stars and
bars gives $2^{O((q/f)\log f)}$ possibilities for each. Every later
dimension is at most eight times the preceding budget, so their
contributions to the exponent sum to $O(q/f)$. We try $n^{O(1)}$
initial maps, followed by $O(\log q)$ levels with $q^{O(1)}$ maps
each. This gives the stated time.
\end{proof}

\subsection{The bucket graph and its witnesses}\label{sec:bucketgraph}

Keep $G[P]$ and replace each nonempty bucket by one vertex.
For each label, make its bucket vertices and its dummy a clique.
Keep a crossing between two buckets of different labels, or between
a bucket and a vertex of $P$, exactly when an original edge realizes
it. Store one witnessing edge per crossing. Two crossings at the
same bucket may need different witnesses within it. The dummy has
no external neighbors.

\paragraph{From a cycle to buckets.}
If the contacts are separated, shorten each run to its endpoint
buckets, counting a singleton once. All crossings survive. In each
clique insert the dummy and all unused buckets between the two
distinct endpoint buckets of the former dummy run.

\paragraph{From buckets to a cycle.}
Conversely, every Hamilton cycle in a bucket graph expands to one
in the clique representation. Use the stored witnesses for the
crossings. A bucket with two crossings uses one vertex if the
witnesses agree there, and two consecutive vertices otherwise.
A bucket with one crossing uses its witness endpoint. For a
bucket with no crossing, use any one of its vertices. In each
clique the run through the dummy has distinct endpoint buckets.
Insert all remaining ordinary vertices next to that dummy.
Each bucket occurs once, so these choices cannot reuse an ordinary
vertex.

\paragraph{Finding a compressed cycle.}
The bucket graph has order $|P|+O(qf^2)=O(qf^{129})$. Each label
contributes at most one vertex to an independent set. Thus the
pretest on $G[P]$ bounds the independence number by $(q-1)+K_0q$,
even on an incorrect guess. The same bounds hold in the direct
test when $M=\varnothing$.

Apply Lemma~\ref{lem:cycle} to the bucket graphs in a fixed order.
Stop at the first positive decision, or end this simulation if
there is none. On a Hamiltonian input with a good reserve satisfying
\eqref{eq:good} and $P$ satisfying~\eqref{eq:invariant}, the tour
in Section~\ref{sec:representation} and Lemma~\ref{lem:hash}
guarantee a positive decision whenever compression is needed.

Recover a cycle by extending a prefix as in Section~\ref{sec:outer}.
Each query uses an induced subgraph of the \emph{original} bucket
graph plus one new degree-two vertex. Its independence number is
at most $(K_0+1)q+1$. Successive edge deletions could destroy this
bound. Expand the cycle using the stored witnesses.

\subsection{Verification for every threshold}\label{sec:verification}

The direct test settles the case $M=\varnothing$. If $M$ has
one component and $P=\varnothing$, start with the singleton paths
of Section~\ref{sec:representation}, accepting if there are none.
In all other cases start with the expanded cycle. The following
verification works for every passing reserve, even if $q\le\alpha(G)$.

\paragraph{Processing a label.}
Process labels in any fixed order. For label $i$ remove its dummy
and all edges internal to $B_i$. The remaining graph is a forest
of paths, including singletons, with all free ends in $B_i$. In
the single-label direct case this forest is given at the outset.
Greedily join distinct paths at free ends using edges of $G[B_i]$.
If at least $q$ paths remain, one free end from each of $q$ paths
gives an independent $q$-set.

Otherwise match $d_*$ copies of each free end incidence to vertices
of $M_i$ along edges of $G$. A singleton has two incidences.
On failure, Lemma~\ref{lem:hall} tells us how to revise the
explicit set. On success, store the matched vertices as disjoint
lists of $d_*$ neighbors per incidence.

Keep every greedy join. Attach a distinct temporary vertex to each
free end incidence, using two even for a singleton. Arrange the
paths in cyclic order and pair the temporary vertices to join
successive paths into one simple cycle. These temporary edges
record where the reserve will be used.

\paragraph{Why acceptance is sound.}
Later labels preserve the temporary edges of earlier labels
because their ordinary endpoints lie in disjoint sets $B_i$.
Once all matchings succeed, remove the temporary vertices of
one label from the final cycle. The remaining paths have the same
end incidences as before, although the pairing may have changed.
Since $G[M_i]$ is $t_*$-tough, their stored lists still meet the
hypotheses of Corollary~\ref{lem:absorb}. Absorbing these paths
restores a cycle and preserves every other temporary edge.
Repeating for all labels proves that $G$ is Hamiltonian.

The algorithm needs only path operations and bipartite matching
for this verification. Absorption proves existence. We recover an
actual witness by decision calls in Section~\ref{sec:time}.

\begin{lemma}[Failure certificate]\label{lem:hall}
If the matching fails with fewer than $q$ paths, one can find in
polynomial time a nonempty independent set $I\subseteq B_i$ with
\[
           |I|<q,\qquad |\Gamma(I)|<2d_*|I|.
\]
On a good branch satisfying~\eqref{eq:invariant},
\[
              |I\cap V(H)|<\varepsilon |I|,\qquad
              \varepsilon=2d_*/t\le 1/(4f).
\]
\end{lemma}
\begin{proof}
From a maximum matching missing a left copy, alternating
reachability gives a Hall-deficient set of left copies. If these
represent $h$ distinct end incidences, they have fewer than $d_*h$
neighbors in total. Choose one represented end from each path
meeting those incidences. The resulting set $I$ has size at least
$h/2$, even for singletons, and is independent by maximality of
the greedy joins. Since $I\subseteq V_i$, all its neighbors in
$M$ lie among those counted above. Thus $|\Gamma(I)|<2d_*|I|$.
On a good branch~\eqref{eq:good} gives
$t|I\cap V(H)|\le|\Gamma(I\cap V(H))|\le|\Gamma(I)|$.
\end{proof}

\subsection{Paying for all failed lifts together}

After a failed matching we leave some vertices of $I$ in $B_i$
and \emph{promote} the rest into $P$. We discard the cycle and all
temporary data and try again with the same $S,M$. Guessing a new
subset after each failure would obscure the cost. We instead bound
the total number of exceptions and guess all their positions at once.

\begin{lemma}[Adaptive promotions]\label{lem:tape}
For each passing reserve, it suffices to run $2^{O(\sigma_q)}$
deterministic simulations, each with polynomially many attempts.
On a Hamiltonian input with a good reserve, some simulation succeeds
or the algorithm returns a certificate. The bound counts simulations
only.
\end{lemma}
\begin{proof}
Consider an ideal simulation for a good reserve. At failure $j$,
leave precisely $I_j\cap V(H)$ in $B_i$ and promote
$I_j\cap X$. This preserves~\eqref{eq:invariant}. A promoted
vertex never reappears in a failed set. An exception may recur,
and we charge it each time. By Lemma~\ref{lem:hall},
\begin{align*}
 (1-\varepsilon)\sum_j |I_j|
  &\le \sum_j |I_j\cap X|\le K_0q,\\
 \sum_j |I_j\cap V(H)|
  &\le\frac{\varepsilon}{1-\varepsilon}K_0q
    \le \frac{K_0q}{4f-1}\le K_0q/f .
\end{align*}
Each failure promotes at least one vertex. The total number of
positions in the failed sets is at most $2K_0q$. On a Hamiltonian input
the invariant guarantees a cycle in some bucket graph whenever
compression is needed. Hence the ideal simulation must succeed
or produce a certificate.

\paragraph{Reproducing the ideal simulation.}
Order each $I_j$ by the fixed input order and concatenate these
lists as they arise. Before each simulation guess a subset of at
most $\lfloor K_0q/f\rfloor$ of the first $\lceil2K_0q\rceil$
positions. Leave the indicated vertices in $B_i$ and promote
all others. Abort if the position budget is exceeded, a failure
promotes no vertex or $|P\setminus S|>K_0q$. Ignore unused final
positions. The number of guesses is at most
\[
          \sum_{j\le K_0q/f}\binom{\lceil 2K_0q\rceil}{j}
                  =2^{O((q/f)\log f)} .
\]

The exceptional positions in the ideal simulation form one of
these guesses. Inductively, identical earlier promotions give the
same next attempt, since all choices are deterministic. If that
attempt fails, it gives the same ordered list and the guessed
positions force the same promotions. Thus one guess reproduces
the ideal simulation even though each $I_j$ may depend on all
earlier failures. Each attempt checks the two direct cases anew.
Within one simulation the total cost of bucket searches is at most
the number of attempts times the cost of one search.
\end{proof}

\section{Proofs of the main theorems}\label{sec:time}

We first decide Hamiltonicity at a fixed threshold, then recover
a cycle using queries that increase the independence number by at
most one. Throughout this section $n$ denotes the order of the
original cycle instance.

\subsection{One call at a fixed threshold}

At threshold $q\ge q_0$ a call answers \emph{yes} or \emph{no},
or returns an independent $q$-set. Compute $S$ and $G_0=G-S$
once by Section~\ref{sec:trial}. Test each candidate reserve as
in Section~\ref{sec:recover}. For every passing reserve try the
simulations of Lemma~\ref{lem:tape} with the separating family of
Lemma~\ref{lem:hash}. Stop at the first acceptance or certificate.
Check any certificate in the graph of this call. If neither
outcome occurs, answer no.

Every yes answer is sound by Section~\ref{sec:verification}.
On a Hamiltonian input, a good reserve passes the tests and one
simulation guesses all exceptional positions correctly, unless
we find a certificate first. Both facts hold even if $q\le\alpha(G)$.

\paragraph{Deterministic search.}
Enumerate the candidates of Corollary~\ref{co:det}. On a Hamiltonian
input this finds a certificate or tries a good reserve. Thus a no
answer is conclusive.

\paragraph{Independent sampling.}
On a Hamiltonian input a trial of Lemma~\ref{lem:sampling} produces
a certificate or a good reserve with probability at least
$\exp(-Aq/f)$ for an absolute constant $A$. Choose $q_0$ so that
$\ln f\ge A$ for $q\ge q_0$. The success probability is then at
least $f^{-q/f}=2^{-\sigma_q}$. Allow
\begin{equation}\label{eq:trials}
 L_q=\lceil 6\log(n+2)\rceil\,2^{\lceil\sigma_q\rceil}
\end{equation}
independent trials. The cap bounds the worst-case running time,
and the probability of a false negative in one call is at most
\[
 (1-2^{-\sigma_q})^{L_q}\le\exp(-6\log(n+2)).
\]

\subsection{Cost of one call}\label{sec:charge}

We separate the cost of enumerating candidates from the cost of
the tests they invoke. The table includes the auxiliary vertices
used during cycle recovery.
\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hline
\textbf{Application} & \textbf{Graph order} & \textbf{Test}\\
\hline
Large component counts in Lemma~\ref{lem:gap} & $O(qf^{262})$ & Independent $q$-set\\
Localization in Lemma~\ref{lem:local} & $O(qf^{389})$ & Independent $q$-set\\
Explicit set $P$ in Section~\ref{sec:recover} & $O(qf^{129})$ & Independent $q$-set\\
Bucket graph or empty reserve & $O(qf^{129})$ & Hamiltonian Cycle\\
\hline
\end{tabular*}
\end{center}
Corollary~\ref{cor:select} bounds the cost of each of the first
three tests by $\generalcost$. For the last test,
Section~\ref{sec:bucketgraph} bounds the independence number by
$O(q)$ on every branch. Lemma~\ref{lem:cycle} therefore gives time
$2^{O(R(q)\LL(q))}\poly$. Prefix queries on a bucket graph use
this lemma directly and never restart the threshold search.

If each test costs one step, a call takes
\[
   2^{O(\sigma_q+\log^2 q+f^{64})}\poly=2^{O(R(q))}\poly .
\]
Only a constant number of enumerations are nested. Each decomposition
makes polynomially many cuts, each simulation makes at most
$1+\lceil2K_0q\rceil$ attempts, and~\eqref{eq:trials} contributes
at most $2^{O(\sigma_q)}\poly$ repetitions. Multiplying by the
largest test cost gives $\generalcost$ per call.

\subsection{When an upper bound is known}\label{sec:promise}

Suppose $\alpha(G)<q$ for the graph of this call. We can omit
all three independent-set searches in the table.

\paragraph{Toughness.}
All graphs tested for toughness are induced subgraphs of $G$.
After any deletion, one representative per component forms an
independent set. Thus fewer than $q$ components remain, and only
the small-count case of Lemma~\ref{lem:gap} is needed.

\paragraph{Localization.}
Construct $S$ as before. Since $w=\alpha(G[W])<q$ at every
prefix, Lemma~\ref{lem:local} needs no pool searches. At termination
\[
 x\le A(m+r_0+q),\qquad m\le A(q+r_0+x/T_0),\qquad r_0<q .
\]
Substitution gives $(1-A^2/T_0)x\le2A(A+1)q$. Since $T_0\ge8A^2$,
we get $x+m=O(q)$ and hence $r+|U|=O(q)$ by
Section~\ref{sec:secure}. Fix $K_0$ large enough for both versions.

\paragraph{Explicit vertices.}
We already know $\alpha(G[P])<q$. We keep the cap on the number
of labels, so the cycle test still has independence number $O(q)$
on every branch.

The cycle test now dominates the cost. Either algorithm takes
$2^{O(R(q)\LL(q))}\poly$ time per call. Greedy certificate checks
may be retained.

\subsection{From decisions to witnesses}\label{sec:outer}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:random}]
It suffices to solve Hamiltonian Cycle. For Hamiltonian Path,
handle graphs of order at most one directly and otherwise add a
universal vertex. This preserves $a$. Deleting the new vertex
from a Hamilton cycle gives a Hamilton path, and every Hamilton
path extends to such a cycle. Solve cycle instances of order
below $q_0$ by exhaustive search.

\paragraph{Recovering a cycle at threshold $q$.}
Call the decision procedure on $G$. A no answer ends the search.
After a yes answer, grow a path from an arbitrary vertex $v$.
If any call returns a certificate, interrupt the search and apply
the threshold rule below.

While at least two vertices remain unused, try each unused neighbor
$y$ of the last vertex. Take the graph induced by $v$ and the
unused vertices and add a new vertex $z$ adjacent only to $v,y$.
A Hamilton cycle in this graph must use $vzy$. Exchanging that
segment for the current path extended to $y$ proves that the
query is positive exactly when the extension lies on a Hamilton
cycle of $G$.

Choose the first $y$ giving a yes answer. With one vertex left,
check the two closing edges directly. Return only a cycle verified
in $G$. If no extension works or verification fails, answer no.
Each threshold uses at most $1+n^2$ calls. Every query graph $F$
is an induced subgraph of $G$ with at most one added vertex, so
$\alpha(F)\le a+1$.

\paragraph{No supplied bound.}
Start at $q=q_0$. Whenever a call returns a certificate, increase
$q$ by one and restart on $G$. The certificate belongs to $F$,
so it proves $q\le a+1$ even if it contains the new vertex.
The threshold never exceeds $\max\{q_0,a+2\}$. There are at most
$n+2$ thresholds, giving total time $2^{O(R(a)\LL(a)^2)}\poly$
by Section~\ref{sec:charge}.

\paragraph{Supplied bound.}
Given $b\ge a$, put $b'=\min\{n,\lfloor b\rfloor\}$ and take
$q=\max\{q_0,b'+2\}$. Since $a$ is an integer,
\[
                  \alpha(F)\le a+1\le b'+1<q .
\]
No call can return a certificate. Section~\ref{sec:promise}
applies throughout recovery and gives total time
$2^{O(R(b)\LL(b))}\poly$ on every input.

\paragraph{One-sided error.}
Use fresh randomness in each call. Conditional on any preceding
history, the probability of a false negative is at most
$\exp(-6\log(n+2))$. If no such error occurs, the path always
has a valid extension after a yes answer. A union bound over
at most $(n+2)^3$ calls gives total error at most
$(n+2)^{3-6/\ln 2}<1/3$. Verification rules out false positives.
This proves Theorem~\ref{th:random}.

\paragraph{Faster deterministic search on positive inputs.}
Run the general deterministic algorithm in parallel with a copy
of the supplied-bound algorithm for each $b=1,\ldots,n$. Give
each active copy one step per round. Accept either answer from
the general algorithm. From a guessed copy accept only a complete
witness verified in $G$.

If a witness exists, the copy with $b=a$ finds one within
$2^{O(R(a)\LL(a))}\poly$ rounds. Otherwise the general algorithm
terminates within its original bound. An invalid guess cannot
delay another copy, even if it never halts. The simulation adds
only a polynomial factor, proving Theorem~\ref{th:main}.
\end{proof}

The bounds are asymptotic. The bond count in
Lemmas~\ref{lem:cutcount} and~\ref{lem:cutblocks} is explicit.
The initial threshold $q_0$ remains unevaluated.

\section{Conditional lower bounds}\label{sec:lower}

Both lower bounds use the same reduction. A CNF formula with
$L$ literal occurrences gives a directed graph on $h=\Theta(L)$
vertices. Replacing vertices by cliques gives an undirected graph
of independence number $h$. Enlarging one clique raises its order
to $h^2$ while preserving both the answer and the independence
number. A small modification handles Hamiltonian Path.

\paragraph{Two hypotheses.}
We use the Satisfiability Hypothesis (SH) of Stearns and
Hunt~\cite{SH90} in its equivalent size formulation for
$3$-SAT~\cite[Lemma~2.1]{SH}. For every fixed $0<\varepsilon<1$,
there is no deterministic algorithm for $3$-SAT on $v$ variables
and $m$ clauses running in time $2^{O((v+m)^{1-\varepsilon})}$.

For the randomized bound we use Xiaoyu Li's length hypothesis at
$C=1/2$~\cite[Section~2.1 and Hypothesis~2.14]{XLi}. It states
that no randomized algorithm with error probability at most $1/3$
decides satisfiability of arbitrary CNF formulas within
$2^{L/\sqrt{\log L}}$ steps for all sufficiently large $L$.
Here $L$ counts literal occurrences and $\log$ has base two.

\begin{theorem}[Conditional lower bounds]\label{th:lower}
For both Hamiltonian Cycle and Hamiltonian Path, the following
exclusions hold even on graphs of order $n=a^2$ supplied with
a maximum independent set and a partition into $a$ cliques.
\begin{enumerate}
\item Under SH, no deterministic algorithm runs in time
$2^{O(a^{1-\varepsilon})}\poly$ for any fixed $0<\varepsilon<1$.
\item Under the length hypothesis at $C=1/2$, no randomized
algorithm with error probability at most $1/3$ runs in worst-case
time $2^{o(R(a))}\poly$. The same bound is impossible in
expectation for a zero-error algorithm.
\end{enumerate}
\end{theorem}

\subsection{A reduction that certifies the independence number}

\begin{lemma}[Reduction from CNF satisfiability]\label{lem:lower-reduction}
Let a CNF formula have $L\ge1$ literal occurrences, $v$ occurring
variables and $m$ nonempty clauses, with no empty clause.
Put $h=3L+4v+m\le8L$. In polynomial time we can construct
equivalent instances of Hamiltonian Cycle and Hamiltonian Path
with independence numbers $h$ and $h+1$, respectively, satisfying
all the promises of Theorem~\ref{th:lower}.
\end{lemma}
\begin{proof}
Discard unused variables. For each variable $i$ with $d$ occurrences,
make a row of vertices
\[
  \ell,\ b_0,\ p_1,u_1,\ b_1,\ \ldots,\ p_d,u_d,\ b_d,\ z
\]
with arcs in both directions between consecutive vertices. Row
vertices are distinct across variables. Add a connector $e_i$ with
arcs to both ends of row $i$, and arcs from both ends of that row
to $e_{i+1}$, with indices taken cyclically. Add one vertex $c_C$
per clause $C$. If occurrence $j$ in this row belongs to $C$, add
the two arcs of $p_j\to c_C\to u_j$ for a positive occurrence and
of $u_j\to c_C\to p_j$ for a negative occurrence. A row has
$3d+3$ vertices. Adding the connectors and clause vertices gives
$h=3L+4v+m\le8L$ since $v,m\le L$.

In a directed Hamilton cycle each $b_j$ must use both its row
neighbors, since using just one would close a proper directed
two-cycle. This leaves one free incidence at each of $p_j,u_j$.
If the cycle does not link them directly, each must use the vertex
of the clause containing this occurrence. Together they exhaust its
two incidences. Thus a clause vertex cannot connect different
occurrences. Replacing every such detour by a direct arc leaves
each row traversed in one direction.
Reading a left-to-right traversal as true, every detour certifies
a true literal of its clause. Conversely, traverse each row according
to a satisfying assignment and insert each clause vertex at one
true occurrence. The connectors link the rows into a directed
Hamilton cycle.

\paragraph{Eliminating orientations.}
Replace each digraph vertex $i$ by a clique $Q_i$ of order at least
three with two designated vertices $x_i,y_i$, called ports. The only
edges between cliques are $y_i x_j$ for arcs $i\to j$.
A Hamilton cycle crosses the cut of each clique a positive even
number of times. Four crossings would use both incidences at both
ports and leave the other vertices isolated from the cycle. Two
crossings at the same port would likewise strand the rest of the
clique. Hence the cycle traverses each clique as a single path
between its ports. Orient one traversal from $x_i$ to $y_i$.
Every subsequent traversal then has the same orientation, so
contracting the paths gives a directed Hamilton cycle. Conversely,
expand each vertex of a directed Hamilton cycle to a spanning path
between its ports. Choosing one nonport vertex from each clique
gives an independent set of size $h$. The partition into $h$
cliques proves optimality.

\paragraph{Paths and padding.}
Start with triangles. For the path instance replace the nonport
vertex of one triangle by two leaves, one adjacent to each port.
Keep the edge between the ports. The leaves force the endpoints of
a Hamilton path. Identifying them recovers a Hamilton cycle in the
original graph. Conversely, splitting the nonport vertex of the
triangle opens any Hamilton cycle into such a path. The two leaves
and one nonport vertex from each other clique form an independent
set of size $h+1$. The two pendant edges and the remaining cliques
partition the graph into $h+1$ cliques.

The initial orders are $3h$ and $3h+1$, respectively. In either
instance add enough nonport vertices to an unmodified clique to
bring the order to $a^2$. This is possible since $h\ge8$. The port
argument applies to the enlarged clique. The same independent set
and the enlarged clique partition still certify $a$, and the output
has polynomial size.
\end{proof}

\subsection{Transferring the bounds}\label{sec:transfer}

\begin{proof}[Proof of Theorem~\ref{th:lower}]
Handle empty formulas and empty clauses directly. Otherwise
apply Lemma~\ref{lem:lower-reduction} and call the proposed
algorithm once, preserving its error probability.

For $3$-SAT, $L\le3m$ gives $a\le24m+1$ and $n=a^2$. A
deterministic $2^{O(a^{1-\varepsilon})}\poly$ algorithm would
solve $3$-SAT in time $2^{O((v+m)^{1-\varepsilon})}$, contradicting
SH~\cite[Theorem~3.1, $b=1$]{SH}.

For arbitrary CNF formulas let $D=L/\sqrt{\log L}$ for $L\ge2$.
Since $a=\Theta(L)$ and $n=a^2$, we have $R(a)=\Theta(D)$ and
$\log n=o(D)$. A bounded-error algorithm taking $2^{o(R(a))}\poly$
time would decide satisfiability in $2^{o(D)}$ steps, including the
reduction. This contradicts the length hypothesis.

For a zero-error algorithm with the same expected bound, take
the least positive integer $u$ with $2^{u^2}\ge L$ and set
$b=\lfloor L/(2u)\rfloor=(1/2+o(1))D$. Stop after $2^b$ steps
and answer no on timeout. For large $L$, Markov's inequality
bounds the error by $2^{o(D)-b}<1/3$, and even with a step
counter the simulation takes fewer than $2^D$ steps.
\end{proof}

\newpage
\subsection{The remaining logarithmic gap}\label{sec:open}

Write the time as $2^{O(g(a))}\poly$, with
$R(a)=a/\sqrt{\log(2+a)}$ and $\LL(a)=\log\log(4+a)$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hline
\textbf{Inputs} & \textbf{Algorithm} & \textbf{Upper bound on $g(a)$}\\
\hline
Arbitrary, $a$ unknown & Deterministic or randomized & $R(a)\LL(a)^2$\\
Positive, $a$ unknown & Deterministic & $R(a)\LL(a)$\\
Supplied $a\le b=O(a)$ & Deterministic or randomized & $R(a)\LL(a)$\\
\hline
\end{tabular*}
\end{center}

\paragraph{The lower bound on positive inputs.}
Under the length hypothesis, no algorithm with error at most
$1/3$ on every input can guarantee $2^{o(R(a))}\poly$ time on
\emph{all positive inputs}, even with the extra information in
Theorem~\ref{th:lower}. No time bound on negative inputs is needed
for this conclusion.

Indeed, apply Lemma~\ref{lem:lower-reduction} to a CNF formula of
length $L$. Put $D=L/\sqrt{\log L}$ and use the cutoff
$2^b=2^{(1/2+o(1))D}$ from Section~\ref{sec:transfer}. Answer no
on timeout. If the formula is satisfiable, the instance is positive
and the assumed bound is $2^{o(D)}$ since $a=\Theta(L)$ and $n=a^2$.
Thus for large $L$ every run finishes before the cutoff.
If the formula is unsatisfiable, a timeout can only decrease the
error.

The exclusion holds even for expected time on positive inputs.
Take a majority of three independent runs. Before truncation,
the error is at most $3(1/3)^2(2/3)+(1/3)^3=7/27$.
Apply the cutoff to their combined time. On positive instances
Markov's inequality bounds the additional error by
$3\cdot 2^{o(D)-b}=o(1)$. In either case, for all sufficiently
large $L$ we would decide CNF satisfiability with error at most
$1/3$ in fewer than $2^D$ steps, including the reduction and the
step counter. This contradicts the length hypothesis. The finitely
many smaller lengths can be handled by exhaustive search.

\smallskip
\noindent\textbf{Open problem.}
Without knowing $a$, can we solve Hamiltonian Cycle and Hamiltonian
Path on arbitrary graphs, deterministically or with bounded error,
in worst-case time
\[
                 2^{O(a/\sqrt{\log(2+a)})}\poly\,?
\]

\noindent\textbf{Two sources of the gap.}
Even with $a$ known, specifying $O(q)$ changes to a forest among
$q(\log q)^{O(1)}$ candidate arcs costs a factor $\LL(a)$ in the
exponent (Lemma~\ref{lem:cycle}). Appendix~\ref{app:signed} removes
this factor on structured instances. Appendix~\ref{app:limits}
leaves open whether the full input can guide the choice of a
representation preserving at least one Hamilton cycle.

When $a$ is unknown, independent-set search costs a second factor
of $\LL(a)$. Exact search in $2^{O(R(q))}q^{O(1)}$ time would
contradict the length hypothesis (Theorem~\ref{th:select}).
Theorem~\ref{th:tasks} pairs a faster cycle test with a weaker
requirement. For a fixed integer $C>1$, distinguish $\alpha(J)<k$
from $\alpha(J)\ge Ck$, allowing either answer in between.

\clearpage
\appendix
\section{Proof of the ordered rerouting lemma}\label{sec:orderproof}

We prove Lemma~\ref{le:order} by adapting Liu, Yang and
Zeng~\cite[Sections~4--6]{LYZ} to a prescribed order of the rows.
Removing $b_i,c_i$ from each selected row leaves paths between
outer vertices. We must reconnect these paths through the removed
vertices and use a first-column edge at the earliest selected row.

The choice of rows determines the paths, which in turn determine
which joins are compatible. We resolve this dependence in three
steps.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item Prepare the columns and set aside a tough reserve in each
middle part. Temporarily exclude the fourth vertices of the earliest
rows in each part from the choice of joins.
\item Choose the forced first-column edge. Its earlier endpoint
determines which rows we select. We show that excluding earlier
rows leaves every join needed in the next step available.
\item With the paths now fixed, choose two trees of compatible
joins. One tree ensures connectivity and the other corrects degree
parity. An Euler tour determines the attachments to be made inside
the middle parts.
\end{enumerate}

In this appendix $m$ denotes the number of rows, $\beta$ is the
sum of the three independence numbers in Lemma~\ref{le:order},
and the constants have the following local meanings. In particular
$T$ here is the constant called $K$ in that lemma.
We use
\[
 t=10^{52},\quad d=10^9,\quad T=10^{112},\quad
 K=10^6,\quad B=10^9,\quad h=10^{11}.
\]
Here $B$ is the number of initial rows protected in each middle
part, $K$ is a cut threshold, and $h$ bounds the number of vertices
we may release from each reserve.

\subsection{Preparing the three graphs}
Begin with one part in each of $G_1,G_{23},G_4$. A part always
carries the graph induced by its remaining vertices. Whenever a
nonempty part has order at most $T$, discard all rows meeting that
part. Whenever a larger part fails $T$-toughness, split it by a
violating cut, record the resulting components as child parts, and
discard the rows meeting the cut. Discarding a row removes it from
all columns. Every surviving middle pair stays in the same middle
part by the edge $b_ic_i$.

The following rule modifies~\cite[Lemma~4.1]{LYZ}. In each middle
part, \emph{deactivate} the fourth vertices of its first $B$ remaining rows
in order $\prec$, or of all its rows if fewer remain. Deactivation
removes a vertex from $G_4$ alone. Its row remains available and
all first vertices stay active. Apply this rule initially and
after every change. An inactive fourth vertex of a
surviving row stays among the first $B$ positions of its middle part,
because parts only shrink or split. Thus the inactive fourth
vertices in a final middle part are precisely those of its first
$B$ rows. Ignore empty parts.

For each column graph, record every child component at a split
before deleting partners or deactivating vertices. Choose one vertex
from the last nonempty set of each leaf, including leaves that
vanish immediately. Representatives of distinct leaves were in
different components at their first separating split. Since all
parts are induced, they are nonadjacent in the original column
graph. Thus its independence number bounds the number of leaves.

For a tree with $l$ leaves, the branching numbers $r$ at the splits
satisfy $\sum (r-1)=l-1$. Since $r\ge2$, their sum is at most
$2(l-1)$. Small parts cost at most $Tl$ rows
and splits at most $2T(l-1)$, charged in the graph causing the
discard. Deactivations cost no rows. The process terminates since
without deletions only finitely many refinements are possible.
Summing the charges over the three graphs discards at most
$3T\beta$ rows. Thus at least one row survives. All remaining
nonempty parts have order greater than $T$ and are $T$-tough.

\subsection{Reserves and alternative neighbors}\label{sec:reserve}
Use the surviving rows from now on. Let $\mathcal H$ be the family
of final middle parts. Each row has a \emph{label}, the unique
$H\in\mathcal H$ containing its middle pair. Define a bijection
from the outer vertices to the middle vertices by
\[
                 w(a_i)=b_i,\qquad w(d_i)=c_i .
\]
This includes inactive fourth vertices. For an outer vertex $u$,
let $\lambda(u)$ be the label of its row.

\paragraph{Sampling the middle parts.}
Use the factor theorem in \cite[Theorem~3.2]{CFS} to take a $d$-factor
in every final part. The required degree $d$ is even, $T\ge d$, and
each part has order at least $d+1$. Denote the unions of the middle
and outer factors by $F_W$ and $F_U$, respectively. The latter
contains only active vertices.

Apply the simultaneous form of~\cite[Lemma~4.7]{CFS} to the middle
parts as in~\cite[Lemma~4.1, Part~2]{LYZ}. We need only properties
(1) and (2) of the sampling lemma. Omitting (3) permits its sharper
upper bound. Use the following two families of lists.
\begin{itemize}
\item Take the neighborhoods in $F_W$ and the images under $w$ of
the neighborhoods in $F_U$. Index each neighborhood by its center,
retaining repetitions. Each list is a single part of size $d$.
By regularity and injectivity of $w$, each vertex occurs in at
most $d$ lists of each kind.
\item In each $H$ take two lists of second vertices $b_i$. The first
consists of those in the first $B$ rows of $H$ under $\prec$, and
the second contains those in all remaining rows of $H$. These lists
are disjoint and have sizes $B$ and $|V(H)|/2-B$, both at least $10^9$.
\end{itemize}

An image list may meet several middle parts. We test it once on
their union and use a common conflict relation when adding the
joining paths in the proof of~\cite[Lemma~4.7]{CFS}. Thus at most
one joining path contributes interior vertices to the list. The
additive allowance of two vertices is paid only once for the entire
list. The toughness and expansion guarantees hold separately in each
middle part.

Use the parameters
\[
 k_*=10^7,\quad p=0.02,\quad d_1=d,\quad d_2=2d^2,\quad
 \tau=t+h,\quad \rho=2d+h.
\]
The minimum list size required for this $p$ is $10^9$.
The list families are ordinary in the terminology of \cite{CFS} since
the incidence at any size $r$ is at most $r^4$. The first-family
pieces through a vertex have union of size at most $d_2$.
With $s=\lceil4.1\tau\rceil$, $m_*=100s$, and
\[
 g=\left\lceil(1.075/p)\max\{10^3k_*^3,\rho,2m_*(s+1)\}\right\rceil,
\]
we have
\[
  s<4.11\cdot10^{52},\qquad g<1.83\cdot10^{109},\qquad
  \frac{25s}{6}(2+d_2+3/p)<4\cdot10^{71}.
\]
Both the last bound and $1.04g$ are below $T$. For the expansion bound
of~\cite[Lemma~3.3]{CFS}, delete the neighborhood of a
nonempty independent set $J$ in $H$. If at least two components
remain, toughness gives $|N_H(J)|\ge T|J|$ since each vertex of
$J$ is isolated. Otherwise $J$ consists of one universal vertex
and $|V(H)|-1\ge T$.

The resulting reserve $D_H\subseteq V(H)$ induces a $\tau$-tough
graph, and $|N_H(J)\cap D_H|\ge\rho |J|$ for every independent set
$J$ of $H$. At least $0.95pB=0.019B>K$ of the first $B$ rows of $H$
have $b_i\in D_H$. The other list guarantees
$|D_H|\ge0.019(|V(H)|/2-B)>h+3$.

\paragraph{Alternative neighbors.}
Write $D_*=\bigcup_{H\in\mathcal H}D_H$.
Let $X_*$ be the active outer vertices with $w(u)\in D_*$,
where all first vertices are active. Each outer factor neighborhood
contains at most $1.05pd+2=0.021d+2<0.023d$ vertices of $X_*$. For
$L\subseteq X_*$, counting edges from $L$ to its neighbors outside
$X_*$ gives
\[
      0.977d|L|\le0.023d\,|N_{F_U}(L)\setminus X_*|.
\]
Hall's theorem therefore gives disjoint sets $Y_x$ of twenty
neighbors of each $x\in X_*$, all active, outside $X_*$ and in
its own column. Indeed, the displayed ratio exceeds twenty, so
Hall's condition holds for twenty copies of each $x$.

\paragraph{What the reserve guarantees.}
Release at most $h$ vertices of $D_H$, leaving a set $C_H$ of
at least three vertices. Extending a cut of $H[C_H]$ by the released
vertices gives a cut of $H[D_H]$ with the same number $r$ of
components. For $r\ge2$ the original cut has size at least
$\tau r-h\ge tr$. Thus $H[C_H]$ is $t$-tough. Every nonempty
independent set $I$ of $H$ satisfies
\begin{equation}\label{eq:reserve}
         |N_H(I)\cap C_H|\ge(2d+h)|I|-h\ge2d|I|.
\end{equation}

Let $H'$ be any induced subgraph of $H$ containing $C_H$, and
let $J$ be any matching on a subset of $V(H')\setminus C_H$.
Then $H'+J$ has a Hamilton cycle containing $J$. We derive this
case of~\cite[Lemma~3.2]{LYZ} to make clear when we use
independence.

Start with the edges of $J$ and the unmatched vertices outside
$C_H$ as singletons. Join ends of distinct paths using edges of
$H'$ until no further join is possible. From any $r>0$ end
incidences choose one of those incidences on each path they meet.
Their positions form an independent set $I$ in $H$, since $H'$
is induced and the joins used the original graph. Each path
accounts for at most two incidences, so $|I|\ge r/2$. By
\eqref{eq:reserve} the $r$ incidences together have at least
$dr$ neighbors in $C_H$. Hall's theorem applied to $d$ copies
of every incidence supplies disjoint lists of $d$ neighbors.
Path absorption from Section~\ref{sec:leaf} now gives the claimed
cycle. All edges of $J$ survive. This argument also covers empty
$J$ and the case $V(H')=C_H$.

\subsection{Forcing a join at the first selected row}

Form a directed multigraph on the labels $\mathcal H$. For each
$x\in X_*$ and $y\in Y_x$ draw an arc $(x,y)$ from $\lambda(x)$
to $\lambda(y)$. The notation records the actual outer vertices,
so the arc represents an available edge within one outer column.
Loops and parallel arcs are allowed.

Take an inclusion-minimal nonempty set $\mathcal J$ of labels
with fewer than $K$ arcs leaving it. The whole set qualifies.
Call an arc \emph{internal} if both labels belong to $\mathcal J$.
Every $H\in\mathcal J$ has more than $K$ first vertices $x\in X_*$
among its first $B$ rows. Since fewer than $K$ arcs leave
$\mathcal J$ in total, at least one of these vertices starts an
internal first-column arc.

For an outer vertex $u$, let $i(u)$ denote its row. Among \emph{all}
internal first-column arcs choose $e_*=(x_*,y_*)$ minimizing
\[
             i_*=\min\nolimits_{\prec}\{i(x_*),i(y_*)\}.
\]
The earliest endpoint may be the target. The two outer vertices
are distinct, even if their labels agree. Select exactly the
surviving rows with labels in $\mathcal J$ and indices $i$ satisfying
$i_*\preceq i$. In particular, both endpoints of $e_*$ belong to
selected rows.

\paragraph{Every internal arc is still available.}
For each $H\in\mathcal J$, some internal first-column arc starts
in its first $B$ rows. Consequently $i_*$ is no later than the
$B$th row of $H$. Every earlier surviving row of $H$ therefore
has an inactive fourth vertex. No internal fourth-column arc
can meet it, and no internal first-column arc can meet it by
the choice of $i_*$. This proves the assertion and explains why
we deactivated the fourth vertices before sampling.

Remove the middle vertices of the selected rows and their three
row edges from $C$. The remaining \emph{outside paths} pair the
outer vertices of selected rows, one first and one fourth vertex
per path. Even consecutive rows leave a one-edge path between them.
All unselected rows stay intact on these paths. For each end $u$
write $\bar u$ for the other end of its path. We define this pairing
only now, since it depends on the rows that were selected.

\subsection{Two spanning trees compatible with the forced join}\label{sec:trees}

We modify the two-tree argument of~\cite[Lemma~5.1]{LYZ} to keep
$e_*$ available for an unconditional join. The trees have vertex
set $\mathcal J$ and use internal arcs as undirected edges.
If $|\mathcal J|=1$, take both trees empty. Otherwise proceed as
follows.

\paragraph{Bounding the number of arcs used at each source label.}
Keep all internal arcs. Redirect every arc leaving $\mathcal J$
to a new root, even if its source lies on an unselected row.
Add arcs from labels to the root until exactly $K$ arcs enter it.
Every nonempty proper subset of $\mathcal J$ has at least $K$
outgoing arcs by minimality, and $\mathcal J$ itself now has $K$.

Keep an inclusion-minimal arc set satisfying these cut inequalities.
It contains no loops. Each retained arc leaves some \emph{tight}
set, a set with exactly $K$ outgoing arcs. For two tight sets
containing the same vertex, submodularity of the outgoing cut size
and the lower bounds on the union and intersection show that their
intersection is tight. At any vertex of positive outdegree,
intersect one such set for each outgoing arc. Every one of these
arcs leaves the intersection, so the outdegree is at most $K$.

Delete the root. For every partition of $\mathcal J$ into $l$ classes
at least $K(l-1)$ retained arcs go between classes. Indeed, summing
the $l$ cut bounds counts each crossing arc once, together with
the $K$ arcs to the root.

\paragraph{Avoiding conflicts.}
For an internal arc $e=(x,y)$ put $P_e=\{x,y\}$ and
$\overline{P_e}=\{\bar x,\bar y\}$. Distinct arcs $e,f$ conflict if
their endpoints meet a common outside path or some $Y_u$ meets
both $\overline{P_e}$ and $\overline{P_f}$. Each outer vertex is
incident with at most twenty arcs. A source has twenty choices,
and each target belongs to just one list and is never a source.
Thus the two paths at $e$ account for at most $4\cdot20$ conflicts.
Its two mates meet at most two lists, each of size twenty, and
the mates of those entries are each incident with at most twenty
arcs. This adds at most $2\cdot20^2$ conflicts. In this count only
entries on selected rows have mates. The bound of $880$ applies
also to $e_*$, whether or not it was retained.

Remove $e_*$ and its conflicts from the retained arcs. Every
partition into $l\ge2$ classes still has at least
$K(l-1)-881\ge(K-881)(l-1)$ crossing arcs. In particular, the
remaining undirected multigraph is connected.

We need two trees that avoid conflicts even across the two trees.
Take two disjoint copies of this multigraph. Declare the two copies
of any arc to conflict, and extend every original conflict to all
four pairs of copies. Each edge, together with all its conflicting
edges, accounts for at most $2(880+1)$ edges. For any $j$ conflicts
delete their edges and all edges in conflict with them. If the two
copies now have $l_1,l_2$ components, the partition bound gives
\[
    (K-881)\bigl((l_1-1)+(l_2-1)\bigr)
        \le 2j\cdot 2(880+1)=3524j .
\]
Thus the total increase in the number of components is at most $j$.
This is the hypothesis of~\cite[Lemma~3.6]{CFS}, which gives a
conflict-free spanning forest with one tree per copy. Their
projections $T_1,T_2$ are edge-disjoint because the two copies of
each arc conflict. Together they use at most $K$ arcs starting at
any one label.

\paragraph{Marking the paths.}
Mark the two outer vertices of each tree arc and of $e_*$. The two
ends of an arc lie in the same column and hence on different paths.
The conflict rule puts marks of distinct arcs on different paths
as well. For any $Y_u$, at most two entries on selected rows have
a marked mate. Indeed, all such mates must belong to one marked
arc. Both conclusions hold also when the trees are empty.

\subsection{Assembling one cycle}\label{sec:assembly}

\paragraph{Releasing middle vertices.}
Releasing a vertex removes it from the reserve only. It remains
available in the graph. For each $H\in\mathcal J$ let
\begin{align*}
 E_H&=\{i:\text{row }i\text{ survives in }H\text{ and }i\prec i_*\},\\
 F_H&=\{i:\text{row }i\text{ survives in }H\text{ and }d_i
                 \text{ is inactive}\}.
\end{align*}
By construction $E_H\subseteq F_H$ and $|F_H|\le B$. Release from
$D_H$ every vertex in
\begin{equation}\label{eq:release}
                 \{b_i:i\in E_H\}\ \cup\ \{c_i:i\in F_H\}.
\end{equation}
This releases both middle vertices of each earlier row and the
partner $c_i=w(d_i)$ of \emph{every} inactive fourth vertex,
including those in selected rows. An inactive $d_i$ has no list
of alternative neighbors, so we keep $c_i$ available for attachment.

Also release $w(x)$ for each selected source $x$ of label $H$ that
has an arc leaving $\mathcal J$ or is the source of a tree arc or
of $e_*$. Fewer than $K$ arcs leave $\mathcal J$ in total, at most
$K$ tree arcs start at $H$, and $e_*$ has one source. Thus the
number released in each part is at most
\[
            |E_H|+|F_H|+2K+1\le 2B+2K+1<h .
\]
Denote the remaining reserve by $C_H$. The original sets $X_*$
and $Y_x$ stay fixed.

\paragraph{Joining the ends whose partners remain reserved.}
Let $U$ consist of the selected outer ends $x$ with
$w(x)\in C_{\lambda(x)}$. By \eqref{eq:release} every such $x$
is active and hence belongs to $X_*$. No mark belongs to $U$.
The partners of marked sources were released, and marked targets
were outside $X_*$ from the outset.

Every arc from $x\in U$ is internal, so all twenty entries of $Y_x$
are on selected rows. They lie outside $X_*$ and hence outside $U$.
None is a marked source. A marked target belongs to the list of
its marked source, which is outside $U$, so disjointness of the
lists excludes marked targets as well. At most two entries of
$Y_x$ have a marked mate, by the conflict rule.

We give a short variant of the joining argument
of~\cite[Lemma~5.2]{LYZ}. The same observation will also be used
in Appendix~\ref{app:matching}.

\begin{forestfact}
In a finite acyclic digraph of maximum indegree one, each weak
component is a tree with exactly one vertex of indegree zero.
\end{forestfact}
\begin{proof}
An undirected cycle would give its last vertex in topological
order two incoming arcs. In a tree on $b$ vertices the indegrees
sum to $b-1$.
\end{proof}

For each $x\in U$, disregard the entries of $Y_x$ with a marked
mate. Any $r$ lists still contain at least $18r$ distinct ends, hence
meet at least $9r$ outside paths. By Hall's theorem we can reserve
two candidate paths for each $x$, all $2|U|$ paths distinct.
On each candidate path fix the corresponding end in $Y_x$.

Contract the outside paths. For each $x\in U$ choose one of its two
candidates and draw an arc from the path of $x$ to that candidate.
There are no loops, since $x$ and its candidate end are in the same
column. Indegrees are at most one, and a marked path has indegree
zero. If there is a directed cycle, redirect one arc of the cycle
to its unused candidate. Since all candidate paths are distinct,
that candidate had indegree zero and lies off the cycle. No path
from outside could have entered the cycle, since each of its
vertices already had an incoming arc.
The change therefore destroys the cycle and creates none. Repeat
until the digraph is acyclic.

By the forest observation, each component now contains at most
one marked path. Undo the contractions and realize each chosen
arc by its edge from $x$ to the chosen end. These edges use distinct
ends, so the resulting forest has maximum degree two. Each mark
is still an endpoint, and no path contains two marks. Every exposed
end now has an unreserved partner under $w$.

\paragraph{The forced join and the tree choices.}
Join $x_*$ to $y_*$ by $e_*$. The two ends lie on distinct paths,
neither of which contains a tree mark. Each tree arc $(x,y)$ now
offers a choice between joining its two paths at $x,y$ and leaving
them separate. Distinct tree arcs use disjoint pairs of paths.
After all choices, extend each exposed end $u$ by its original
edge $uw(u)$.

Form a multigraph $Q$ on $\mathcal J$ with one edge for each
extended path, joining the labels of its ends. For a tree arc
$(x,y)$ let $p',q'$ be the opposite ends of its two paths before
the tree choices. Write $u=\lambda(x)$, $v=\lambda(y)$,
$r=\lambda(p')$ and $s=\lambda(q')$. The two contributions to $Q$
are
\[
 \begin{array}{ll}
 \text{join} & rs,\\[2pt]
 \text{leave separate} & ur,\ vs .
 \end{array}
\]
We distinguish edge occurrences even when their labels agree.

\paragraph{Connectivity.}
Start with a temporary copy of $T_1$. Remove an unprocessed
temporary edge $uv$. The walk $u,r,s,v$ crosses the cut created
by its removal. Choose the option supplying a crossing edge and
insert that occurrence in the tree. This restores a spanning tree.
The inserted edge is permanent because later choices use disjoint
pairs of paths. After every temporary edge has been replaced,
the resulting tree lies in $Q$ regardless of the choices for $T_2$.

\paragraph{Parity.}
Initially leave the two paths of each $T_2$ arc separate. Switching
the choice for $uv$ changes the degree vector modulo two by
\[
  (\mathbf e_r+\mathbf e_s)+(\mathbf e_u+\mathbf e_r)
      +(\mathbf e_v+\mathbf e_s)=\mathbf e_u+\mathbf e_v ,
\]
where $\mathbf e_w$ denotes the unit vector of label $w$.
The identity also accounts for loops. Root $T_2$ and process its
nonroot labels from the leaves upwards. Whenever the current
degree is odd, switch the choice on the parent edge. This fixes the
degree parity at that label without disturbing any descendant.
The root has even degree by the handshaking lemma. The spanning
tree secured by $T_1$ remains in place. For a single label both
trees are empty, but the forced join of two distinct paths leaves
at least one path. Thus in all cases $Q$ is connected and every
label has positive even degree.

\paragraph{Restoring the middle vertices.}
For each $H\in\mathcal J$ take
\[
                   H'=H-\bigcup_{i\in E_H}\{b_i,c_i\}.
\]
The omitted pairs already lie on the outside paths. By
\eqref{eq:release}, $C_H\subseteq V(H')$. In particular a released
$c_i$ with $i\in F_H\setminus E_H$ remains in $H'$ for the
attachment to $d_i$. The extended paths have distinct ends by
injectivity of $w$, all outside the remaining reserves in their
respective parts. Each contains an original outside path in its
interior. Their interiors partition the vertices outside the
union of the $H'$.

Take an Euler tour of $Q$, as in~\cite[Lemma~2.1]{LYZ}.
Traverse each extended path in place of its edge. At each transition
of the tour insert a temporary edge between the corresponding
ends in the same part. This yields one cycle through all extended
paths. A single loop causes no exception, since its path has
an internal vertex.

Process the parts in any order. For the current part $H$, remove
all its temporary edges from the current cycle. The remaining
paths pair the exposed vertices of $H'$. Their interiors avoid
$H'$, since it has yet to be processed. Prescribe the pairs
determined by these \emph{remaining paths} in $H'$ using
Section~\ref{sec:reserve}. They may differ from the deleted
transitions. Expand each prescribed pair of the resulting Hamilton
cycle back into its path, even if that pair was already an edge
of $H'$. This inserts all of $H'$ into one cycle and keeps the
temporary edges of every unprocessed part.

The final cycle keeps every edge of $C$ outside the selected row
edges. At $a_{i_*}$ it uses the preceding edge and $e_*$, so it
omits $a_{i_*}b_{i_*}$. This proves Lemma~\ref{le:order}.
\hfill$\square$

\section{Prescribing a matching in a tough graph}\label{app:matching}

In Lemma~\ref{lem:prescribe} the representatives must work for
\emph{every} later choice of matching. Following Liu, Yang and
Zeng~\cite[Lemma~3.1]{LYZ}, we first choose one representative per
list and then show how to assemble a cycle preserving an arbitrary
matching on those representatives. Throughout this appendix
$t=t_*=10^{52}$ and $d=d_*=10^9$.

We use the construction of Chen, Folz and Shan~\cite{CFS}, abbreviated
CFS throughout this appendix. A \emph{stage} refers to their proof of
Theorem~2.1 in Section~4.3, and a \emph{step} to the subsequent
assembly in Sections~2.2--2.5. We modify Stages~2, 6 and~8 to
choose the representatives and Stage~10 to include the matching.
The other stages, Lemma~4.7, Corollary~4.8 and Theorems~2.2--2.6
supply the remaining structure. We give the modified construction
in Sections~\ref{sec:unassigned} and~\ref{sec:spares}, trace the
prescribed edges through the assembly in Section~\ref{sec:keep},
and record the estimates used from CFS in Section~\ref{sec:cfschecks}.

Write $G$ for the graph in the lemma, $X_0=\{z_1,z_2\}$ for the
ends of $e$, and $P_1,\ldots,P_m$ for the lists. In a complete
graph take any $w_i\in P_i\setminus X_0$. For any matching $J$
on the representatives, put the ends of each edge of $\{e\}\cup J$
consecutively in a cyclic ordering. This works since $|V(G)|\ge3$.
Otherwise, deleting all but two nonadjacent vertices gives
$|V(G)|\ge2t+2$, as required by CFS Theorem~2.1. Here $t=10^{52}$
is the parameter denoted by $t_0$ in CFS. Other notation in this
appendix is local.

\subsection{The vertices that must remain available}

The construction chooses a set $S_0$ and disjoint \emph{modules}
outside it. Each module contains one or more disjoint \emph{cores}.
Write $S_0^*$ for the vertices of $S_0$ unused by the fifteen trees
reserved for joining switches. A different tree, on the modules,
will correct parity. Each of its edges is realized by an
\emph{extended path} between cores of its two modules.

The aim is to strengthen CFS Theorem~2.1(5). For every matching
$J$ as above and every set $Y$ satisfying
\begin{equation}\label{eq:cfsY}
                 L_0\cup S_0^*\subseteq Y\subseteq V(G),
\end{equation}
we need disjoint nontrivial paths in $(G+J)[Y]$ containing all
edges of $\{e\}\cup J$. Here $L_0$ is the set of possible child
vertices outside $S_0$ specified in Stage~7. The internal vertices
of the paths must be precisely the vertices of $Y$ outside the
cores. All ends must lie in cores in $L_0$, with an even number
in each module. This freedom in $Y$ lets us reserve other vertices
for joining the paths later.

A \emph{child arc} points from a parent to one of the neighbors
chosen for it. As in~\cite[Section~3.1]{LYZ}, it suffices to choose
the representatives so that $X=X_0\cup\{w_1,\ldots,w_m\}$ satisfies
\begin{equation}\label{eq:protect}
\begin{gathered}
 X\subseteq S_0^*,\qquad
 X\text{ avoids every extended path},\\
 \text{no child arc enters }X .
\end{gathered}
\end{equation}
The first condition guarantees availability. The other two leave
room at every prescribed end for an edge continuing towards a core.

\subsection{Choosing representatives among unassigned vertices}\label{sec:unassigned}

Liu, Yang and Zeng strengthen a neighborhood bound from $340$
to $340.1$ to allocate an extra reserve list to each $P_i$ in
Stage~5. We instead keep the original allocation. The key is that
a vertex can remain unassigned in Stage~8. We ensure that every
$P_i$ contains such a vertex.

\paragraph{Stage 2.}
As in~\cite[Lemma~3.1]{LYZ}, add the disjoint $P_i$ as the second
family in the first application of CFS Lemma~4.7. Each has the
required minimum size $d=10^9$. Each vertex is in at most one
new list. Only the first family contributes to the bound on the
union of list parts through a vertex, so this bound is unchanged.
For $p_0=0.0195$, adjoining $X_0$ to the sample preserves the
required toughness by part~(1) of that lemma and gives
\[
       D_i=P_i\cap S_0,\qquad
       |D_i|\ge0.95p_0d=18{,}525{,}000.
\]
The extra lists are used only in this application. In particular,
Stage~7 will make no assumption about $P_i\setminus S_0$.
Carry out Stages~3--5 unchanged, retaining the original disjoint
reserve lists of size $340$ in $S_0$.

\paragraph{Stage 6.}
In the application of CFS Lemma~4.7 choosing $S'_0$ inside $S_0$,
add the $D_i$ to the first family. They are long lists since
$|D_i|\ge10^7$. Keep the original short lists. Partition each
list $U$ into $\lceil |U|/11\rceil$ parts of size at most eleven.
Write $f_0=10^9$. A vertex belongs to at most $2f_0+1$ long
lists, well below the incidence allowance $r^4$ at any long
list size $r$, and at most one short list. All parts through
the vertex share it, so we may take
\[
                 d_2=1+10(2f_0+2)=20f_0+21 .
\]
With $p=0.19$ and $s=\lceil4.1\cdot50000\rceil=205000$, the
only threshold affected by this increase is
\[
 \frac{25s}{6}(2+d_2+3/p)
    <1.70834\cdot10^{16}<1.709\cdot10^{16}=\tau_0 ,
\]
where $\tau_0$ is the toughness guaranteed for $G[S_0]$. The
factor and the independent-set expansion are unchanged. We do
not request the optional component property in this application.
The sharper upper bound of Lemma~4.7(2) therefore applies.
Put $L=S'_0\setminus X_0$ and $B_0=S_0\setminus(S'_0\cup X_0)$.
Then
\begin{align*}
 |D_i\cap B_0|
 &\ge (1-1.05p)|D_i|-2\lceil |D_i|/11\rceil-2\\
 &\ge 0.618|D_i|>11{,}000{,}000.
\end{align*}
For each old short list the corresponding lower bound is
$340-2p\cdot340-2\lceil340/11\rceil-2=146.8$, so the required
$145$ entries still exist. Fix a set $Z_i$ of $1000$ vertices in
each $D_i\cap B_0$. These sets are disjoint from one another but
may meet old reserve lists.

\paragraph{Stage 8.}
Keep the independent choice of a category at each vertex of $B_0$.
The categories are $B'_0$ for children, $U_0$ for the parity tree,
and $U_{j,r}$ for $1\le j\le15$ and $1\le r\le6$ for the other
trees. The respective probabilities are $2/5$, $1/8$ and $a_r$,
where
\[
       a_1=1/8000,\qquad a_2=1.56a_1,\qquad
       a_{r+1}=3.12a_r\quad(2\le r<6).
\]
The subsequent split of $U_{j,1}$ into two equal-probability
categories does not change the total. The probability that a vertex
receives any category is
\[
       \frac25+\frac18+15\sum_{r=1}^6 a_r
                  =0.933403993728<0.945.
\]
Require at least one unassigned vertex in each $Z_i$.
The failure probability is at most $0.945^{1000}<\exp(-51)$.

Impose the new tests \emph{simultaneously} with the old ones.
The original bad events have probability below $\exp(-51)$ by
the Stage~8 estimates. For example, fewer than five hits in $B'_0$
among $145$ fixed entries of an old list has probability at most
$\binom{145}{4}(3/5)^{141}<\exp(-51)$. Each vertex participates
in at most one new test, so it now occurs in at most $124f_0+2$
tests. Each test uses at most $f_0$ independent vertex choices.
With $\eta=\exp(-49)$ we have
\[
               2f_0(124f_0+2)\eta<1 .
\]
Since $\log(1-\eta)\ge-2\eta$, the product of the complementary
weights over the dependencies of any event exceeds $\exp(-1)$.
Multiplying by $\eta$ gives more than $\exp(-51)$. The local lemma
thus gives all requirements at once. Choose an unassigned
$w_i\in Z_i$ for each $i$.

\paragraph{Why Stage 9 preserves the choice.}
The only child arcs entering $S_0$ have heads in $B'_0$.
The extra arcs of Stage~9 end in $A'_0\subseteq L_0$, outside
$S_0$. Thus no child arc enters $X$, and its vertices still
have their own outgoing choices. The fifteen trees use only
vertices of $L$ and the sets $U_{j,r}$. The connecting paths of
the parity tree have ends in $U_0$ and interiors in $L$.
Their extensions follow child arcs to the cores. Since $X$ misses
all these starting sets and $L$, and no child arc enters $X$,
all three conditions in \eqref{eq:protect} hold. Every choice
so far is independent of $J$.

\subsection{Completing the prescribed edges to paths}\label{sec:spares}

Fix any matching $J$ on a subset of the representatives and
any $Y$ satisfying \eqref{eq:cfsY}. All added pairs are inside
$S_0^*$. We use the factors, patches and trees already chosen in
$G$. In particular, no module or core acquires an internal edge,
so the sparsity hypothesis in CFS (2.5) is unchanged.

Recall how Stage~9 selects the arcs. No arc leaves a core, and
every vertex outside the cores has at least five outgoing arcs.
The maximum indegree is one, so the directed cycles are pairwise
vertex-disjoint. Delete one arc from each directed cycle, including
each two-cycle. The extra arcs of Stage~9 start in $U_0$, which
has indegree zero, so they survive. At least four outgoing arcs
remain at every noncore vertex. Designate one as preferred, giving
priority to the extra arc when present, and two others as spares.

Every child lies in $L_0\cup B'_0$, where $B'_0\subseteq S_0^*$,
so $Y$ is closed under spare arcs. We also need every extended
path to lie in $Y$. In Stage~9 the connecting paths for all
sixteen trees are chosen simultaneously and are vertex-disjoint
\cite[pp.~47--48]{CFS}. The parity tree uses endpoints in $U_0$,
disjoint from the binary trees of the fifteen switches. Its
connecting paths therefore avoid all fifteen switch trees, even
where their interiors lie in $L$. These paths lie in
$S_0^*\subseteq Y$, and every further vertex of an extension is
a preferred child in $Y$. Extensions starting at different
vertices of $U_0$ cannot merge, since the indegree is at most
one and no child arc enters $U_0$.

No spare arc enters an extended path. The connecting segments
lie in $U_0\cup L$, which receives no child arc, and every
subsequent vertex already receives its unique incoming arc
as a preferred child.

\paragraph{Degrees.}
Let $K_0$ consist of $\{e\}\cup J$ and one alternating class of
edges on each extended path. By \eqref{eq:protect}, $K_0$ is a
matching and no spare arc enters any of its ends. Each internal
vertex of an extended path has degree one in $K_0$, regardless
of the chosen class.

Process the vertices of $Y$ outside the cores in topological order
of the spare arcs. At a vertex of current degree $b$, choose $2-b$
outgoing spare arcs. An end of $\{e\}\cup J$ or an internal vertex
of an extended path has $b=1$. At any other vertex there is at most
one incoming arc and no initial edge, so $b\in\{0,1\}$. This includes
representatives left unmatched by $J$. No later decision changes the
degree. Core vertices have degree at most one, since none on an
extended path can receive a spare arc.

\paragraph{Acyclicity.}
Temporarily retain just the chosen spare arcs, including isolated
vertices of $Y$. By the forest observation in
Section~\ref{sec:assembly}, each component has a unique vertex of
indegree zero. Every end of $K_0$ has indegree zero, so all these
ends lie in distinct components. Adding $K_0$ joins the components
in disjoint pairs. In particular, different prescribed edges lie
on different paths at this stage. After omitting isolated core
vertices we have precisely the required nontrivial paths, except
possibly for parity. Their ends are children in cores and thus
belong to $L_0$.

The prohibition on incoming arcs in \eqref{eq:protect} is essential
to this argument. If a vertex $p$ of degree zero had just the
two spare choices $p\to x,p\to y$ and $xy$ were prescribed,
the rule at $p$ would close a triangle. The construction excludes
this configuration.

\paragraph{Parity.}
Exchanging the two alternating classes on an extended path
leaves every internal degree unchanged and toggles the two core
degrees between zero and one. All spare choices remain valid,
and the forest argument applies to the new class. Exactly the
two endpoint modules change parity. Root the parity tree and
process nonroot modules from the leaves upwards, exchanging on
the parent edge whenever the current module has an odd number of
ends. The root finishes even since the total number of ends is
even. No prescribed edge has changed.

\subsection{Preserving the prescribed edges through assembly}\label{sec:keep}

We first reserve the paths leading to the switches, then cover the
remaining vertices in $G+J$ and extend each path to two roots.

\paragraph{Reserving the roots and switches.}
Run Steps~1--2 of CFS in $G$. At level one the roots in a module
$D$ are $Q_D=D\cap R$. At higher levels, CFS Theorem~2.2 gives
a linear forest in each core. Its original components are called
\emph{strands}, and their ends are the \emph{old roots}.
CFS Theorem~2.3 fixes a set $Q_D$ of additional roots and a conflict
relation on the possible contacts in $C_f$. We choose $Q_D$ before
we know which contacts will be ends of the cover. The activations
and the matching promised by part~(2) of that theorem can wait
until we know these ends.

Each strand supplies two roots and every $Q_D$ has even size.
There is at least one module, and every module has either a
nonempty level-one root set or a core containing a strand.
CFS Theorems~2.4 and~2.5 give an access path from each root to
its own switch and paths pairing the remaining switch terminals,
called exits. The strands lie in $A\cup W$, the additional roots
in $R\cup Z$, and the nonroot vertices of the access trees in
$W\cup W'$. The rest of each access path and the switches lie in
$S_1\cup S_2$. The interiors of the exit paths use only the
fifteen reserved trees. By the disjointness in CFS Theorem~2.1,
the remaining set $S$ satisfies
\[
                 A_f\cup B_f\cup C_f\cup L_0\cup S_0^*\subseteq S .
\]
Apply Section~\ref{sec:spares} with $Y=S$. The resulting paths
contain $e$ and every edge of $J$.

\paragraph{Extending through the modules.}
Our invariant is that every path present before a module is
processed survives as a subpath, possibly reversed. For each
untreated module $D$, let $Y_D$ be the union of its core vertices
in $S$. The forest meets $Y_D$ only at the original degree-one
ends in that set. Processing $D$ must cover the rest of $Y_D$
and leave an even number of end incidences there.

At level one add uncovered vertices of $Y_D$ as singletons and
join adjacent ends in $Y_D$ on distinct paths until no such join
remains. Subsequent operations can only merge these paths and do
not change their ends in $Y_D$. Hence ends there on distinct
final paths are nonadjacent.

In a higher-level module, encode each path with two ends in $Y_D$
by the pair of those ends. Encode a path with just one end in
$Y_D$ by an edge from that end to a fresh private leaf. These
positions in $Y_D$ are distinct and belong to $L_0$, which avoids
$A_f\cup B_f\cup C_f$. Apply CFS Theorem~2.6 once to the disjoint
union of the graphs $G[S\cap V]$ over all cores $V$ of $D$.
The theorem permits prescribed pairs between different components.
A single application is essential because contacts in different
cores may conflict.

Indeed, independent sets restrict to independent sets in each
core. The expansion bounds into $A_f$ add since the cores are
disjoint. Restricting the core factors preserves the degree upper
bounds, including those into $B_f$, and the lower bounds into
$A_f,B_f,C_f$ because all three sets survive. Summing CFS (2.5)
over the cores gives (2.6). At module scale $m_D$ the conflict
bound is $m_D^{0.012}\le m_D^{0.013}$. Theorem~2.6 thus supplies
a spanning linear forest containing the prescribed pairs and leaf
edges, with all other ends at pairwise nonconflicting positions
in $C_f$.

Expand each pair to its path and replace each auxiliary leaf edge
by the path it represents, discarding the leaf. The first operation
subdivides an edge and the second restores a distinct far end
outside $Y_D$. The inserted interiors are disjoint and avoid $Y_D$,
so neither operation creates a cycle. All old paths survive.
Parity in $Y_D$ is preserved since adding a singleton creates two
incidences and joining two ends there consumes two.

\paragraph{Activation in higher-level modules.}
In each such module $D$, the end incidences in $Y_D$ now form
an even set of pairwise nonconflicting contacts. Their positions
are distinct because the conflict relation is reflexive.
Apply CFS Theorem~2.3(2) to this set. Each activation creates
two new end incidences, at $x(v)$ and $z(v)$ for contact $v$.
The theorem guarantees that the other end of every path carrying
a new incidence is old. Consequently $x(v)$ and $z(v)$ lie on
\emph{distinct paths of the activated forest}. They may come from
the same original strand. A trivial path carries both an old
and a new incidence at its one vertex.

Thus $vx(v)$ extends the cover to one old root. The matching
edge at $z(v)$ joins the old root of the other path to a root in
$Q_D$. These extensions are disjoint over all contacts, since
each activated path has at most one new end and the matching
uses each additional root once. The remaining paths pair old
roots, and the remaining matching edges pair additional roots.

\paragraph{End incidences at level one.}
Given any $r$ end incidences in $Y_D$, choose one on each path
they meet. Their positions form an independent set of size at
least $r/2$. Expansion by four into $Q_D$ in CFS Theorem~2.1(2)
gives at least $2r$ neighbors. Hall's theorem therefore assigns
two candidate roots to each incidence, with all candidates
distinct. Start with the $2$-tough graph of even order on $Q_D$
and add a separate vertex for each incidence, adjacent to its
two candidates. The number of added vertices is even. CFS
Lemma~2.7 gives a perfect matching in this auxiliary graph.

Replace each auxiliary vertex by its position on the cover.
For a singleton $v$ the two matched edges now meet at $v$ and
extend it to a path between two distinct roots, as explained
in~\cite{CFSnotes}. Unused roots are matched in pairs. Thus at
every level the cover has become a family of paths between roots,
and each root occurs exactly once as an end.

\paragraph{Joining the cycles.}
Append the access paths at the roots. The resulting paths and
the exit paths together use each terminal once. Their interiors
partition the vertices outside the switches. Each interior is
nonempty, so no path edge lies inside a switch.

Each switch offers two pairings of its four terminals, each
realized by two disjoint paths covering the switch. Choosing one
pairing per switch gives a spanning $2$-factor. If it has several
cycles, some switch meets two of them, since every cycle meets
a switch and the exit paths connect all switches. Changing the
pairing there joins those two cycles. Repeat until one cycle
remains. Only edges inside switches change, so the Hamilton cycle
of $G+J$ retains $e$ and all of $J$.\hfill$\square$

\subsection{Estimates used in the structural construction}\label{sec:cfschecks}

We detail the sampling and rotation estimates on which the
construction relies. Within each paragraph the parameters have
the meanings given in the indicated result of CFS.

\paragraph{Factor neighborhoods in Lemma 4.7.}
Before adding the joining paths, the first sample $W$ must satisfy
\begin{equation}\label{eq:factorlower}
               |N_F(v)\cap W|\ge pd_1/3\qquad(v\in V(F))
\end{equation}
for the $d_1$-factor $F$. This is a lower bound in the factor
itself. Expansion in the ambient graph alone would not suffice.
We index the neighborhood lists by their centers, counting equal
lists with multiplicity. In Section~\ref{sec:reserve} and in the
choices of $S_0$ and $S'_0$ we have $d_1=10^9$. For the choice of
$R^+$ above level one, via CFS Corollary~4.8(1), $d_1=2\cdot10^{33}$.
In each case the ordinary list test gives the stronger lower bound
$0.95pd_1$.

The remaining application, the choice of $R$ above level one,
has $d_1=1080$ and $p=0.19$. For a fixed neighborhood the sampled
count $X$ has mean $\mu=205.2$. Applying Markov's inequality to
$\exp(-X)$ gives
\[
  \Pr(X\le\mu/3)\le \exp(\mu/3)\,\mathbb E\exp(-X)
          \le \exp\bigl(-(2/3-1/\mathrm e)\mu\bigr)<\exp(-60).
\]
This is the special lower-tail test of CFS. The disjoint lists
of size $340$ in Stage~6 serve only as reserves. We need an upper
bound on how many entries the sample takes from them.

To see why this distinction matters, suppose $d_1=340$.
Indexing by centers would put each vertex in $340$ lists, contrary
to the required disjointness. If we counted identical lists only
once, the sides of a $K_{340,340}$ component of the factor would
give two disjoint lists. Taking $100$ vertices on one side and
none on the other meets both upper bounds $2p\cdot340$ but
violates~\eqref{eq:factorlower}. This example concerns only the
implication from the upper tests to the lower bound.

Even under this latter convention, one can impose both tests
on each such neighborhood in the first draw. With $\mu=64.6$,
the upper-tail estimate of CFS and the preceding lower-tail
calculation give combined failure probability at most
\[
  \exp(-24.8)+\exp\bigl(-(2/3-1/\mathrm e)\mu\bigr)<\exp(-19.2).
\]
Keep the original weight $\exp(-12.4)$ for this combined event.
The sum of weights at a vertex remains at most $\nu/4=10^{-5}$,
by disjointness and the estimates on p.~37 of CFS. Using the
actual $340$ variables of the event, its weight times the product
of the complementary weights of its neighbors is at least
$\exp(-12.4-2\cdot340\cdot10^{-5})>\exp(-19.2)$. Thus the local
lemma still applies. Our construction needs only the original
upper tests on the reserve lists.

\paragraph{Event weights in Lemma 4.4(2) and Claim 8.2.}
For each bad event $E$ use the weight $x_E=\sqrt{u_E}$, where
$u_E$ is its individual failure bound~\cite{CFSnotes}. We need
both a bound on the total weight at one mark and a bound on
$x_E$ in terms of the number of marks on which $E$ depends.

For $\ell$ candidate edges put $j=\lfloor\ell/\rho\rfloor$.
The weak and strong tests have failure bounds
$\exp(-p^2\ell/(4\rho))$ and $\exp(-p^2j/8)$, respectively.
Since $\ell\ge\rho j$, both weights are at most $\exp(-p^2j/16)$.
Summing as in CFS (4.5)--(4.6) gives total weight at most $b^{-2}$
at any mark.

In CFS Claim~8.2, $b=\sigma$ and $p=s^{-0.49}$.
For an additional event depending on $n'$ marks, the estimates of
\cite[Claim~8.2, p.~76]{CFS} give
\[
\begin{array}{c|cc}
 \text{Test} & \text{Failure bound }u_E & \text{Bound on }p^2n'\\ \hline
 \text{(ii)} & \exp(-s^{0.009}) & 1\\
 \text{(iii)} & \exp(-s^{1.974}) & s^{1.4848}
\end{array}
\]
In (iii) we count only marks with positive weight, so
$n'\le s^{2.4648}$. Each mark occurs in fewer than $s^4$ additional
tests. The weaker of the two failure bounds therefore suffices
to bound the total weight at that mark by
\[
             \sigma^{-2}+s^4\exp(-s^{0.009}/2)<\sigma^{-1}.
\]

For the dependency product we use the individual bounds in the
table. Both satisfy $u_E\le\exp(-c_0p^2n')$ with the same
$c_0\le1$ as in CFS Lemma~4.4(2). With the local parameter
$k=10^{60}$ and $\sigma\ge k^{1500}$, the estimate for that lemma
gives $c_0p^2/2\ge\sigma^{-0.98}/(32k^{10})\ge2/\sigma$.
Consequently $x_E\le\exp(-2n'/\sigma)$. The events sharing a mark
with $E$ have total weight at most $n'/\sigma$. Since all weights
are below $1/2$, the inequality $\ln(1-x)\ge-2x$ gives
\[
 x_E\prod_{E'\sim E}(1-x_{E'})
 \ge x_E\exp(-2n'/\sigma)\ge x_E^2=u_E.
\]
The local lemma now imposes all tests simultaneously.

\paragraph{A uniform estimate for the original tests.}
The square roots of the common bounds also suffice for the
per-mark sum in Lemma~4.4(2). Take $c_0=1/(16\rho)$ and use the
full support. A weak test has at least $\ell$ distinct outside
marks, with $\ell\ge\rho j\ge2j$, and a strong test has $2j$ marks.
The square root is then at most $\exp(-p^2j/(16\rho))$.
By CFS (4.5)--(4.6), at scale $r$ and group weight $i$ the
number of tests at a mark is at most $(2br)^{c_4 i}$ and the
new weight bound is $\exp(-(c_1/\rho)b^{0.02}i r^{1/16})$.
Here $c_1/\rho\ge k^{-15}$ since $c_1\ge k^{-11}$ and $\rho\le k^4$.
For $b\ge k^{1500}$ and $k\ge10^{60}$ we have
$4k^{16}\le b^{0.017}$, so at each dyadic scale $r$,
\[
 c_4\log(2br)\le 2k b^{0.003}r^{1/16}
        \le \tfrac12 k^{-15}b^{0.02}r^{1/16}.
\]
The remaining coefficient $\tfrac12 k^{-15}b^{0.02}$ is at least
$3\log b$. Summing first over group weights $i\ge1$ and then over
$r=2^a$ gives at most
$2b^{-3}\sum_{a\ge0}2^{-a/16}<50b^{-3}\le b^{-2}$.
Here we used $\exp(1-2^{a/16})\le2^{-a/16}$.

\paragraph{Arc multiplicities in Lemma 4.10.}
In both applications, to the strands in CFS Section~5 and the
cover in CFS Section~7, each arc from Lemma~3.8 contributes a
distinct edge to the auxiliary multigraph of CFS (4.14).
This includes parallel arcs and arcs in opposite directions.
By (4.14) a tail and its prohibited head span at most $24$ edges,
so the prohibition costs at most $24$ arc occurrences. In the
cover construction the disjoint triples add at most two to each
degree and at most $|U|$ edges inside any test set $U$, within
the allowances of (4.14).

\paragraph{The growth estimate in Claim 6.1.}
In the switch construction put $a_j=2^jk_0/2$. For the scales
actually reached, the contribution to the path weight is bounded by
\[
 \frac{88}{\sqrt{a_j}\,\phi(a_j)^{3/2}}
                  =\frac{88}{(a_jb'/2)^{1/4}} .
\]
Use the expression on the right to extend the finite sum to
infinity. The ratio is $2^{-1/4}$, so the sum is at most
$88(4/(k_0b'))^{1/4}/(1-2^{-1/4})$. This avoids evaluating
$\phi$ outside its domain~\cite{CFSnotes}.

\clearpage
\section{Proximity to a path forest and the compressed cycle test}\label{app:proximity}

A spanning linear forest is a collection of disjoint paths covering
all vertices, with singletons allowed. We first prove that a Hamiltonian
graph $G$ has a Hamilton cycle retaining all but $O(\alpha(G))$ edges
of any such forest. For a greedily chosen forest, this also bounds
the number of edges to add. The cycle test encodes only these changes.

\subsection{A small set for joining paths}\label{sec:core}

Recall $t_*=10^{52}$, $d_*=10^9$ and $K=10^{112}$ from
Section~\ref{sec:leaf}. Put $D_\star=8t_*$. Our goal is a small
tough set that supplies many neighbors to every independent set.
We first thin the neighborhoods, then use short cycles to connect
the retained vertices. All thresholds here are independent of $q$.

\begin{lemma}[Thinning a neighborhood]\label{lem:thin}
Let $X,Y\subseteq V(H)$, possibly overlapping. Suppose every
independent $I\subseteq X$ has at least $b|I|$ neighbors in $Y$,
where $b$ is a positive integer. Some $Y'\subseteq Y$ of size at most
$b|X|$ has the same property.
\end{lemma}
\begin{proof}
Choose $Y'$ inclusion-minimal with the required property. Deleting
$y\in Y'$ would violate the bound for some independent $I_y\subseteq X$.
Thus $y\in N_H(I_y)$ and $|N_H(I_y)\cap Y'|=b|I_y|$.
Process the $I_y$ in any order and let $B$ be the union of the sets
already processed. The intersection $I_y\cap B$ is independent,
so at least $b|I_y\cap B|$ neighbors in $Y'$ have already appeared.
Hence $I_y$ adds at most $b|I_y\setminus B|$ new neighbors.
Summing gives $|Y'|\le b|X|$, since every $y$ appears.
\end{proof}

\begin{lemma}[Overlapping Hamiltonian subgraphs]\label{lem:layers}
Put $\nu=8t_*$. For some absolute integer
$T_\star\ge\max\{2D_\star,2d_*,t_*\}$, every $T_\star$-tough graph
$J$ of order at least $T_\star+1$ has a partition $W_1,\ldots,W_\nu$ and
sets $L_j\supseteq W_j$ such that
\begin{enumerate}
\item $|N_J(I)\cap W_j|\ge D_\star|I|$ for every independent $I$ in $J$ and every $j$,
\item $J[L_j]$ is Hamiltonian for every $j$, and
\item each vertex belongs to at most two of the sets $L_j$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $s=8t_*$ and $m=100\nu s$. Take an even integer $g$ so large that
\[
 \frac{49g}{100\nu}\ge\max\{D_\star,2(s+1)m,3\}
\]
and the local lemma estimate below holds. Choose $T_\star\ge\max\{2g,2d_*,t_*\}$ so that
\[
           8\nu s\left(\frac{1+2\nu}{T_\star}+\frac1m\right)<1.
\]
Every independent set $I$ has at least $T_\star|I|$ neighbors, by deleting
its neighborhood if $|I|\ge2$. For a singleton use toughness if it
has a nonneighbor, and the order bound otherwise.

\paragraph{Choosing the partition.}
Take a spanning $g$-regular subgraph by \cite[Theorem~3.2]{CFS}.
Use the lists of \cite[Lemma~4.3]{CFS} in $J$. For each independent
$I$, its neighborhood contains disjoint lists of total size at least
$49g|I|/50$. Each vertex occurs in at most
$10^4g(10^{20}g^2)^{2i-1}$ lists of size $gi$, for $i\ge1$.
Include the $g$-element neighborhoods in the regular subgraph as
additional lists. Each vertex occurs in exactly $g$ of these.

Color vertices independently and uniformly with $\nu$ colors.
For each list of size $u$ and each color, the probability of fewer
than $u/(2\nu)$ occurrences is at most $\exp(-u/(8\nu))$.
Give that event weight $x_u=\exp(-u/(16\nu))$. The total weight of
events involving any vertex is at most
\[
 \nu g x_g+\nu\sum_{i\ge1}10^4g(10^{20}g^2)^{2i-1}x_{gi}
 \ \le\ \frac1{32\nu}.
\]
The series is geometric with ratio tending to zero as $g$ increases.
All weights are below $1/2$. For a size-$u$ event the product of
$1-x$ over dependent events is at least $\exp(-u/(16\nu))$,
using $1-x\ge e^{-2x}$. The asymmetric Lov\'asz local lemma~\cite[Lemma~3.5]{CFS} gives a
coloring avoiding every bad event. Its classes $W_j$ expand every
independent set by a factor at least $49g/(100\nu)$.
Also every vertex has at least $g/(2\nu)$ regular-subgraph neighbors
in each $W_j$.

\paragraph{Connecting all classes simultaneously.}
Apply \cite[Lemma~4.5]{CFS} to each $W_j$ with parameters
$(s,a,m)=(s,m,m)$. The expansion established above is at least
$(s+1)(m+a)$, as required.
It provides $s$ partitions of $W_j$ into nodes of size at least $m$.
For each partition make a multigraph on its nodes, with one edge for
each path of length at most three between distinct nodes whose interior
avoids $W_j$. In the disjoint union of the $\nu s$ multigraphs, declare
two edges in conflict if their paths share any vertex of $J$.

Fix $h$ conflicts. Let $Z$ be the union of the vertices on their at most
$2h$ paths, so $|Z|\le8h$. Deleting these edges and all their conflicts
leaves exactly the paths avoiding $Z$. Fix a partition of $W_j$ and
temporarily discard from $J-Z$ the vertices outside $W_j$ with no
neighbor in $W_j\setminus Z$. There are at most $2\nu |Z|$ of them,
by counting regular-subgraph edges into $W_j\cap Z$.

Label each surviving vertex of $W_j$ by the component of its node
in the remaining multigraph. Every other surviving vertex takes the
label of a surviving neighbor in $W_j$. This is well-defined by the
paths of length two. Adjacent surviving vertices have the same label
by the paths of length at most three. Thus at most
$1+(1+2\nu)|Z|/T_\star$ labels survive. A missing label requires at least
one whole node in $Z$, so there are at most $|Z|/m$ missing labels.
At $h=0$ this proves initial connectivity. Summed over all partitions,
the increase in components is at most
\[
       \nu s |Z|\left((1+2\nu)/T_\star+1/m\right)\le h.
\]
The conflict-free forest criterion \cite[Lemma~3.6]{CFS} now gives a
tree for every partition, with all representing paths vertex-disjoint.
Adjoin the interiors for class $j$ to $W_j$ to form $L_j$.
By \cite[Lemma~4.5]{CFS}, $J[L_j]$ is $(s/8)$-tough. It has order
at least three, so Corollary~\ref{lem:absorb} with no prescribed paths
makes it Hamiltonian. Each vertex is in its own class and in at most
one path interior, as required.
\end{proof}

\begin{lemma}[Short cycle through a set]\label{lem:short}
In a Hamiltonian graph $Q$, any $Y\subseteq V(Q)$ lies on a cycle
of length at most $|Y|+81K\alpha(Q)$.
\end{lemma}
\begin{proof}
Orient a shortest cycle through $Y$. If it contains more than
$81K\alpha(Q)$ vertices outside $Y$, take a five-vertex window
$(a_i,z_i,b_i,c_i,d_i)$ at each such vertex $z_i$. Each window
meets at most nine of the windows, counting itself. Greedily retain
more than $9K\alpha(Q)$ disjoint windows. Suppress every retained
$z_i$, marking the resulting edge $a_ib_i$ even if it is a real edge.

Apply Lemma~\ref{le:order} to the shortened cycle with rows
$(a_i,b_i,c_i,d_i)$ in any order. Use the graphs induced in $Q$ on
the first column, middle two columns and last column. They contain
the required middle edges and the sum of their independence numbers
is at most $3\alpha(Q)$. In the least selected row the marked edge
disappears. All new edges are genuine. Expand every surviving marked
edge through its own $z_i$, in whichever direction it now occurs.
The resulting simple cycle still contains $Y$ and is shorter,
a contradiction.
\end{proof}

\begin{lemma}[Small reserve]\label{lem:small}
Let $U\subseteq V(H)$ and $J=H-U$. Suppose $J$ is $T_\star$-tough,
$|V(J)|\ge T_\star+1$, and $|N_H(I)\cap V(J)|\ge T_\star|I|$
for every independent $I$ in $H$, with $T_\star$ as in
Lemma~\ref{lem:layers}. Then there is a set $M\subseteq V(J)$ of size
$O(\alpha(H)+|U|)$ such that $H[M]$ is $t_*$-tough of order at
least three and
\[
                |N_H(I)\cap M|\ge D_\star|I|
                \quad\text{for every independent }I\text{ in }H.
\]
\end{lemma}
\begin{proof}
Start with $R=\varnothing$. While an independent set $I$ in $J-R$
has fewer than $2D_\star|I|$ neighbors in $R$, add it to $R$ as
one batch. To bound $|R|$, retain each batch independently with
probability $p=1/(4D_\star)$. From each retained batch delete
every vertex adjacent to a later retained batch. The survivors
are independent. Charging each later batch for its earlier neighbors
bounds the expected number of deletions by $2D_\star p^2|R|$.
Thus
\[
   \alpha(H)\ge(p-2D_\star p^2)|R|=|R|/(8D_\star).
\]
We use randomness only for this size estimate.

Apply Lemma~\ref{lem:thin} with $X=R\cup U$, $Y=V(J)$ and
$b=2D_\star$, which is allowed since $T_\star\ge 2D_\star$.
For the resulting set $Y'$ put $\Omega=R\cup Y'$. Any independent
$I$ in $H$ splits between $R\cup U$ and $J-R$. The first part expands
by $2D_\star$ into $Y'$ and the second by $2D_\star$ into $R$. The larger part
therefore gives $|N_H(I)\cap\Omega|\ge D_\star|I|$.

\paragraph{Ensuring toughness.}
Take the sets $W_j,L_j$ of Lemma~\ref{lem:layers} in $J$.
Apply Lemma~\ref{lem:thin} with $X=\Omega$, $Y=W_j$ and
$b=D_\star$ to obtain $Y_j\subseteq W_j$ of size at most
$D_\star|\Omega|$.
By Lemma~\ref{lem:short}, $J[L_j]$ has a cycle $C_j$ through $Y_j$ with
at most $|Y_j|+81K\alpha(H)$ vertices. Set
$M=\Omega\cup\bigcup_j V(C_j)$. This gives the size and expansion
bounds. Applying expansion to any singleton shows $M$ is nonempty.
A singleton in $M$ then gives $|M|\ge D_\star+1$.

Fix $Z\subseteq M$. Since each vertex lies on at most two cycles,
some $C_j$ meets $Z$ in at most $2|Z|/\nu$ vertices. At most
$1+2|Z|/\nu$ components of $H[M]-Z$ meet $C_j$.
From each remaining component meeting $\Omega$, choose a vertex
in $\Omega$. These representatives are independent, and all their
$Y_j$-neighbors lie in $Z\cap V(C_j)$. Expansion into $Y_j$ bounds
their number by $2|Z|/(\nu D_\star)$. The other components avoid
$\Omega$, so their representatives have all their $\Omega$-neighbors
in $Z$. Expansion into $\Omega$ gives at most $|Z|/D_\star$ of these.
Consequently
\[
 c(H[M]-Z)\le 1+\left(\frac2\nu+\frac{2}{\nu D_\star}+\frac1{D_\star}\right)|Z|
              \le 1+\frac{|Z|}{2t_*}.
\]
If the left side is at least two, it is at most $|Z|/t_*$.
\end{proof}

\subsection{A Hamilton cycle close to a given forest}\label{sec:proxforest}

\begin{theorem}[Proximity]\label{th:prox}
Let $F$ be a spanning linear forest in a Hamiltonian graph $G$.
If $F$ has $p$ paths, counting singletons, then some Hamilton
cycle $C$ in $G$ satisfies
\[
 |E(F)\setminus E(C)|=O(\alpha(G)),\qquad
 |E(C)\setminus E(F)|=p+O(\alpha(G)).
\]
\end{theorem}
\begin{proof}
Write $a=\alpha(G)$. We set aside $O(a)$ vertices and preserve
every edge of $F$ with both ends outside this set. Since $F$ has
maximum degree two, this suffices.

\paragraph{Fixing the constants.}
We use Sections~\ref{sec:refine} and~\ref{sec:choose} only for
existence. Set $f=8$ independently of $q$ and take
$T=T_\star$ from Lemma~\ref{lem:layers}. This meets the demand in
Section~\ref{sec:secure} since $T_\star\ge2D_\star>8^{16}$ and
$T_\star\ge\max\{2d_*,t_*\}$. With $D,c$ as in that section, fix
$t_0\ge\mathcal T(2,4,T_\star)$ and $T_0\ge64(4t_0+2c)$.
All these constants are absolute.

\paragraph{The initial cut.}
Start with $S=\varnothing$. Move any piece of order at most $T_0$
into $S$. In a larger piece, if a cut $Z$ of size less than $T_0r$
leaves $r\ge2$ components, move $Z$ into $S$ and recurse on those
components. Otherwise keep the piece. The leaves of this recursion,
including the small pieces, are pairwise anticomplete, so there
are at most $a$ leaves. Since $r\le 2(r-1)$ at each split, the sum
of all $r$ is at most $2(a-1)$. Thus $|S|\le 3T_0a$, and every
component of $G-S$ is $T_0$-tough of order at least $T_0+1$.

\paragraph{The exterior and its contacts.}
Every Hamilton cycle crosses the cut of $S$ at most $2|S|$ times.
The initial component count and $\alpha(G[W])$ are both at most $a$,
so Lemma~\ref{lem:refine} gives a terminal exterior $W$ of size $O(a)$.
If $W=V(G)$, any Hamilton cycle suffices. Otherwise write $H_i$ for
the components of $G-W$.
Section~\ref{sec:secure} gives sets $U_i\subseteq V(H_i)$ with
$\sum_i |U_i|=O(a)$ by~\eqref{eq:U}, since there are at most $a$
components and at most $2|W|$ slots. The contacts assigned to a
label $i$ form a set $P_i\subseteq U_i$, with a distinct vertex
for each assigned slot. The cycle edges on $W$ and the assigned
contact edges, with each $H_i$ contracted to its label, give a
connected even multigraph in which every vertex of $W$ has degree
two.

\paragraph{The vertices set aside.}
Put $J_i=H_i-U_i$. The reserve in Lemma~\ref{lem:jointreserve}
lies in $J_i$, so $J_i$ is $T_\star$-tough and
$|N_{H_i}(I)\cap V(J_i)|\ge T_\star|I|$ for each independent
$I$ in $H_i$. Applying this to a singleton in $H_i$ and then
to one in $J_i$ gives $|V(J_i)|\ge T_\star+1$.
By Lemma~\ref{lem:small} we can choose $M_i\subseteq V(J_i)$
so that
\[
 \sum_i |M_i|=O\left(\sum_i\alpha(H_i)+\sum_i|U_i|\right)=O(a).
\]
Set aside $W$ and all $M_i$ and $P_i$. These sets total $O(a)$
vertices, since $P_i\subseteq U_i$. Every remaining forest edge
lies in some $F[B_i\setminus P_i]$, where $B_i=V(H_i)\setminus M_i$.

\paragraph{Marking the edges to preserve.}
Suppose first that $W\ne\varnothing$. Represent each $B_i$ and a
private dummy by a clique. In an Euler tour of the projection,
each exterior vertex occurs once. Replace each passage through a
label by its two distinct contacts. In one passage per label
insert the dummy followed by all the paths of $F[B_i\setminus P_i]$
in any order, including singleton paths. The cliques supply the
joining edges. This gives a simple spanning cycle in the
representation. Mark the edges of the inserted forest paths.

\paragraph{Lifting without losing marked edges.}
Lift one label at a time as in Section~\ref{sec:lift}, with one
change. When deleting its dummy and internal clique edges, keep
the marked edges. The remainder is still a path forest, since it
is a subgraph of a cycle with one vertex deleted. All free ends
lie in $B_i$. Join ends of distinct paths by edges of $H_i$ until
no further join is possible.

For any set of end incidences, choosing one per represented path
gives an independent set of size at least half the number of
incidences, including the case of a singleton with two incidences.
Expansion into $M_i$ by $D_\star\ge2d_*$ now gives Hall's condition
for disjoint lists of $d_*$ neighbors per incidence.
Corollary~\ref{lem:absorb} absorbs the paths into $M_i$ and
preserves all their edges. This includes the marked edges and
the formal clique edges and dummies of unprocessed labels.
Subsequent lifts preserve the edges already secured.

If $W=\varnothing$, there is only one label. Start with the paths
of $F[V(G)\setminus M_1]$ and use the same joining and absorption
argument, which also allows an empty family. In either case the
cycle loses only forest edges incident with the $O(a)$ vertices
set aside. The second bound follows from $|E(C)|-|E(F)|=p$.
\end{proof}

\paragraph{From proximity to an algorithm.}
Start with singletons and repeatedly join distinct paths at adjacent
ends. When no join remains, one end from each path forms an independent
set, so the resulting forest $F$ has $p\le a$ paths. We can construct
$F$ in polynomial time. By Theorem~\ref{th:prox}, if $G$ is Hamiltonian,
some Hamilton cycle uses only $O(a)$ edges outside $F$. The algorithm
needs only this conclusion. It need not construct the reserves used
to prove proximity.

\newpage
\paragraph{Tightness of Theorem~\ref{th:prox}.}
For every $k\ge4$ we construct a Hamiltonian graph $G$ with
$n=k^2$ and $a=k$, and a spanning linear forest $F$ with $p=k$
paths, such that
\[
 \min_C |E(F)\setminus E(C)|=a,\qquad
 \min_C |E(C)\setminus E(F)|=p+a,
\]
where both minima range over Hamilton cycles in $G$.

Take $k$ disjoint cliques $Q_1,\ldots,Q_k$ of order $k$.
In each $Q_i$ designate distinct vertices $x_i,y_i$ as ports.
The only edges between cliques are $y_i x_{i+1}$, with indices
taken modulo $k$. One nonport vertex per clique gives an
independent set of size $k$, and the clique partition gives the
matching upper bound.

In each $Q_i$ choose a spanning path $P_i$ with nonport endpoints
$u_i,v_i$ on which $x_i,y_i$ occur consecutively. Let
$F=\bigcup_i P_i$. Every Hamilton cycle must use both edges of
the cut of $Q_i$, so it traverses $Q_i$ along a spanning
$x_i$--$y_i$ path. Such a path omits $x_iy_i$, forcing at least
one omission per clique.

To attain equality, delete $x_iy_i$ from each $P_i$ and join
$u_i$ to $v_i$. This gives a spanning $x_i$--$y_i$ path in each
clique. Adding the $k$ interclique edges produces a Hamilton cycle
omitting exactly $k$ forest edges. The second equality follows
from $|E(C)|-|E(F)|=p$. The greedy procedure above can produce
$F$ by building each $P_i$ in order. Its final endpoints have no
neighbors in other cliques, so no further join is possible.

\subsection{Counting cycles by their changes to the forest}\label{sec:cycle}

\paragraph{Counting primitive.}
We use the following consequence of \cite[Corollary~40]{Gas}.
For $V$ Boolean variables and ring-valued factors whose scopes have
total size $O(V)$ and maximum size at most $V^{1-\delta}$ for a
fixed $\delta>0$, the sum of the products of the factors over
all assignments costs $2^{O(V/\sqrt{\log V})}$ ring operations.
We use the rings $\mathbb Z/2^b\mathbb Z$ with $b$ polynomial in the
input size. Local tables can be constructed explicitly within the
bounds below. Padding uses bits fixed to zero by unary factors.

\begin{lemma}[Compressed cycle test]\label{lem:cycle}
Fix constants $c_1,c_2$. On graphs of order $N\le q(\log q)^{c_1}$
with independence number at most $c_2q$, Hamiltonian Cycle can be
decided deterministically in time $2^{O(R(q)\LL(q))}q^{O(1)}$.
\end{lemma}
\begin{proof}
Handle $N<3$ directly. Construct the greedy forest $F$ and replace
each edge of the graph by its two directed arcs. Charge one for
each arc outside $F$ and zero for every forest arc.
Since $F$ has at most $c_2q$ paths, Theorem~\ref{th:prox} lets
us restrict attention to directed Hamilton cycles of cost at most
$Cq$ for a sufficiently large constant $C$ depending on $c_2$.
We first reduce the number of candidate arcs, then count these
cycles by encoding only the arcs outside $F$ and a few boundary
choices.

\paragraph{Reducing the number of arcs.}
Use the proof of \cite[Lemma~5.1 and the weighted remark]{KKN}
with
\[
  h_q=\lceil\log(q+4)\rceil,\qquad
  l=\lceil q/h_q^2\rceil,\qquad
  d=\lceil36N^2/l^2\rceil .
\]
If $N<2l$, enumerating all permutations costs $2^{O(q/\log q)}$.
Otherwise $d\ge4(eN/l)^2$, so the count in their Claim~5.3 for linkages with at most $l$
arcs is less than $d^l$ by the same binomial estimate.
The downward closure in Claim~5.2 is independent of $l$, and
membership for those small sets takes $N^{O(l)}$ time. Their
Lemma~3.1 therefore lists fewer than $d^l$ containers of size
below $2ld$. Adding one arc in all possible ways retains a minimum
cost tour in some resulting graph if a tour exists. The lexicographic
tie breaking in the weighted argument preserves the primary cost.
The total cost so far is $N^{O(l)}=2^{O(q/\log q)}$ up to polynomial
factors. Restore both arcs of every forest edge in each graph.
Each graph is still a subgraph of the input and has at most
$m=O(N^2/l)=q(\log q)^{O(1)}$ nonforest arcs.

\paragraph{The signed sum.}
In each resulting graph, count directed cycle covers of cost at
most $Cq$. Color each cycle zero or one, requiring the cycle
through a fixed root to have color zero. Let $\pi_1$ be the
permutation on the vertices of color one. Assign the colored
cover weight
\[
 (-1)^{|\operatorname{dom}\pi_1|}\sgn(\pi_1)
   =(-1)^{\#\{\text{cycles of color one}\}} .
\]
For any disconnected cover, flipping the color of a fixed cycle
away from the root pairs terms of opposite sign. Each Hamilton
cycle contributes one. We may discard any color-independent
class of disconnected covers, in particular covers using both
orientations of a forest edge. The sum lies in $[0,N!]$, so
reduction modulo $2^b>N!$ detects positivity exactly.
We implement the sign using~\cite[Section~7.4]{HM}.

\paragraph{Encoding the choices.}
Order vertices consecutively along the paths of $F$, then split
this order into $z=\lceil q^{1/3}\rceil$ nearly equal groups, allowing
empty groups. At most $z-1$ forest edges cross boundaries. For each such
edge guess its absence or its orientation and color. For each ordered
group pair $(i,j)$ guess the number $t_{ij}$ of selected nonforest
arcs and the number $b_{ij}$ of \emph{all} selected color-one arcs,
including forest arcs. Require $\sum t_{ij}=t\le Cq$ and row and
column sums of both arrays bounded by the corresponding group orders.
These guesses cost $2^{O(q^{2/3}\log q)}$.

For the $m_{ij}$ available nonforest arcs of a pair, encode a
$t_{ij}$-subset of the $2m_{ij}$ colored possibilities by its
lexicographic rank. Reject infeasible counts, unused binary codes
and repeated arcs. Ranks can be decoded by successive binomial
counts in polynomial time. By the product bound for binomial
coefficients the total bit count is at most
\[
       z^2+\sum_{i,j}\log\binom{2m_{ij}}{t_{ij}}
       \le z^2+\log\binom{2m}{t}=O(q\LL(q)).
\]
Here and below a subset of size zero has a single code. The final
estimate uses $\binom{u}{v}\le(eu/v)^v$ when $v>0$.
Indeed, $t\log(2em/t)=t\log(2em/q)+t\log(q/t)$,
whose first term is at most $O(q\LL(q))$ and whose second is
at most $O(q)$ for $0<t\le Cq$.

\paragraph{Recovering the implicit arcs.}
A factor for group $i$ reads all rank blocks incident with it.
Consider a maximal segment $x_1,\ldots,x_p$ of a forest path in
this group. At $x_j$, let $o_j,h_j$ count the known outgoing and
incoming arcs, namely the chosen nonforest and boundary arcs.
For the internal edge $x_jx_{j+1}$, let $u_j,v_j$ indicate its
forward and reverse orientations. The degree conditions force
\[
 u_0=v_0=0,\qquad
 u_j=1-o_j-v_{j-1},\qquad v_j=1-h_j-u_{j-1}\quad(1\le j\le p).
\]
Reject nonbinary values or $u_j=v_j=1$ and require $u_p=v_p=0$.
The chosen internal arcs form directed paths, possibly singletons,
because a forest with no edge used in both directions contains no
directed cycle. Each path meets a known colored arc by the degree
conditions. Propagate its color along the path and check agreement,
the root color and all counts $b_{ij}$ with source group $i$.
Thus each admissible colored cover has exactly one encoding across
the guesses for this graph.

\paragraph{Signs and complexity.}
For pairs of color-one arcs count inversions in the vertex order.
Pairs with the same source group are counted there. Pairs with
different source groups and a common target group are counted at the
target. All other inversions contribute the global parity of
$\sum_{i<i',\,j>j'} b_{ij}b_{i'j'}$. The remaining sign for the
number of color-one vertices factors by group. Multiply the local
signs into the validity factors and apply the global sign once.

Each rank bit occurs in at most two group factors. The row and
column bounds allow each factor to read
$O(q^{2/3}(\log q)^{O(1)})$ bits, including $O(\log q)$ bits per
selected arc and the rounding terms. Pad to $V=\Theta(q\LL(q))$
bits and apply the counting primitive with $\delta=1/4$.

\paragraph{When to test the residue.}
For each graph, sum over \emph{all} guesses before testing for
zero. Flipping a cycle can change boundary colors and the counts
$b_{ij}$, so cancellation can occur across guesses. For instance,
two triangles joined by a bridge have no Hamilton cycle. A cover
with both triangles colored zero contributes positively, but
coloring the nonroot triangle one cancels it.
Accept if any graph from the sparsification has nonzero total.
The bounds above give the claimed time.
\end{proof}

\section{Independent-set selection and the logarithmic gap}\label{app:selection}

\subsection{Counting assignments to binary constraints}

After grouping the vertices, an independent $q$-set can be specified
by $q$ choices from domains of polylogarithmic size. The difficulty
is that testing every pair directly reads each choice many times.
We adapt the parity checks of~\cite[Appendix~D]{Cla} to keep the
total size of the factor scopes linear in the number of bits,
as required by the counting primitive in Appendix~\ref{app:proximity}.

\begin{lemma}[Binary constraints]\label{lem:binary}
Consider $O(q)$ variables, each with at most $(\log q)^{O(1)}$
possible values, and explicit unary and binary constraints of
total input length $L$. One can count the satisfying assignments
deterministically in time $2^{O(R(q)\LL(q)^2)}(L+q)^{O(1)}$.
\end{lemma}
\begin{proof}
Replace each constraint $R(x,x)$ by the unary restriction
$x\in\{u:(u,u)\in R\}$. Enforce all unary restrictions and return
zero if any domain becomes empty. Intersect the remaining
constraints on each pair of distinct variables, using a common
order for the two arguments.

Form a conflict graph on the remaining variable--value pairs.
Two vertices conflict if they give different values to the same
variable or together violate a binary constraint. The graph has
order $P\le q(\log q)^c$ for some fixed nonnegative integer $c$
and all sufficiently large $q$. Put
$h_q=\lceil\log(q+4)\rceil$ and $\Delta=h_q^{c+3}$.

While a vertex has degree above $\Delta$, branch on excluding its
value or fixing it and removing its closed neighborhood. Reject
any branch with an empty domain for an unfixed variable. With a
fixed branching rule each solution follows exactly one branch.
There are at most $P$ steps and at most $P/\Delta$ inclusions
on any branch. Padding the decision strings by exclusions gives
at most $\sum_{j\le P/\Delta}\binom Pj=2^{O(q/\log q)}$ leaves.
Indeed distinct leaves have incomparable decision strings.

At a leaf there are $m\le P\Delta=q(\log q)^{O(1)}$ remaining
forbidden pairs between distinct variables. An assignment $\xi$
chooses one value per remaining variable. Write $U(\xi)$ for its
set of violated pairs and $A$ for the product of the remaining
domain sizes. Thus $\log A=O(q\LL(q))$.

\paragraph{Removing assignments with many violations.}
Set $v=2^{\lceil\log q\rceil}$ and choose the smallest positive integer
$B$ such that
\[
             2^B>A\max\left\{1,\binom m{v+1}\right\}.
\]
We have $B=O(q\LL(q))$. To eliminate assignments with more than $v$
violations, test whether $|U(\xi)\cap\Gamma|$ is even for selected
subsets $\Gamma$ of the forbidden pairs. For a list $\mathcal D$
of such checks, measure the remaining violations by
\[
     X(\mathcal D)=\sum_{\xi\ {\rm passing}\ \mathcal D}
                              \binom{|U(\xi)|}{v+1}.
\]
This integer vanishes exactly when every passing assignment has at
most $v$ violations. If $m\le v$, no checks are needed. Otherwise,
\cite[Lemma~13]{Cla} gives a polynomially enumerable family of
subsets of size at most $16m/v$ such that every set of more than
$v$ pairs meets at least a quarter of these subsets in odd cardinality.
The construction uses only indices, so it applies to pairs in place
of clauses. By averaging, some check reduces $X$ to at most $3X/4$.
Try all checks and keep a minimizer. Since initially $X<2^B$ and
$2^B(3/4)^{3B}<1$, at most $3B$ rounds suffice. Every satisfying
assignment passes every check.

\paragraph{Two sums with the same encoding.}
We explain how to compute each trial value of $X$ and the final
answer. Work modulo $2^B$. For a check with $k$ violated pairs,
the exact parity indicator expands as
\[
 \ind_{\{k\ {\rm even}\}}=\sum_{i=0}^k w_i\binom ki,\qquad
       w_0=1,\qquad w_i=(-1)^i2^{i-1}\quad(i\ge1).
\]
This follows from $(1+(-1)^k)/2$ over the integers before reduction.
Interpret each binomial coefficient as choosing a subset of violated
pairs to mark in that check. For $r$ checks, a product involving
$h$ marks is divisible by $2^{\max(0,h-r)}$. Hence retaining at most
$B+r$ marks in these checks suffices, including during the trials.

Use one extra copy of the full list of pairs. For $X$ mark exactly
$v+1$ violated pairs in this copy with weight one. For the final
answer, allow $j\le v$ marks there with weight $(-1)^j$. For
passing assignments this contributes
$\sum_{j\le v}(-1)^j\binom{|U(\xi)|}j=\ind_{\{U(\xi)=\varnothing\}}$.
The same truncation is valid because multiplication by any extra
integer weight preserves divisibility. The desired integers $X$ and
the final count both lie in $[0,2^B)$, so their residues are exact.

\paragraph{Keeping the factors small.}
Count each occurrence separately, including repetitions of a pair in
different checks and the extra copy. There are
$M\le m+r\cdot16m/v=q(\log q)^{O(1)}$ occurrences and at most
$H=B+r+v+1=O(q\LL(q))$ marks.
Split any variable with many occurrences into copies, each handling
at most $\lceil q^{1/10}\rceil$ occurrences. Require equality along
a chain of copies by separate binary factors. This adds at most
$2M/\lceil q^{1/10}\rceil=o(q)$ variables and gives exactly one
extension of each original assignment. These equalities are enforced
directly, outside the parity checks.

Divide the variables, including copies, into $z=\lceil q^{1/5}\rceil$
balanced groups and the ordinary checks into $z$ balanced groups.
Give the extra list a separate index. Order the endpoints of each
pair consistently. Group occurrences into blocks indexed by the
first variable group, second variable group and check group. Guess
the number of marks in each block. There are $O(z^3)$ blocks,
so this costs $2^{O(q^{3/5}\log q)}$. Enforce the two total mark
bounds and the exact extra count when required. The extra weight
is determined by these guesses alone.

A block of $m_u$ occurrences with $h_u$ marks uses
$\lceil\log\binom{m_u}{h_u}\rceil$ bits for the subset rank.
If $h=\sum h_u\le H$, the total rank length is at most
\[
      O(z^3)+\log\binom{M}{h}
      =O(q\LL(q)^2).
\]
For $M\le2H$ use $\binom Mh\le2^M$. Otherwise use
$\log\binom MH\le H\log(eM/H)$ and $H\ge q$.
Variable addresses add only $O(q\LL(q))$ bits.

A variable-group factor validates its addresses and incident ranks
and verifies that every marked pair has the specified value at each
endpoint it owns. A check-group factor computes $w_i$ separately for
each check from the marks in its blocks and multiplies those weights.
Invalid codes receive zero weight. The extra list requires no factor
reading all its marks. The variable groups verify those endpoints
as usual, and its global sign or size is fixed by the profile.
Every rank bit is read by at most three factors. Each address bit
is read by its group and at most two equality factors. The largest
variable group handles $O(q^{9/10})$ occurrences and each check
group handles $O(q^{4/5}(\log q)^{O(1)})$. A rank needs at most as
many bits as the number of occurrences in its block. Thus every
scope has size $O(q^{9/10}(\log q)^{O(1)})$.

Pad to $V=\Theta(q\LL(q)^2)$ bits and use the counting primitive
with $\delta=1/20$. For fixed assignments every choice of marked
occurrences contributes exactly its prescribed weight. Summing over
profiles therefore evaluates the required residue. The polynomial
number of trial checks, branching cost and profile enumeration fit
the claimed time. Sum the exact leaf counts as ordinary integers.
\end{proof}

\begin{corollary}[Independent-set search]\label{cor:select}
On a graph of order at most $q(\log q)^{O(1)}$, one can find an
independent $q$-set or certify its absence deterministically in
$2^{O(R(q)\LL(q)^2)}q^{O(1)}$ time.
\end{corollary}
\begin{proof}
Partition the ordered vertex set into $\lceil q/f\rceil$ consecutive
blocks of nearly equal size, with $f$ as in Section~\ref{sec:scale}.
Guess how many vertices are selected from each block. The counts
sum to $q$, giving at most $2^{O((q/f)\log f)}$ profiles by stars
and bars. For each profile, allocate as many variables to each block
as its count. Each variable takes values in its block, whose size
is $(\log q)^{O(1)}$. Require strictly increasing values within a
block and forbid all adjacent pairs of chosen vertices. These binary
constraints give one assignment for each independent set with the
specified profile. Apply Lemma~\ref{lem:binary}. If a count is
positive, fix variables one at a time, retaining a positive count.
The number of extra calls is polynomial.
\end{proof}

\subsection{Two sufficient subroutines for the open problem}

An independent-set search serves two purposes. A large set justifies
raising the threshold, while an upper bound justifies continuing.
The two thresholds need not coincide.

\begin{theorem}[Two sufficient subroutines]\label{th:tasks}
Fix an integer $C>1$. Suppose both tasks below admit deterministic
algorithms in time $2^{O(R(k))}k^{O(1)}$ on graphs $J$ of order at
most $k(\log k)^{O(1)}$, for all fixed constants implicit in the
order and independence bounds.
\begin{enumerate}
\item Report $\alpha(J)\ge k$ or $\alpha(J)<Ck$. Either correct
answer is allowed when $k\le\alpha(J)<Ck$.
\item Decide Hamiltonian Cycle under the promise $\alpha(J)=O(k)$.
\end{enumerate}
Then Hamiltonian Cycle and Hamiltonian Path on arbitrary graphs
admit deterministic algorithms in time $2^{O(R(a))}\poly$ without
a supplied bound on $a$. The same worst-case time bound holds
with bounded error if both subroutines have bounded error and a
large answer in task~1 supplies a verifiable independent $k$-set.
\end{theorem}
\begin{proof}
Run the deterministic algorithm with outer threshold $k$ and
internal threshold $q=Ck$. Start at a sufficiently large constant
$k_0$ and handle smaller orders directly. Replace each call to
Corollary~\ref{cor:select} by task~1. A large answer justifies a
restart at $k+1$, even without a witness in the deterministic case.
A small answer rules out an independent $q$-set in the tested graph.

\paragraph{Why a small answer suffices.}
In the large-component case of Lemma~\ref{lem:gap}, a final pool
containing an independent $q$-set forces a large answer. In
Lemma~\ref{lem:local}, we need only the upper bound on
$\alpha(G[S\cup P\cup Y])$. In Section~\ref{sec:recover}, the
test on $G[P]$ supplies the bound needed for task~2, including
its prefix queries. All three tests use induced subgraphs of the
current decision input of order at most $O(qf^{389})=k(\log k)^{O(1)}$.
Keep the other certificate tests, including those during verification,
and restart on any verified independent $q$-set.

By Section~\ref{sec:time} and Lemma~\ref{lem:tape}, each call
either decides correctly or establishes that its input has
independence number at least $k$. Each decision input has
independence number at most $a+1$, so no restart is possible for
$k\ge a+2$. Since $R(Ck)=O(R(k))$, the remaining enumerations
fit the claimed bound.

\paragraph{Bounded error and worst-case time.}
Even an erroneous run must respect the time bound. Verify each
restart, including a greedy one, in the actual decision input.
This prevents $k$ from exceeding $\max\{k_0,a+2\}$. Cap the number
of calls at each $k$ by a bound $B_k=2^{O(R(k))}\poly$ on the
prescribed loops. Enforce the time limit for task~2 even if an
earlier error invalidated its promise. Treat a timeout as a
negative decision.

Use $O(\log B_k+\log(n+3))$ independent repetitions per call
to reduce its error to at most $1/(10(n+3)B_k)$. Take a majority
for task~2. For task~1 restart upon finding a verified independent
$k$-set and otherwise take the small answer. If a small answer
would be false, every successful repetition must supply such a set.

Conditional on no earlier error, all promises hold. Until a restart
only the small answer continues, and the cycle decision is unique.
Thus the continuing answers follow the ideal sequence of
Lemma~\ref{lem:tape}. A union bound on the first error over at most
$n+2$ thresholds gives total error below $1/3$.
\end{proof}

\subsection{A conditional obstruction to exact selection}

The latitude in task~1 matters even when the independence number
has only two possible values.

\begin{theorem}[Exact independent-set selection]\label{th:select}
Assume the length hypothesis at $C=1/2$ from Section~\ref{sec:lower}.
For every fixed $\gamma>0$, no bounded-error algorithm decides
whether a graph contains an independent $k$-set in time
$2^{o(R(k)\LL(k))}k^{O(1)}$, even under all three promises below.
\begin{itemize}
\item The graph is supplied with a partition into $k$ cliques, each
of size at most $(\log k)^\gamma$.
\item Its maximum degree is at most $(\log k)^\gamma$.
\item An independent set of size $k-1$ is supplied. Thus
$\alpha\in\{k-1,k\}$.
\end{itemize}
\end{theorem}
\begin{proof}
Convert a CNF formula of length $L$ to $O(L)$ clauses of width at
most three by the usual chain of fresh variables for each long
clause. Empty clauses can be answered directly. Add $L$ harmless
clauses $w_i\vee\neg w_i$ on fresh variables to ensure linear size.
Adjoin a new positive literal $z$ to every clause, and add the
single clause $\neg z$ separately. This preserves satisfiability,
and setting $z$ true satisfies every clause except that last one.

Replace each variable with a separate copy at each occurrence.
Tie the copies of each repeated variable into a directed cycle of
implications, with the last implying the first. Consistent values
satisfy every implication, and any nonconstant cyclic bit string
has a transition from one to zero, which violates an implication.
Each copy occurs at most three times. The formula has $\Theta(L)$
clauses of width at most four. The distinguished negative unit
clause on its copy of $z$ remains separate.

For a small constant $c>0$ let $s=\lfloor c\log\log L\rfloor$.
Divide the other clauses into blocks of $s$ clauses, with a possibly
smaller last block. Use the distinguished unit clause as one more
block. The number of blocks is $k=\Theta(L/\log\log L)$. Make one
clique per block, with one vertex per assignment satisfying its
clauses on the variables occurring there. Between blocks join
inconsistent assignments. Each block has at most $2^{4s}$ vertices
and touches at most $8s$ other blocks through its variables.
Choosing $4c<\gamma$ ensures $(8s+1)2^{4s}\le(\log k)^\gamma$
for sufficiently large $L$. All blocks and edges can be listed in
polynomial time.

A consistent assignment with all copies of $z$ true supplies one
independent vertex from every block except the distinguished one.
An independent $k$-set must choose one vertex from every block,
and pairwise consistency gives a satisfying assignment to the whole
formula. The converse follows by restriction. Since
\[
                 R(k)\LL(k)=\Theta(L/\sqrt{\log L}),
\]
the asserted algorithm would contradict the hypothesis.
\end{proof}

Theorem~\ref{th:select} concerns a general exact selection subroutine.
It gives no stronger lower bound for Hamiltonicity. In particular,
it leaves open the use of task~1 or of additional properties of
the pools produced by Section~\ref{sec:trial}.

\paragraph{Tightness on the encoded instances.}
Suppose the compatibility information is supplied as in this
construction. For each copy used in different blocks, impose
equality of the corresponding Boolean values along a chain through
those blocks. Give each link one bit and each block a factor
counting its states consistent with its incident bits. There are
$O(k\LL(k))$ bits, each read twice, and each factor has arity
$O(\LL(k))$. Summing the product counts the consistent choices.
Use a power of two greater than the product of the block sizes
as the modulus. By \cite[Corollary~40]{Gas}, padding with forced
bits if needed, the time is $2^{O(R(k)\LL(k))}k^{O(1)}$.
Thus one $\LL(k)$ factor is conditionally necessary and sufficient
for this restricted exact test with the encoding supplied.

\section{Signed factorizations for the compressed cycle test}\label{app:signed}

Lemma~\ref{lem:cycle} uses $O(q\LL(q))$ bits to encode the changes
to a forest. Low rank, a suitable edge partition or a signed
linear network can reduce this to $O(q)$ bits. The main theorems
require none of these conditions.

Let $G$ have order $3\le N\le q(\log(2+q))^{O(1)}$ and a spanning
path forest $F$. Give each edge both orientations. A \emph{change}
is an arc outside $F$. The \emph{bounded-change problem} asks for
a directed Hamilton cycle using at most $T$ changes, where
$0\le T\le Cq$ for fixed $C$. We count cycles up to rotation,
distinguishing orientations.

Appendix~\ref{app:proximity} gives $F,T$ when $\alpha(G)=O(q)$.
Once $F,T$ are fixed, we need no independence bound. For $N=O(q)$
we may take $F$ empty and $T=N$.

\subsection{Low rank between groups of vertices}\label{sec:rank}

A low-rank block lets us sum over many possible crossing arcs
by recording their factor indices.

\begin{corollary}[Low total rank]\label{cor:rank}
Suppose $N\le q(\log q)^{O(1)}$ and $\alpha(G)\le c_2q$.
Let $F$ be a supplied spanning forest of $O(q)$ paths. Suppose the
order along $F$ is split into $O(q^{1/3})$ consecutive groups
of size at most $q^{2/3}(\log q)^{O(1)}$. For $i\ne j$, let
$A_{ij}$ be the adjacency block from group $i$ to group $j$ with
forest entries set to zero. If the supplied grouping satisfies
\[
                  \rho=\sum_{i\ne j}\operatorname{rank}_{\mathbb Q} A_{ij}=O(q),
\]
then Hamiltonian Cycle can be decided deterministically in
$2^{O(R(q))}q^{O(1)}$ time. In particular this attains the target
when $q=\Theta(\alpha(G))$ and such a forest and grouping are supplied.
\end{corollary}
\begin{proof}
By Theorem~\ref{th:prox}, it suffices to search for cycles with at
most $Cq$ changes. Apply the signed sum of Lemma~\ref{lem:cycle}
directly, without sparsification. Guess the states of the boundary
forest edges, the number of changes of each color for every ordered
group pair (including diagonal pairs), and the number of internal
color-one forest arcs per group. Check all counts and impose the
same total and group bounds as before. The guesses use
$O(q^{2/3}\log q)$ bits.

\paragraph{Expanding each crossing arc.}
By rational rank factorization and clearing denominators, choose
a common positive integer $D'$ and integer matrices such that
$D'A_{ij}=B_{ij}C_{ij}$, with inner dimension $\rho_{ij}=
\operatorname{rank} A_{ij}$. A nonsingular minor of maximum order
in each block gives a rational factorization by expressing the other
columns in a column basis. The product of the absolute determinants
of these minors suffices for $D'$, with polynomial bit length.
Use a factor $D'$ also on every actual forest or intragroup arc,
so an actual tour contributes $(D')^N$.

For every ordered pair $(u,v)$ in a crossing block, expand
$D'A_{ij}(u,v)$ as $\sum_k B_{ij}(u,k)C_{ij}(k,v)$. Include the
zero entries. In particular, missing edges and forest positions
contribute zero only after summing their terms. We call $k$ the
index of the crossing. Once the index at each endpoint is fixed,
pairing tails and heads of the same index and color leaves the
product of local weights unchanged.

\paragraph{Pairing endpoints.}
For color zero, $\nu$ uses of one index give $\nu!$ bijections of
equal weight and equal sign. Charge the factorial once at the source.
For color one, two or more uses of an index cancel by interchanging
the heads assigned to the first two tails. This reverses the sign of
the color-one permutation and preserves all endpoint conditions.
Here the prohibition on doubling a forest edge applies only to the
explicit forest choices. No further test of crossing two-cycles is
made. Consequently a block requires just a vector of multiplicities
for color zero and a subset of distinct indices for color one.
Both groups check their local endpoints against this record.

\paragraph{Computing the sign.}
Each surviving color-one index now identifies a single crossing
in its block. Give each boundary forest arc a separate identity.
Compute the sign of the color-one permutation in three steps.
First send tails to arcs ordered by source group and then target
group. Next reorder the arcs by target group and then source group,
preserving the order within each block. Finally send arcs to heads.
The first and last signs are local to source and target groups,
respectively. The middle sign depends only on block counts, as
in Lemma~\ref{lem:cycle}. Both ends use the same within-block
order, which for a diagonal block can be chosen locally. The
vertex-count sign is local as well.

\paragraph{Bit count.}
Let $t_0,t_1$ be the total numbers of nonforest crossings of the
two colors. With the guessed counts fixed, the product of the numbers
of possible records is at most
\[
              \binom{\rho+t_0}{t_0}\binom{\rho}{t_1}.
\]
Indeed a vector of multiplicities is a weak composition and the
subsets combine into one subset of all block indices. This requires
$O(q)$ bits including rounding. Each record bit is read at the two
incident groups. A group of size $b$ reads $O(b\log(2+q)+q^{1/3})$
bits, by encoding at most $2b$ endpoint choices with polynomially
many indices each, plus one rounding bit per record.

Given its incident records a group sums over all local assignments
of endpoints, internal arcs and colors consistent with the degrees,
counts and root. Direct enumeration costs at most
$2^{O(b\log(2+q))}$ per evaluation, since each vertex has only
polynomially many choices for each incidence. Internal forest
edges with both orientations are excluded. All products of local
sums expand into exactly the contributions counted above.
Pad to $\Theta(q)$ bits and use the counting primitive modulo
a power of two greater than $(D')^N N!$. Its bit length is polynomial.
Summing all guesses gives $(D')^N$ times the number of admissible
directed Hamilton cycles. The group bounds allow $\delta=1/4$
in the counting primitive and put table construction within the
same time bound.
\end{proof}

For Hamiltonian Path add a universal vertex as its own group
and a singleton of the forest. This adds at most two to the rank
sum per old group.

\subsection{A partition of the edges outside the forest}\label{sec:clusters}

We now group the edges outside the forest. The cost at a vertex
depends on how many groups can supply its two arcs. The parameter
$k$ need not bound the independence number.

\begin{theorem}[A partition of the nonforest edges]\label{th:clusters}
Let $G$ have order $N\le k(\log k)^{O(1)}$. Suppose we are given
a spanning path forest $F$, possibly all singletons, and vertex
sets $D_1,\ldots,D_m$, with each edge outside $F$ assigned to one
set containing both endpoints. For a fixed $0<\delta<1$, assume
\[
       |D_j|\le k^{1-\delta},\qquad
       \sum_{v}\log(1+d_v)=O(k), \qquad
       d_v=|\{j:v\in D_j\}|.
\]
Unused memberships can be discarded. Then Hamiltonian Cycle and
Hamiltonian Path admit deterministic decision and witness algorithms
in time $2^{O(R(k))}k^{O(1)}$ on these inputs. For $k=\Theta(\alpha(G))$
this attains the exponent in Section~\ref{sec:open}.
\end{theorem}
\begin{proof}
Handle orders below three directly. For Hamiltonian Cycle, give
each edge both orientations and assign both arcs of a nonforest
edge to its given set. Call these sets \emph{clusters}. We first
limit the total cluster size, then encode each selected incidence
so that only its cluster and vertex group need to read it.

\paragraph{Controlling the total number of incidences.}
First reduce to $k(\log k)^{O(1)}$ available arcs per graph.
If this already holds, skip the reduction. Otherwise use the
container argument in Lemma~\ref{lem:cycle}, with $q=k$ and
the same integers $l,d$. When $N<2l$ use direct permutation
enumeration. For $2l\le N$ the argument takes
$N^{O(l)}=2^{O(k/\log k)}$ time up to polynomial factors and
produces graphs with $O(N^2/l)$ arcs. Restore both orientations
of every forest edge in each graph. Some output has a Hamilton
cycle if the input does, and the converse holds since all outputs
remain subgraphs. Restrict each cluster to endpoints of surviving
assigned arcs. Total membership falls to
$O(N^2/l+N)=k(\log k)^{O(1)}$, and the logarithmic sum cannot
increase.

Fix $\theta=\min\{\delta/2,1/5\}$. Bundle whole clusters greedily
into unions of total constituent size at most $2k^{1-\theta}$,
starting a new bundle when the bound would be exceeded. Each
completed bundle except possibly the last has total constituent
size at least $k^{1-\theta}$ for large $k$. Hence the number of
bundles is $k^\theta(\log k)^{O(1)}$ at most. Use the bundles
as the new clusters. At each vertex the number $d_v$ of current
memberships has only decreased.

\paragraph{Two kinds of local factors.}
Order the vertices along $F$ and divide this order into
$\lceil k^\theta\rceil$ consecutive groups of nearly equal size.
At most $\lceil k^\theta\rceil-1$ forest edges cross boundaries.
Guess their states, each absent or present with an orientation
and color zero or one. Exclude the use of both orientations of
any one forest edge. That exclusion removes only entire families
of disconnected covers.

For each vertex record the cluster and color of its incoming
change, if any, and likewise for its outgoing change. A vertex
group checks that each vertex has at most one record in each
direction. These records and the boundary arcs force all internal
forest arcs. Along a path segment let $o_i,h_i$ count the outgoing
and incoming arcs already specified at its $i$th vertex. The
forward and backward indicators for the next edge are
\[
 u_i=1-o_i-v_{i-1},\qquad v_i=1-h_i-u_{i-1},
 \qquad u_0=v_0=0 .
\]
Require binary values, forbid simultaneous ones, and require
both final values to vanish. Every resulting internal path
has an incident explicitly colored arc. Propagate its color and
check agreement, including at singletons. Fix one root at color
zero.

A cluster factor reads the selected tail and head records for
that cluster. For each color it sums over bijections from those
tails to those heads using its assigned arcs. Return zero for
inconsistent records. All local choices can be listed in time
$2^{O(b\log(2+k))}$ for a cluster of size $b$. Together the
vertex and cluster conditions describe all admissible colored
cycle covers. The forest arcs internal to each vertex group
will be treated as one further cluster for signs only. Use a
separate one-arc cluster for each occupied boundary edge.

\paragraph{Signs.}
As in Lemma~\ref{lem:cycle}, the weight of a cover is $(-1)^{n_1}$
times the sign of the permutation on the $n_1$ vertices of color
one. This equals $(-1)$ to the number of color-one cycles, so
every cover with a nonroot cycle cancels after all colorings
are summed. The sign can be computed without naming the chosen
nonforest arcs globally.

Order all clusters. On the color-one vertices first reorder tails
by cluster, retaining vertex order within each cluster. Next apply
the local tail-to-head bijections in these orders. Finally restore
vertex order on the heads. These three permutation signs multiply
to the required sign. For either reordering, inversions between
vertices of one vertex group are counted at its factor. If
$c_{ij}$ counts its incidences of the relevant kind in group $i$
and cluster $j$, inversions between different groups number
$\sum_{i<i',\,j>j'}c_{ij}c_{i'j'}$. Guess those counts for both
kinds and check them at the vertex groups. The inverse reordering
has the same sign. The middle signs are local to the clusters,
with internal forest signs evaluated by their vertex groups.
The factor $(-1)^{n_1}$ is local by vertex group as well.
This decomposition uses the same sign principle as
\cite[Section~7.4]{HM}.

\paragraph{Encoding the records.}
A separate bit for every membership could exceed the budget.
Partition the vertices with $d_v\ge1$ into classes
$2^j\le d_v<2^{j+1}$, with $n_j$ vertices in class $j$.
Group the possible colored incidences into cells by vertex group,
cluster, degree class and direction. Guess the selected counts
separately by color and encode the subsets in each cell by binary
ranks. Invalid ranks have weight zero. In each class require at
most $n_j$ selected tails and at most $n_j$ selected heads overall.
There are at most $2^{j+2}n_j$ possible colored tails in this class.
Thus for $s\le n_j$ selected tails the sum of the unrounded rank
lengths is bounded by
\[
       \log\binom{2^{j+2}n_j}{s}=O((j+1)n_j)
\]
by the product bound for binomial coefficients. The same estimate
holds for heads. Summing gives $O(\sum_v\log(1+d_v))=O(k)$ bits.
All count guesses and rounding overhead together cost at most
$k^{2\theta}(\log k)^{O(1)}=o(R(k))$ bits, including the forest
counts used for signs.

Each rank bit occurs in just its vertex group and its cluster.
Require the guessed total in each vertex group and each direction
to be at most its order, and the same for every cluster. The
largest scope has size $O(k^{1-\theta}(\log k)^{O(1)})$, by
charging $O(\log k)$ bits per selected incidence plus rounding.
Hence all tables, including local bijection sums, can be made in
$2^{o(R(k))}$ time up to polynomial factors. Pad with forced bits
to $\Theta(k)$ total variables. Apply \cite[Corollary~40]{Gas}
with maximum scope at most $V^{1-\theta/2}$ for $V$ padded bits.
A modulus $2^b>N!$ suffices. For each sparse graph, sum over all
guesses before testing the residue. It counts exactly the directed
Hamilton cycles in that graph. Take the disjunction over the sparse
graphs. The total time is as claimed.

\paragraph{Witnesses and paths.}
To recover a cycle on a positive input, delete each edge in turn
if the answer stays positive. Restricting the forest and the assigned sets
preserves the hypotheses. The remaining graph is a Hamilton cycle.

For Hamiltonian Path, a universal vertex could exceed the
logarithmic budget when $N\gg k$. Instead try each pair of
endpoints. Add a degree-two vertex adjacent to that pair, as a
singleton of $F$, and put both new edges in a cluster of order
three. This adds only a constant to the logarithmic sum. Deleting
the new vertex from any recovered cycle gives the desired path.
\end{proof}

\paragraph{Example.}
Take $u$ even, $k=u^3$, and $u$ disjoint reference paths of order
$u^2$. Split the paths into two equal sides. Between every pair on
opposite sides join equal positions by a matching. The odd positions
on one side give $\alpha(G)\ge k/4$. For the grouping by paths the ordered
cross-block ranks sum to $u^4/2$. A cluster for each position uses
only $u$ vertices, and each vertex belongs to one cluster. Thus
Theorem~\ref{th:clusters} applies directly.

\subsection{Networks for changes to the forest}

A signed network can share computations across group pairs
and cancel route weights at missing arcs. Before proving the
counting algorithm in Lemma~\ref{lem:net-priced}, we give a class
of inputs on which we can recover such a network and show how
cancellation saves wires.

\paragraph{The representation.}
For the bounded-change problem with parameters $q,F,T$, split
the changes into a set with adjacency matrix $B$ and a
set $E$ of \emph{residual arcs}, which we encode individually.
The zero-one matrix $B$ vanishes on the diagonal and on forest
positions. A rational acyclic linear network represents $B$ as
follows. Each active tail has an input port and each active head
an output port. Omitted rows and columns are zero. Each port
belongs to one gate. An internal wire joins an output position of
one gate to an input position of another.

Each gate assigns a rational coefficient to every pair of incoming
and outgoing positions. The weight of a route is the product of
its transition coefficients. Then $B_{uv}$ is the sum of all
route weights from tail $u$ to head $v$. A zero entry can thus
have routes of nonzero weight.

For the algorithms we require a fixed number $L\ge2$ of layers.
Ports occur at the first and last layers and wires link successive
layers. The description and coefficient bit lengths are polynomial
in $q$. The next construction recovers such a representation from
the graph, without coordinates or matching labels.

\paragraph{Recovering binary translations.}

Form a bipartite graph with a left copy of each tail and a right
copy of each head. Its edges are the changes. Use the following
polynomial-time procedure.
\begin{enumerate}
\item Identify opposite edges in every four-cycle, then take the
transitive closure of these identifications. Set aside any class
that is not a matching. Its edges remain available as residual arcs.
\item Collect matching classes with exactly the same left support
$X$ and right support $Y$. Each class gives a bijection
$\pi_i:X\to Y$. Choose one as $\pi_0$ and form the permutations
$g_i=\pi_0^{-1}\pi_i$ on $X$.
\item Accept the collection if the $g_i$ commute pairwise and all
satisfy $g_i^2=1$. Charge $|X|$ for this collection. One may leave
any collection in the residual set, for instance by requiring a
minimum number of matchings.
\end{enumerate}
Let $b$ be the total charge. Put the accepted arcs in $B$ and
the remaining changes in $E$.

\begin{theorem}[Recovered signed representation]\label{th:net-recover}
If the total charge is $b=O(q)$, we can construct in polynomial
time a constant-depth rational linear network for $B$ with
$O(q)$ internal wires, $O(q)$ active external ports and
$O(\sqrt q)$ positions per gate. If also $|E|=O(q)$, we can
find a cycle with at most $T$ changes or certify that none exists
deterministically in time $2^{O(R(q))}q^{O(1)}$.
\end{theorem}
\begin{proof}
Each accepted collection generates an elementary abelian
$2$-group. On each orbit it acts by translations of a quotient
group, since every element fixing one point fixes the whole orbit
by commutativity.

Start with a point labelled zero. While its orbit under the
generators chosen so far is incomplete, add a generator sending
zero outside it. The image of the current orbit is disjoint
from it. Append a zero to the old labels and a one to the labels
of their images. Each step doubles the labelled set. Commutativity
and $g_i^2=1$ ensure that every generator acts by adding the vector
labelling its image of zero.

Identify the corresponding head orbit by $\pi_0$. On an orbit of
size $h=2^r$, with coordinates in $\F_2^r$, the block is
$K_{xy}=f(x+y)$, where $f$ indicates the generator shifts including
zero. The shifts are distinct since the classes are edge-disjoint.
For $H_{xz}=(-1)^{x\cdot z}$,
\[
                K=h^{-1} H\,\mathrm{diag}(Hf)\,H .
\]
Indeed the character sum over $z$ vanishes unless the shift is
$x+y$, when it is $h$. This identity is over the rationals.

Split the $r$ coordinates into two halves. Apply the Walsh matrix
on the first half in parallel for each fixed second half, then
on the second half for each fixed first half. This implements $H$
in two layers with $h$ outputs each and at most $2\sqrt{2h}$
positions per gate. Two transforms and the intervening diagonal
map use $O(h)$ wires. For $h=1$ use scalar maps. Summing over
orbits costs $O(b)$ wires. Different collections may share vertices.
At such a vertex use one external port per direction and connect
it to the relevant collections by a copying or summation tree of
fan-out or fan-in at most $\lceil\sqrt q\rceil$.
These trees have constant depth and $O(b)$ wires altogether. Pad shorter
routes with identities. Only the $O(b)$ incident vertices need
wires to the network, even when $N$ is larger.
Lemma~\ref{lem:net-priced} with unit prices on $E$ and budget $T$
proves the algorithmic assertion.
\end{proof}

\paragraph{When recovery is guaranteed.}
Suppose a bipartite component has the hidden form $x\sim y$ if
$x+y\in S\subseteq\F_2^r$, up to arbitrary independent permutations
of the sides. Suppose no four distinct elements of $S$ sum to zero
and the differences of $S$ span $\F_2^r$. Every four-cycle then
alternates between two shifts. For a fixed $s\in S$, opposite-edge
steps move its tail by any $s+t$, $t\in S\setminus\{s\}$.
These vectors generate the whole space. Hence precisely the
matchings of individual shifts are recovered. The same proof works
in a larger graph if all four-cycles touching these edges stay in
this subgraph and other classes with the same two supports are
compatible. The algorithm checks compatibility directly.

\subsection{The benefit of cancellation at zero entries}

\begin{theorem}[Savings from cancellation]\label{th:net-xor}
Fix $0<\delta<1$ and allow $O(h^{1-\delta})$ positions per gate.
For arbitrarily large $h=2^r$, there is a recoverable bipartite
graph with $h$ vertices per side and degree $d=r^3$ whose full
left-to-right adjacency matrix admits a signed network with $O(h)$
wires. Every acyclic network representing this matrix in which
all nonzero-weight routes join adjacent vertices requires
$\Omega(h\log h)$ wires. This lower bound includes all nonnegative
networks.
\end{theorem}
\begin{proof}
The preceding construction gives the signed upper bound. To
meet the gate bound even when $\delta>1/2$, split the Walsh
coordinates into $\lceil 1/(1-\delta)\rceil$ nearly equal blocks
and transform one block per layer. Consecutive layers use $h$ wires between them.

Draw $d$ uniform shifts independently. With probability
$1-O(d^4/h)$ they are distinct and no four distinct shifts sum
to zero. For each nonzero character its sum on the draws is
a sum of independent uniform signs. By the exponential moment
bound $\Pr(|\sum_i \xi_i|>u)\le2\exp(-u^2/(2d))$ and a union
bound, all these sums have magnitude at most
$\rho=3\sqrt{d\ln h}$ with probability $1-o(1)$.
In particular the differences span, since a nonzero character
constant on the shifts would have sum of magnitude $d$.
The all-ones direction has eigenvalue $d$ and on its orthogonal
complement the operator norm is at most $\rho$. Applying these
two bounds to the indicators of subsets $U,V$ gives
\[
            e(U,V)\le d|U||V|/h+\rho\sqrt{|U||V|}.
\]
Thus sets of $O(h^{1-\delta})$ vertices span at most
$O(\rho)$ times their size in edges. Also any two left vertices
have at most two common neighbors, by the four-shift condition.

For the lower bound, associate two lists with each wire. The
left list contains the inputs reaching the wire along nonzero
transitions and the right list the outputs reachable from it.
Every pair across the lists must be an edge. Hence at least one
list has size at most two. Mark the wire with that side, breaking
ties arbitrarily, and mark each terminal port with its own side
and singleton list.

Choose a nonzero route for each edge. Assign the edge to the first
gate on its route where a left mark changes to a right mark. At a
gate with $p$ positions all assigned endpoints lie in a set of size
at most $2p$. Hence the gate receives $O(\rho p)$ edges. Summing
over the $2h+2W$ positions gives $hd=O(\rho(h+W))$. Since
$d/\rho=\Theta(\log h)$, we obtain $W=\Omega(h\log h)$.

For the undirected graph with $F$ empty, the bipartite arc graph
has one such component per direction. The lower bound concerns
the full matrix. A decision algorithm may keep fewer edges.
\end{proof}

\subsection{Counting cycles with a price bound on the residual arcs}

\begin{lemma}[Priced residual arcs]\label{lem:net-priced}
Suppose the supplied network for $B$ has $O(q)$ internal wires
and $O(q^{1-\delta})$ positions per gate, for some fixed
$0<\delta<1$. Assume either of the following conditions.
\begin{enumerate}
\item There are $O(q)$ active external ports.
\item A supplied order along the paths of $F$ is split into
$O(q^{1/4})$ consecutive intervals of size $O(q^{1-\delta})$.
The ports belonging to any one terminal gate lie in one interval.
\end{enumerate}
Give each residual arc $e\in E$ an integer price $c_e$ with
$1\le c_e\le O(\log q)$ and
\[
                     \sum_{e\in E}2^{-2c_e}=O(q).
\]
For any budget $K=O(q)$ we can count exactly the directed
Hamilton cycles using at most $T$ changes and paying total
residual price at most $K$. Counting and witness recovery each
take deterministic time $2^{O(R(q))}q^{O(1)}$.
\end{lemma}
\begin{proof}
We extend the signed sum of Lemma~\ref{lem:cycle}. The network
is described by passage counts on its wires. We encode residual
arcs by subsets, using their prices to bound the number of bits.

\paragraph{Local computations.}
Fix $\theta=\min\{\delta/2,1/5\}$. In the first case divide a
path order of $F$ into consecutive groups of size at most
$\lceil q^{1-\theta}\rceil$. There are
$O(1+q^\theta(\log q)^{O(1)})=O(q^{1/4})$ groups. Insert an
identity wire between each active external port and its group.
In the second case use the supplied intervals as groups.
If more than $q^{1-\theta}$ wire ends meet the terminal gates
of a group, insert identity wires for its ports as before.
There are $O(q^\theta)$ such groups, so this adds
$O(q^{\theta+1-\delta})=O(q)$ wires. Otherwise incorporate the
terminal gates into the group's local computation. This only
changes where the gate is evaluated, leaving the route order intact.

Bundle the remaining gates within each layer greedily by their
number of positions, with capacity a sufficiently large constant
times $q^{1-\theta}$. Drop gates with no positions. The total
number of positions outside the vertex groups is $O(q)$, so
there are $O(q^\theta)$ bundles. The bundles and the vertex
groups are the \emph{units} of the computation. There are
$O(q^{1/4})$ units, each with $O(q^{1-\theta})$ positions and
vertices. Write $W=O(q)$ for the wire count including identities.

Scale each of the $L$ original layers by a common positive
denominator $D$ clearing the rational coefficients. Give each
explicit arc weight $Q=D^L$ and leave the added identities unscaled.
The network represents $QB$. Each network use is charged one change
at its tail, regardless of its route. The forest has zero
price and zero change cost. A residual arc costs one change
and its prescribed price. Expand even the routes at zero entries
of $B$. Their total vanishes because neither budget depends on
the hidden route or its endpoint pair. Prices are applied only
to the separate explicit choices in $E$.

\paragraph{Connectedness and signs.}
Sum over directed cycle covers with cycles colored zero or one
and a fixed root colored zero. For the permutation $\pi_1$ on
the $n_1$ vertices of color one use the sign
$(-1)^{n_1}\sgn(\pi_1)$. This contributes a factor $-1$ per
cycle of color one. Every disconnected cover cancels by changing
the color of a nonroot cycle. In particular both orientations
of a single explicit forest edge may be forbidden together.

\paragraph{Summing over routes.}
For each wire and color record the number $r$ of passages,
rejecting counts above $N$. Each route traverses at most $L+1$
wires including identities, so the total number of passages is
at most $(L+1)T=O(q)$. Give the copies temporary labels from $1$
to $r$. At each gate require equal incoming and outgoing counts
of each color, including occupied ports. Sum over color-preserving
bijections between the two lists, weighted by the transition
coefficients. This gives a permanent for color zero and a
determinant for color one, both on matrices with repeated rows
and columns. If the color-zero multiplicities are $a_i$ for rows
and $b_j$ for columns, the permanent for gate matrix $M$ is
\[
 \bigg(\prod_j b_j!\bigg)
 [x^b]\prod_i\bigg(\sum_j M_{ij}x_j\bigg)^{a_i}.
\]
Multiply by linear forms one at a time and truncate at $b$.
This has at most $(N+1)^{O(q^{1-\theta})}$ states. A repeated
row or column makes the color-one determinant vanish.

The temporary labels introduce exactly $\prod r!$ choices per
unlabelled routing, since originating ports distinguish passages.
Conversely, all local bijections give complete routes because the
acyclic network admits no internal circulation. For each wire
and color, multiply by $N!/r!$ at its sending end, even if $r=0$.
This replaces the varying labelling factor by the constant
$(N!)^{2W}$. Compute each quotient in the integers before reducing
modulo a power of two.

\paragraph{Combining the signs.}
Count explicit forest and residual arcs as connections alongside
the wire copies. The local bijections on the $P$ color-one
connections form a permutation $\sigma$. Its cycles are those
of $\pi_1$ with some arcs subdivided. Thus
$(-1)^{n_1}\sgn(\pi_1)=(-1)^P\sgn(\sigma)$.
Order the connections by
ordered unit pair, using identical orders within each pair at
both ends. For $h_{ij}$ color-one connections from unit $i$ to
unit $j$, the change from source-first to target-first order has sign
\[
              (-1)^{\sum_{i<i',\,j>j'} h_{ij}h_{i'j'}}.
\]
This follows by counting the crossings of entire blocks as in
\cite[Lemma~7.16]{HM}. Within each unit reorder the lists into
their individual gate and vertex orders. At an incorporated
terminal gate insert the same ordering of its occupied ports
on both sides of the intermediate bijection, so these two
reordering signs cancel. The only signs depending on internal bijection choices
are now exactly the determinant signs. Connections internal to
one unit are included in $h_{ii}$.

\paragraph{Sizes of the records.}
Guess the states of the $O(q^{1/4})$ forest edges crossing groups.
Inside each group enumerate all forest edge states and colors,
checking the root, the two degrees and agreement of colors at
every vertex. A used network input supplies an outgoing arc,
a used output an incoming arc. Guess and check network input
totals per group, and all connection totals needed for signs.
For each ordered unit pair and color guess the total over its
wires. Discard guesses exceeding the global passage bound.
The $w$ multiplicities in a nonempty wire cell of total $u$
can be encoded by the rank of a weak composition in
$\lceil\log\binom{u+w-1}{w-1}\rceil\le u+w$ bits.
An empty cell requires zero total. The passage bound gives
$O(q)$ bits over all wire cells. Locally, each cell also costs at
most $O(w\log(2+q))$ bits, even if $u$ is large, since each
entry is at most $u=O(q)$. Reject unused ranks and multiplicities
above $N$.

For residual arcs make cells by ordered group pair, color and
price. Guess the selected count $k_j$ in each cell of size $m_j$
and price $c_j$. Enforce both budgets, including
$\sum_j k_j c_j\le K$, and the degree bounds on total incidences
at every group. Encode the chosen subsets by rank. Reject
duplicate choices, inconsistent states and unused binary codes.
The essential estimate is
\[
 \prod_j\binom{m_j}{k_j}
 \le 2^{2K}\prod_j(1+2^{-2c_j})^{m_j}
 \le 2^{2K}\exp\bigg(2\sum_{e\in E}2^{-2c_e}\bigg)=2^{O(q)}.
\]
The factor two in the exponential allows both colors. All guesses
and rounding overhead use $O(q^{1/2}\log^2 q)$ bits. Each rank bit
is read at most twice. An individual unit reads
$O(q^{1-\theta}\log q+q^{1/4}\log^2 q)$ bits by charging $O(\log q)$
per wire position and per selected explicit incidence. Thus local
tables can be formed in $2^{o(R(q))}$ time including polynomial
arithmetic costs.

\paragraph{Evaluation.}
Pad with forced zeros to $\Theta(q)$ Boolean variables and apply
\cite[Corollary~40]{Gas} to the sum of products of the local
tables. The total scope is linear and the largest scope is at
most the number of variables to the power $1-\theta/2$ for
large $q$.
Compute modulo $2^\nu>(N!)^{2W}Q^N N!$, which needs only
polynomially many bits. Apply the global signs and sum all guesses
before testing the residue. The count is scaled by $(N!)^{2W}Q^N$.
Since there are at most $N!$ directed Hamilton cycles, the least
nonnegative residue equals the scaled count. Divide in the
integers to recover the answer.

\paragraph{Recovering a witness.}
Test successive extensions of a forced prefix.
Requiring explicit arcs is local. Replace a forced arc of $B$
by a dedicated connection of weight $Q$, disabling the used
tail and head ports and charging one change. There are at most
$T$ such connections, of bounded incidence at every vertex.
Guess their color totals by pair and use one bit per forced arc
for its color. This preserves the bounds and requires only
polynomially many calls.
\end{proof}

\paragraph{A deterministic consequence.}
If $|E|\le q(\log q)^A$ and some eligible cycle uses
$O(q/\LL(q))$ residual arcs, use the common price
$\max\{1,\lceil\tfrac12\log(|E|/q)\rceil\}$ for nonempty $E$.
Then $\sum_{e\in E}2^{-2c_e}\le q$ and each price is
$O(\LL(q))$. A budget $K=O(q)$ suffices for this cycle.

\subsection{A randomized extension via residual weights}

Let $\mathcal D_t$ consist of the distinct sets of exactly $t$
residual arcs occurring as the entire residual part of a Hamilton
cycle with at most $T$ changes. A set is counted once, regardless
of how many cycles or network routes realize it.

\begin{theorem}[Successful residual sets]\label{th:net-random}
Assume the network hypotheses of Lemma~\ref{lem:net-priced}.
Let $A,B_0$ be fixed constants. Suppose we are given nonnegative
rational weights $x_e$ of polynomial bit length with
$\sum_{e\in E}x_e\le Aq$. Whenever a cycle with at most $T$ changes exists,
assume that for some $0\le t\le T$,
\[
             Z_t=\sum_{S\in\mathcal D_t}\prod_{e\in S}x_e
                     \ge \exp(-B_0q).
\]
Then a randomized algorithm finds an eligible cycle with probability
at least $2/3$ if one exists and always answers no otherwise. Its
worst-case running time is $2^{O(R(q))}q^{O(1)}$. Neither $t$ nor
a successful residual set needs to be supplied.
\end{theorem}

\begin{proof}
We try all $t\le T$. For $t=0$ omit the residual arcs. For
$t>0$ discard zero-weight arcs and let $X=\sum_e x_e$. Skip the
trial if $X=0$ or fewer than $t$ arcs remain.

\paragraph{A comparison experiment.}
Consider $t$ independent draws with probabilities $p_e=x_e/X$.
When $t$ satisfies the hypothesis, the probability of drawing
distinct arcs whose set belongs to $\mathcal D_t$ is
\[
            P=\frac{t!Z_t}{X^t}
               \ge \exp\bigl(-B_0q-t\ln(eAq/t)\bigr)
               \ge \exp(-(A+B_0)q).
\]
Here $t!\ge(t/e)^t$ and the maximum of $u\ln(eAq/u)$ is $Aq$.
This probability may be exponentially small. We use it to bound
the price of a successful set instead of waiting to draw that set.

\paragraph{Assigning prices.}
Generate $t$ independent orders of the residual arcs, each by
drawing without replacement in proportion to the remaining weights.
If $r_i(e)$ is the rank in order $i$, set
\[
              c_e=\lceil\log(1+\min_i r_i(e))\rceil.
\]
At most $t2^j$ arcs have price $j$, so
$\sum_e2^{-2c_e}\le t$. We next show that with constant probability
some successful set costs $O(q)$.

\paragraph{A rank estimate.}
An order has the same distribution as first appearances in an
infinite sequence of independent draws with law $p$. For the
analysis only, build a successful list one position at a time.
Given its prefix let $\mu>0$ be the conditional probability of
success with independent future draws. Write $z_e$ for this
probability if the next draw is fixed to $e$, so
$\sum_e p_e z_e=\mu$. In the fresh order at position $i$, choose
an arc attaining $M=\max_e z_e/r_i(e)$. If $Y_\ell$ is draw
$\ell$ in the infinite sequence generating that order, then
$r_i(Y_\ell)\le\ell$ and hence $M\ge z_{Y_\ell}/\ell$.
For $s\ge0$ independence gives
\begin{align*}
 \Pr(M<\mu e^{-s})
 &\le \exp\bigg(-\sum_{\ell\ge1}
                   \Pr(z_{Y_\ell}\ge \ell\mu e^{-s})\bigg)\\
 &=\exp\bigl(-\mathbb E\lfloor z_{Y_1} e^s/\mu\rfloor\bigr)
   \le \exp(1-e^s)\le e^{-s}.
\end{align*}
Consequently $\mathbb E[(\ln(\mu/M))_+]\le1$.
For the chosen arc the next success probability is $\mu'=z_e>0$
and $\ln r_i(e)=\ln(\mu'/\mu)+\ln(\mu/M)$.
Writing $e_i$ for the arc chosen at step $i$, we have
$c_{e_i}\le 2+\ln r_i(e_i)/\ln 2$. The logarithms of the successive
ratios $\mu'/\mu$ telescope from $\ln P$ to $0$. Hence
\[
     \mathbb E\sum_{i=1}^t c_{e_i}
       \le 2t+\frac{t-\ln P}{\ln 2}
       \le \bigl(2C+(C+A+B_0)/\ln 2\bigr)q .
\]
The order at each step is fresh because the analysis uses only
earlier orders to choose the prefix. The algorithm never computes
$\mu$ or $z_e$. By Markov's inequality a budget four times the last
bound suffices with probability at least $3/4$. Round this budget
up and use Lemma~\ref{lem:net-priced} with the sampled prices. Keep
the prices fixed during witness recovery.

\paragraph{Worst-case time.}
For each trial clear denominators and draw a uniform integer
below the remaining total weight by rejection from the next
power of two. Cap each draw at
$\lceil\log(12\max\{1,t|E|\})\rceil$ attempts and abandon that
trial on overflow. This loses at most $1/12$ probability in the
successful trial by a union bound. Its success probability is
therefore at least $3/4-1/12=2/3$. All integers have polynomial
bit length, and acceptance always supplies a cycle.
\end{proof}

For example, let $m_E=|E|>0$ and $x_e=q/m_E$. The hypothesis
then asks for $|\mathcal D_t|\ge(m_E/q)^t\exp(-B_0q)$ for some $t$.
It allows $t=\Theta(q)$ even when $m_E/q$ grows, provided enough
sets succeed. But if the sole eligible residual set has size
$\Theta(q)$ and $m_E/q=(\log q)^{\Theta(1)}$, uniform weights give
only $\exp(-\Theta(q\LL(q)))$. The challenge is to find useful
weights without knowing a cycle.

\section{Limits of signed representations}\label{app:limits}

We give lower bounds for representing the full matrix and for
choosing a family of subgraphs before a deletion query. Even
at linear order, a small network may require cancellation at
many zero entries. These results leave open the cost of choosing
a subgraph after seeing the full input.

\subsection{Full matrices and families chosen before a query}

Fix $0<\delta<1$. Each candidate spanning subgraph may set aside
a path forest for free. Represent its remaining edges by the
nonzero entries of a matrix $A_0+A_1$ over any field. The matrix
$A_0$ is supported on diagonal blocks of a vertex partition with
parts of size at most $q^{1-\delta}$, and $\rank A_1\le W$. Each
candidate chooses its own forest and partition.

This model includes layered networks with $W$ wires. In any
acyclic linear circuit the contribution routed through internal
wires factors through their $W$ values, regardless of depth.
The same rank bound holds for $C(I-M)^{-1}D$ on $W$ internal
coordinates when $I-M$ is invertible. We may also group inputs
and outputs separately for the direct terms if the direct gates
partition the ports. In that case use each port's gate as its
part label below.

\begin{theorem}[Full representation and reuse]\label{th:net-lower}
For arbitrarily large $q$ there are undirected graphs of order
$N=O(q(\log q)^{1/3})$ and independence number $\Theta(q)$
with both of the following properties.
\begin{enumerate}
\item Representing the entire graph in the preceding model
requires $W=\Omega(q(\log q)^{1/6})$.
\item Fix the reference forest $F$ and threshold $T=O(q)$
constructed below. Before a query deletes $O(R(q))$ vertices,
choose a family of spanning subgraphs, each with $W=O(q)$.
A query is positive if the surviving graph has a Hamilton cycle
with at most $T$ changes from the surviving $F$. Suppose that for
each fixed positive query the probability that some member still
contains such a cycle is at least $2/3$. Then even randomized
preprocessing requires $2^{\Omega(R(q)\LL(q))}$ members.
\end{enumerate}
The reference forest for the change test is independent of each
candidate's free forest.
\end{theorem}

\begin{proof}
We construct a host graph with many distinguished edges. A rank
bound limits how many of these edges a candidate can retain.
Each deletion query will force a prescribed matching of them.

\paragraph{A locally sparse bipartite graph.}
Set $m=q$, $D=\lceil\sqrt{\log m}\rceil$,
$l=\lceil D^{2/3}\rceil$, $k=\lceil D/l\rceil$ and
$s=\lfloor m/(32D)\rfloor$. Choose a simple bipartite graph $J$
with $m$ vertices on each side, maximum degree at most $D$ and
at least $mD/2$ edges. Require that each set of
$u\le m^{1-\beta}$ vertices span at most $4u$ edges, where
$0<\beta<\min\{\delta,1\}$. Such graphs exist. Take the union
of $D$ uniform independent perfect matchings. The expected number
of colliding pairs is $\binom D2$, so coalescing repetitions
preserves the edge bound with high probability. For local sparsity
the union bound is
\[
       \sum_{u\le m^{1-\beta}}
       \binom{2m}{u}\binom{Du}{4u}(u/m)^{4u}
       \le\sum_{u\le m^{1-\beta}}[O(D^4(u/m)^3)]^u=o(1).
\]
Indeed each of the $4u$ specified source and matching indices
must hit the chosen right vertices, sampling without replacement
inside each matching.

\paragraph{Host.}
Use names $x_i,y_j$ for the two sides of $J$. First write a
directed skeleton with further vertices $d_i,e_i$ and buffers
$b_0,\ldots,b_m$, interpreting $x_{m+1}$ as $b_0$.
\[
\begin{array}{ll}
 x_i\to d_i\to x_{i+1} &(1\le i\le m),\\
 x_i\to y_j\to x_{i+1} &(x_i y_j\in J),\\
 b_{j-1}\to e_j\to y_j\to b_j,\quad b_{j-1}\to b_j &(1\le j\le m),\\
 b_m\to x_1.&
\end{array}
\]
Replace every vertex $v$ by an undirected path
$v^-,v^0,v^+$ and each arc $v\to w$ by $v^+w^-$.
Now replace each $x_i^+$ and each $y_j^-$ by a separate clique
on an anchor, $l$ ports and a default vertex. Attach the old
middle vertex to the anchor. Attach $d_i^-$ to the default of
the $x_i$ clique and $e_j^+$ to the default of the $y_j$ clique.
For every $x_i y_j\in J$ join a port in the $x_i$ clique to a
port in the $y_j$ clique. Distribute these distinguished edges
so each port has at most $k$ of them, by splitting each incidence
list into $l$ almost equal parts. All other former arcs retain
their listed endpoints. The graph has $O(ml)$ vertices and can
be covered by $O(m)$ cliques including singletons. Its surviving
middle vertices give an independent set of size $\Omega(m)$
even after the queries below.

\paragraph{How many distinguished edges can one candidate retain?}
Let $e_*$ count the distinguished edges of a candidate. Restrict
to the rectangle with $x$ ports as rows and $y$ ports as columns.
The free forest accounts for at most $N$ edges. Each partition
part meets at most as many underlying groups as it has ports, so
local sparsity of $J$ bounds the distinguished edges inside all
parts by $4N$.

Assign each part independently to one of two sides with equal
probability. In expectation at least $(e_*-5N)/4$ distinguished
entries remain from first-side rows to second-side columns. Fix
such a split. On this rectangle there are no diagonal terms. A
support graph of maximum degree $k$ and $a'$ edges has
an induced matching of size at least $a'/(2k^2)$ by greedy
selection. It yields a nonsingular diagonal minor for any
nonzero edge weights. Its order is at most $W$, so
\begin{equation}\label{eq:net-rank}
                   e_*\le 5N+8Wk^2 .
\end{equation}
For the full graph $e_*\ge mD/2$, while $N=O(mD^{2/3})$
and $k=O(D^{1/3})$. Thus $W=\Omega(mD^{1/3})$, proving
the first assertion. For a candidate with $W=O(m)$ the same
inequality gives $e_*=O(mD^{2/3})$.

\paragraph{A tight change budget.}
Use as $F$ one path per clique, ordered from the anchor through
all ports to the default, with other vertices isolated. Choose an
induced matching $S$ of size $s$ in $J$. Let $U,V$ be the left
and right index sets of its endpoints. Delete all three copies
of $d_i$ for $i\in U$ and of $e_j$ for $j\in V$. Call the $2s$
corresponding cliques active. The remaining order is $N'=N-6s$
and we set
\[
                      T=N'-|F|+2s,
\]
where $|F|$ counts edges. This is $O(m)$, since all but $O(m)$
vertices are covered by $2m$ paths. No reference edge is deleted.

\paragraph{A cycle meeting the budget.}
Follow the $x$ chain of the skeleton, replacing each missing
$d_i$ by the $y_j$ matched to $x_i$. In the buffer chain take
the bypass precisely where $e_j$ is missing. Traverse all split
paths forward and use the reference path in each inactive clique.

To exit an active clique at port $p_i$, start with the reference
order $a,p_1,\ldots,p_l,d$. Keep the prefix before $p_i$, jump
from its last vertex to $d$, and follow the suffix backwards from
$d$ through $p_l$ to $p_i$. Only the edge preceding $p_i$ is
lost, even for $i=1$ or $i=l$. Reverse this traversal to enter
at $p_i$. The cycle omits exactly $2s$ reference edges and hence
meets the budget.

\paragraph{Why the matching is forced.}
Let $z$ count the distinguished edges in any Hamilton cycle.
The middle vertices force the anchor incidences.
Each surviving default link is forced by the adjoining split path
of $d_i$ or $e_j$. Every active clique must use an odd number of
distinguished edges by cut parity. Thus $z\ge s$. Summed over the
cliques the number of external incidences is
$2m+(2m-2s)+2z$. Counting degrees within the cliques, the number
of chosen internal edges is therefore $|F|-(z-s)$.
In every active clique the default has two internal incidences,
at least one outside $F$. The number of omitted reference edges
is consequently at least
\[
                         (z-s)+2s=z+s .
\]
A cycle meeting the budget can omit at most $2s$ reference
edges, so $z=s$. Thus each active clique has exactly one
distinguished incidence and no inactive clique has any. Since
$S$ is induced, the cycle must use all its prescribed edges.
The argument allows a cycle to visit a clique several times.

\paragraph{Averaging.}
Each greedy choice for an induced matching precludes at most
$2D^2$ edges, since all endpoints adjacent to either chosen
endpoint are excluded. At least $mD/2-2sD^2\ge mD/4$ choices
remain at each step. This gives at least $(mD/4)^s/s!$
induced matchings of size $s$. Their endpoint queries are
distinct because the two endpoint sets determine the matching.
A candidate succeeds on at most $e_*^s/s!$ queries, as it must
contain every distinguished edge of the chosen matching.
For $M$ candidates with $W=O(m)$ let $e_*^{\max}$ be the
largest such edge count. The success probability on a uniform
query is at most
\[
              M(4e_*^{\max}/(mD))^s
                         \le M\bigl(O(D^{-1/3})\bigr)^s .
\]
This bound holds for every outcome of the preprocessing coins,
hence also after averaging over them. Success probability at least
$2/3$ for each fixed positive query implies the same lower bound
on average. Thus $\log M=\Omega(s\log D)=\Omega(R(q)\LL(q))$.
\end{proof}

\paragraph{Why the budget matters.}
An unrestricted cycle may use extra ports in inactive cliques.
The second conclusion concerns preservation at the stated
threshold. It does not give a lower bound for a single unweighted
decision or for an algorithm that recomputes the representation
after learning the deletion.

\begin{corollary}[Linear rank in the full order]\label{cor:net-full}
There are positive compressed inputs with
$N=\Theta(q(\log q)^{1/3})$ and $\alpha=\Theta(q)$ on which
every full representation in the same model has $W=\Omega(N)$.
\end{corollary}
\begin{proof}
Use the undeleted construction with
$D=\lceil(\log m)^{1/3}\rceil$ and $l=\lceil D/100\rceil$,
so $k\le100$. The default traversal gives a Hamilton cycle.
Here $N=3(5m+1)+2m(l+1)=(1/50+o(1))mD$.
The proof of \eqref{eq:net-rank} is unchanged. The free terms
account for at most $5N=(1/10+o(1))mD$ of at least $mD/2$
distinguished entries, giving $W=\Omega(mD)$.
This is a separate parameter choice for the full matrix.
\end{proof}

\subsection{Cancellation on graphs of linear order}

We now take $N$ linear in the parameter. A pair is \emph{reached}
if some route between its ports has nonzero weight, even when
the weights sum to zero. We allow acyclic networks of any depth,
with one input per row, one output per column and no free local
summands.

\begin{theorem}[Cancellation at missing pairs]\label{th:net-cancel}
Fix $c,A>0$ and $0<\delta<1$. Let $J$ be the union of
$D=\lceil(\log m)^c\rceil$ independent uniform perfect matchings
between two sides of size $m$, with repetitions coalesced.
With probability $1-o(1)$ the following holds for every weighted
subgraph of $J$ and every acyclic network representing it with
at most $Am$ wires and at most $m^{1-\delta}$ positions per gate.
If the network represents $e$ nonzero entries and reaches $f$
pairs outside $J$, then
\[
                       e=O_A(m+\sqrt{mf}).
\]
Thus representing $\Omega(mD)$ edges forces cancellation on
$\Omega_A(mD^2)$ distinct missing pairs.
\end{theorem}
\begin{proof}
The local sparsity argument of Theorem~\ref{th:net-lower} applies
to every fixed polylogarithmic degree. Fix $0<\beta<\delta$ there.
We first bound unions of rectangles, then extract rectangles
from routes sharing a wire.

\paragraph{Unions of rectangles.}
We claim that with high probability the following holds for all
integers $1000\le h\le D$ and $M\ge m$. For any $M/h$
edge-disjoint matchings of $h$ edges each in $J$, form one
rectangle per matching by taking the product of its left and
right endpoint sets. Their union $U$ satisfies
\begin{equation}\label{eq:net-rect}
                        |U\setminus J|\ge \gamma Mh
\end{equation}
for $\gamma=10^{-5}$. Here graphs are identified with their
edge sets.

Suppose the bound fails. Sample each rectangle independently
with probability $p=10^{-3}$, and let $U_0$ be the union of the
sampled rectangles. For a pair outside $J$ appearing in $r$
rectangles, the expected number of occurrences missed by $U_0$ is
$r(1-p)^r\le1/p$. Some sample thus has at most $4pM/h$
rectangles and misses at most $4\gamma Mh/p$ outside occurrences,
by Markov's inequality for both quantities. Each rectangle contains
at most $8h$ host edges by local sparsity. Including host pairs,
at most $4\gamma Mh/p+8M$ occurrences are missed.

In each rectangle write the matched pairs as $(x_i,y_i)$ and
choose one bridge $(x_j,y_j)$ minimizing the number of pairs
absent from $U_0$ in its row and column together. This minimum
is at most twice the number missed in the rectangle divided by $h$.
Except for at most
$(8\gamma/p+16/h)M\le0.096M$ matched edges overall, both
$(x_i,y_j)$ and $(x_j,y_i)$ belong to $U_0$.
Writing $P$ for the bridge set, at least $0.9M$ distinct host edges
thus belong to the Boolean relation $U_0 P^{\mathsf T} U_0$.

\paragraph{Counting the descriptions.}
The sampled endpoint lists and the bridges use at most
$(8p+2/h)M\le0.01M$ vertex identifiers. Lists have fixed sizes
once $h,M$ and the sample count are specified. Each vertex is in
at most $D$ rectangles since their matchings are edge-disjoint.
Hence the maximum degrees of $U_0$ and $P$ are at most $hD$
and $D$ respectively. Enumerate only descriptions respecting these
degree bounds. Each resulting Boolean relation has at most
$mD^5$ entries.

For $u=\lfloor0.9M\rfloor$ specified distinct pairs the probability
that all occur in $J$ is at most $(e_0 D/m)^u$, where
$e_0=\exp(1)$. To see this, assign each pair to a matching.
For $v$ compatible prescribed entries of one permutation the
probability is $1/(m)_v\le(e_0/m)^v$, using
$(m)_v\ge(m!)^{v/m}\ge(m/e_0)^v$.
A fixed description therefore succeeds with probability at most
\[
                  \binom{mD^5}{u}(e_0 D/m)^u
                  \le m^{-(0.9-o(1))M}.
\]
There are at most $m^{0.01M}$ descriptions for each choice of
the three integer parameters, and only polynomially many such
choices. The union bound proves \eqref{eq:net-rect}.

\paragraph{From routes to rectangles.}
Choose one nonzero route per represented edge. While some wire
carries routes for a matching of size $h$, extract that matching
and delete its edges. The whole endpoint rectangle is reached.
Indeed, one can concatenate any prefix and suffix at the wire
because the network is acyclic.

For each wire the endpoints of a maximal matching of the remaining
edges using it form a vertex cover of size at most $2h$. Mark
each such route at this wire by one of its endpoints in the
cover. The input mark is left and the output mark right, so each
route changes from left to right at some gate. At a gate with
$p'$ positions, the incident covers and singleton terminal lists
contain at most $2hp'$ vertices. Since $2hp'\le m^{1-\beta}$ for
large $m$, local sparsity bounds the number of edges changing
there by $8hp'$. Summing over at most $2m+2Am$ positions leaves
at most $C_A mh$ edges, where $C_A=16(1+A)$.

If $e<2002C_A m$ we are done. Otherwise take
$h=\lfloor e/(2C_A m)\rfloor$, so $1000\le h\le D$ and the number $M$
of extracted edges is at least $e/2$. By~\eqref{eq:net-rect},
$f\ge\gamma Mh=\Omega_A(e^2/m)$. Every reached pair outside $J$
has entry zero, so its nonzero route weights must cancel.
\end{proof}

This bounds the number of pairs requiring cancellation. The
algorithm sums over routes implicitly, so the bound alone does
not imply a running-time lower bound.

\clearpage
\pdfbookmark[1]{AI disclosure}{aidisclosure}
\section*{AI disclosure}
The author used ChatGPT (OpenAI) to help develop the
algorithms and proofs, examine the complexity analysis, search for
counterexamples, and prepare the manuscript. The author is revising
the manuscript for clarity and precision. The proofs and the complexity
analysis have not undergone independent peer review or formal
verification.

\begingroup
\small
\raggedright
\newcommand{\etalchar}[1]{$^{#1}$}

\endgroup
\end{document}